\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\DeclareFontFamily{U}{msb}{}
\DeclareFontShape{U}{msb}{m}{n}{<-> msbm10}{}
\DeclareFontFamily{U}{msa}{}
\DeclareFontShape{U}{msa}{m}{n}{<-> msam10}{}
\DeclareMathSizes{10.95}{10.95}{8}{6}
\DeclareMathSizes{10}{10}{8}{6}
\DeclareMathSizes{9}{9}{8}{6}
\DeclareMathSizes{8}{8}{6}{6}
\calclayout
\usepackage[hidelinks,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{problem}[theorem]{Problem}
\newtheorem*{problem*}{Problem}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\D}{\mathbb D}

\newcommand{\M}{\mathcal M}
\newcommand{\Om}{\Omega}
\newcommand{\Lie}{\mathcal L}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\GG}{\mathcal G}
\newcommand{\eps}{\varepsilon}
\renewcommand{\Re}{\operatorname{Re}}
\renewcommand{\Im}{\operatorname{Im}}

\hypersetup{pdftitle={Ax--Schanuel for inverse Boettcher coordinates: pairs, curves and inputs that leave the disk},
  pdfauthor={Sean Litsey},
  pdfsubject={Complex dynamics, functional transcendence},
  pdfkeywords={Ax-Schanuel, Boettcher coordinate, Julia set, natural boundary, transcendence degree}}
\title[Ax--Schanuel for inverse B\"ottcher coordinates]{Ax--Schanuel for inverse B\"ottcher coordinates:\\ pairs, curves and inputs that leave the disk}
\author{Sean Litsey}
\email{sean.litsey.math@gmail.com}
\date{December 20, 2026}

\begin{document}
\begin{abstract}
Let $f$ be a polynomial that is not conjugate to a power map or to a Chebyshev polynomial, and let $\Psi$ be its inverse B\"ottcher coordinate. Saleh conjectured an Ax--Schanuel inequality for $\Psi$. We prove it for every pair of inputs, for every connected or disconnected Julia set. Together with Saleh's treatment of the case in which the number of parameters equals the number of inputs, this proves Saleh's conjecture in full for two inputs. For inputs that are meromorphic on a common connected Riemann surface and exceed modulus one somewhere on it, we prove the following identity for nonspecial outputs: the transcendence degree of the inputs and their images is the transcendence degree of the inputs plus the number of inputs. This covers all meromorphic inputs on the plane and all inputs on algebraic curves. For an algebraic input curve, the Zariski closure of the image of a branch under the chart is $f$-special, and the branch is bialgebraic exactly when that closure is a curve. This gives Saleh's conjecture and classification on the finite output locus for curves, without a locally connected model hypothesis. As an application, we show that a rational map having the basin of infinity of $f$ as a periodic Fatou component is a polynomial with the Julia set of $f$, and we correct the conclusion of a corollary of Saleh. The identity fails for inputs that stay in the unit disk, and the inequality for these inputs is equivalent to the full one-parameter conjecture, which remains open. A rigidity theorem shows that a function with algebraic rotations by the primary roots of unity and the pair bound agrees, after an iterate of $f$, with $\Psi(cw^q)$ for a constant $c$ and a rational number $q$ on every small disk. We state the open problem precisely, give several equivalent formulations, and explain why the boundary methods of the paper cannot reach it.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{The result}
Let $f$ be a complex polynomial of degree $d\ge2$.
It is \emph{exceptional} if it is affinely conjugate to $X^d$ or to $\pm C_d$, where $C_d(u+u^{-1})=u^d+u^{-d}$ defines the Chebyshev polynomial.
Otherwise $f$ is \emph{nonexceptional}.
Let $\Psi$ be the inverse of the B\"ottcher coordinate at infinity, written in the small variable.
So $\Psi$ has a simple pole at $0$ and satisfies $\Psi(w^d)=f(\Psi(w))$.
For monic $f$, normalized by $\Psi(w)\sim1/w$, we have $\Psi(w)=\psi_f(1/w)$, where $\psi_f$ is the inverse of the B\"ottcher coordinate $\phi_f(z)\sim z$ at infinity, the notation of \cite{LitBottcher}.
It is holomorphic on a punctured disk $0<|w|<R_f$ with $R_f\le1$.

Let $w_1,\dots,w_n$ be nonconstant holomorphic germs at a point of $\C$ with values in the punctured disk on which $\Psi$ is defined.
We call them the \emph{inputs}.
Put $Y_i=\Psi(w_i)$, the \emph{outputs}.
Let $r$ be the transcendence degree over $\C$ of the field $\C(w_1,\dots,w_n)$ and let $D$ be that of $\C(w_i,Y_i:1\le i\le n)$.
Clearly $r\le D\le r+n$.
There is one obvious way for the lower bound to fail.
If $f(Y_1)=Y_2$, then the inputs $w_2=w_1^d$ give $Y_2=f(Y_1)$, and the graph has dimension $r+1$ rather than $r+2$.
The same happens whenever the outputs lie in a proper algebraic subset that is preperiodic under the coordinatewise map $F=(f,\dots,f)$.
We call the tuple of outputs \emph{special} in that case and \emph{nonspecial} otherwise (Definition~\ref{def:special}).

For $m=1$ the following is a conjecture of Saleh~\cite[Conjecture~1.12]{Saleh}, the analogue of the Ax--Schanuel theorem for the B\"ottcher coordinate.

\begin{problem*}
For every $n\ge1$ and every nonspecial tuple of $n$ nonconstant holomorphic germs, $D\ge n+1$.
\end{problem*}

We prove this inequality for $n=2$ and for inputs of transcendence degree one.
We prove the stronger identity $D=r+n$ for inputs that are meromorphic on one connected Riemann surface and leave the unit disk on it.
We also show that the remaining case, in which the inputs never leave the unit disk, is equivalent to the whole problem, and we explain why the method of the paper cannot reach it.

\begin{theorem}\label{thm:intro-main}
Let $f$ be nonexceptional and let $S$ be a connected Riemann surface.
Let $w_1,\dots,w_n$ be nonconstant meromorphic functions on $S$ such that $\sup_S|w_i|>1$ for every $i$.
Assume that at some point of $S$ all $w_i$ are holomorphic with values in the domain of $\Psi$.
If the outputs $(Y_1,\dots,Y_n)$ are nonspecial, then
\[
  \trdeg_\C\C(w_i,Y_i:1\le i\le n)=r+n\ \ge\ n+1 .
\]
In that case $Y_1,\dots,Y_n$ are algebraically independent over the field of meromorphic functions on $S$.
\end{theorem}

This is Theorem~\ref{thm:surface}.
For a list of inputs that contains some algebraic dependence the theorem has a refined form that counts a class of dependent inputs once, and that also covers sublists of the inputs (Theorems~\ref{thm:surface} and~\ref{thm:sublist}).
The hypothesis $\sup_S|w_i|>1$ holds automatically in the following cases (Corollary~\ref{cor:nobounded}).
\begin{itemize}
\item The surface $S$ carries no nonconstant bounded holomorphic function.
This includes all meromorphic inputs on $\C$, including those with an essential singularity at infinity, and every compact surface with finitely many points removed.
\item The inputs are germs on an algebraic curve, so that $r=1$.
Then $D=n+1$ for every nonspecial tuple (Theorem~\ref{thm:degone}; for disconnected $J_f$ this uses a theorem of Saleh, as explained below).
\end{itemize}

The same method gives the first case of the problem that involves no hypothesis on the inputs.

\begin{theorem}\label{thm:intro-pair}
Let $f$ be nonexceptional and let $w_1,w_2$ be nonconstant holomorphic germs.
If $(Y_1,Y_2)$ is nonspecial, then $D\ge3$.
If $D=2$ and $J_f$ is connected, then locally $w_1=v^q$ and $w_2=\eta v^p$ for a nonconstant germ $v$, positive integers $p,q$ and a root of unity $\eta$.
If $D=2$ and $J_f$ is disconnected, then $w_1$ and $w_2$ are algebraically dependent.
\end{theorem}

This is Theorem~\ref{thm:pair}.
For independent inputs the proof follows the algebraic relation to the unit circle and uses the natural boundary of the chart. Its last step is Zdunik's theorem~\cite{Zdunik00}, by which the biaccessible points of a connected Julia set that is not an interval carry no harmonic measure.
For dependent inputs with connected Julia set, the two boundary angles are compared using Proposition~\ref{pc:transfer}.

The theorems above are proved by following the relation among the outputs to the unit circle, where $\Psi$ has its natural boundary, and the following results explain why this is a real limit and not an accident of the proof.
Say that a tuple of inputs is \emph{trapped} if every connected joint meromorphic continuation of the inputs keeps all of them holomorphic of modulus less than one.
A trapped tuple never reaches the circle.

\begin{theorem}\label{thm:intro-trapped}
Let $(Y_1,\dots,Y_n)$ be a nonspecial tuple of outputs of the inputs $w_1,\dots,w_n$.
There are scales $c_i>0$ such that, with $v_i=c_iw_iY_i$ and $Z_i=\Psi(v_i)$, the enlarged tuple of inputs $(w_1,\dots,w_n,v_1,\dots,v_n)$ is trapped, its outputs $(Y_1,\dots,Y_n,Z_1,\dots,Z_n)$ are nonspecial, and the transcendence degree of the graph rises by exactly $n$.
\end{theorem}

This is Theorem~\ref{thm:trapped}.
The arity also rises by $n$, so the difference $D-n$ is preserved.
Hence the inequality $D\ge n+1$ holds for all nonspecial tuples if and only if it holds for the trapped ones.
Theorem~\ref{thm:intro-main} fails for trapped inputs: there are trapped nonspecial tuples with $D=n+1<n+r$ (Proposition~\ref{prop:boundedex}).

The class of functions for which one proves such inequalities cannot be enlarged without meeting the genuine chart.
Say that a nonconstant meromorphic germ $H$ with values in the escaping basin is a \emph{test germ} if it is algebraically dependent on its rotations $H(\xi_kw)$ by the primary roots of unity $\xi_k=e^{2\pi i/d^k}$, and if the pair $(w,\xi_kw)$ with the nonspecial pair of outputs $(H(w),H(\xi_kw))$ has graph of degree at least three (Definition~\ref{def:rg:test}).

\begin{theorem}\label{thm:intro-rigid}
Let $H$ be a test germ and let $E$ be a small closed disk on which $H$ has no pole. There is $N_0$, depending on $H$ and $E$, such that for each $N\ge N_0$ there are a nonzero constant $c$ and a nonzero rational number $q$ with $f^{\circ N}(H(w))=\Psi(cw^q)$ on $E$.
Consequently no class of functions that is algebraic under the primary rotations and satisfies the pair bound can separate the open case from the genuine chart.
\end{theorem}

This is Theorem~\ref{thm:rigid}(a) and Corollary~\ref{cor:noweaker}.

Theorem~\ref{thm:degone} also has a consequence for Saleh's classification of bialgebraic subvarieties.
Put $D_f=\{w\in\C:|w|<R_f\}$ and let $\Psi_n\colon D_f^n\to(\mathbb P^1)^n$ be the coordinatewise chart, with $\Psi(0)=\infty$.
For a coordinate set $I$, let $\pi_I$ be projection to those coordinates and let $F_I$ apply $f$ to them coordinatewise.
An irreducible closed subvariety $V\subseteq(\mathbb P^1)^n$ is $f$-special if the complementary coordinates are constant on $V$ and $F_I^a(\pi_I V)=F_I^b(\pi_I V)$ for some $I$ and integers $0\le a<b$.

\begin{theorem}\label{thm:intro-bialg}
Let $f$ be nonexceptional and let $A'$ be a local irreducible branch of an irreducible algebraic curve in $\C^n$, contained in $D_f^n$.
Then the Zariski closure of $\Psi_n(A')$ in $(\mathbb P^1)^n$ is $f$-special.
Consequently $\Psi_n(A')$ lies in an algebraic curve if and only if it lies in an irreducible $f$-special curve, and then that curve is the Zariski closure.
This holds for every Julia set of $f$.
\end{theorem}

This is Theorem~\ref{thm:bialg}.
On the finite output locus, Corollary~\ref{bi:affine} gives Saleh's Conjecture~1.10 and the classification of his Theorem~1.1 for algebraic input curves, with no hypothesis on the Julia set.
The proof follows his proof of Theorem~1.14, with Theorem~\ref{thm:degone} in place of Conjecture~1.12, and supplies one step of that proof (Remark~\ref{bi:sync}).

A further application concerns rational maps that share a periodic basin of infinity with $f$.
Let $\widehat B(f)=B_\infty\cup\{\infty\}$ be the basin of infinity on the Riemann sphere.

\begin{theorem}\label{thm:intro-basin}
Let $f$ be nonexceptional and let $r$ be a nonconstant rational map for which $\widehat B(f)$ is a periodic Fatou component.
Then $r$ is a polynomial of degree at least two, $\widehat B(f)$ is the invariant basin of infinity of $r$, and $J_r=J_f$.
There are a polynomial $q$ of degree at least two, positive integers $u,v$ and affine maps $\sigma,\tau$ with $\sigma(J_f)=\tau(J_f)=J_f$ such that $f=\sigma\circ q^{\circ u}$ and $r=\tau\circ q^{\circ v}$.
\end{theorem}

This is Theorem~\ref{thm:basin}.
The last assertion is classical once $J_r=J_f$ is known~\cite{SS95,AH96}.
For connected $J_f$ the proof uses Theorem~\ref{thm:intro-bialg}, and for disconnected $J_f$ it uses a local rigidity theorem of Ji and Xie~\cite{JX}.

Finally Section~\ref{sec:open} gives the precise statement of what remains.
Theorem~\ref{thm:equiv} gives equivalent boundary formulations of the conjecture. Proposition~\ref{thm:finite} compares trapped extensions of excess $a+1$ and $a$ that share the separate input and output ideals, all mixed polynomial identities through any fixed degree and prescribed jets of a coordinate change.

\subsection{Earlier work}
The model is the theorem of Ax~\cite{Ax71}.
If $u_1,\dots,u_n$ are germs of holomorphic functions that are linearly independent over $\Q$ modulo constants, then $\trdeg_\C\C(u,e^u)\ge n+\rk(\partial u)$.
Ax's proof studies the kernel of the map from algebraic to analytic differentials.
Huang and Ng~\cite{HN19} give a formulation for power series, and Jaoui's lecture notes~\cite{Jaoui} present the argument with Lie derivatives.
The analogue for the modular function $j$ and its first two derivatives is due to Pila and Tsimerman~\cite{PT16}.
It was extended to all Shimura varieties by Mok, Pila and Tsimerman~\cite{MPT19}.
Casale, Freitag and Nagloo~\cite{CFN20} proved Ax--Lindemann--Weierstrass theorems with derivatives for the uniformizing functions of Fuchsian groups of genus zero.
For horizontal leaves of connections, Bl\'azquez-Sanz, Casale, Freitag and Nagloo~\cite{BCFN21} obtained Ax--Schanuel theorems under a sparsity condition on the Galois group, and Freitag, Jaoui and Moosa~\cite{FJM22} pass from independence of triples of solutions of a differential equation to independence of finite lists.
In these results the chart is a uniformizing function of a group.
The B\"ottcher chart is governed instead by its functional equation, which relates the values at $w$ and $w^d$.

The one-variable input from dynamics is the classification of Becker and Bergweiler~\cite{BB93,BB95}.
A B\"ottcher or Poincar\'e chart of a rational map is differentially transcendental unless the map is conjugate to a power map, to $\pm C_d$ or, for the Poincar\'e chart, to a Latt\`es map.
Fernandes~\cite{Fer} surveys the theorem, and Di~Vizio and Fernandes~\cite{DVF} give a Galoisian proof for repelling fixed points.
Medvedev and Scanlon~\cite{MS14} describe the invariant subvarieties of split polynomial maps, and their Theorem~2.30 explains the role of pairs.
For disintegrated polynomials, which include the nonexceptional ones, their theorem reduces the skew-invariant varieties to pair relations, and we use this for monomial inputs.
Nguyen~\cite[Theorems~1.2 and~1.3]{Nguyen13} studied monomial changes of local conjugacies and common semiconjugacies of iterates.
Pakovich~\cite{Pakovich} studied algebraic curve relations for ramified Poincar\'e and B\"ottcher parametrizations.
Schmidt~\cite{Schmidt} analyses the chart near its first singularity for polynomials with disconnected Julia sets, and the loops that we use for such polynomials follow his analysis.

Saleh~\cite{Saleh} formulated analogues of the Ax--Lindemann and Ax--Schanuel theorems for the B\"ottcher coordinate of one nonexceptional polynomial.
His Conjecture~1.12 asks that the Zariski closure of the analytic graph of $n$ copies of the coordinate over an $m$-dimensional family of arguments have dimension at least $m+n$, provided the output is contained in no proper $f$-special subvariety of $\C^n$.
Remark~1.13 there gives the case $m=n$ by a product argument.
Theorem~1.15 there proves the conjecture when the Julia set is disconnected and the family of arguments is a branch of an algebraic subvariety.
His Conjecture~1.10 asserts that the Zariski closure in $\C^n$ of the finite image of an algebraic branch under the chart is $f$-special.
Theorem~1.14 shows that Conjecture~1.12 implies Conjecture~1.10, and Corollary~1.16 proves Conjecture~1.10 when the Julia set is disconnected.
His Theorem~1.1 asserts a classification of the bialgebraic subvarieties of every dimension when the Julia set is disconnected, or connected with a nondegenerate locally connected model (for the connected case see the statement on his Proposition~3.2 at the end of this subsection).
The model hypothesis excludes, for example, quadratic polynomials with a Cremer fixed point.
Theorem~\ref{thm:intro-bialg} removes this hypothesis for curves.
For $n=2$ and dependent inputs it is the earlier result that is closest to Theorem~\ref{thm:intro-pair} in the connected case, under his hypothesis on the Julia set.
Theorem~\ref{thm:intro-main} contains the statement of his Theorem~1.15 for $m=1$ when the inputs lie on a curve, and extends it to connected Julia sets, to inputs of every transcendence degree and to inputs on a Riemann surface.
In Section~\ref{sec:several} we give the case $m\ge2$ for charts with jets for pairwise independent inputs, which extends Saleh's Remark~1.13.
Since $m\le n$ in his conjecture, the cases $n=2$ are $m=1$ and $m=2$.
Remark~1.13 covers $m=2$, and Theorem~\ref{thm:intro-pair} covers $m=1$.
So Saleh's Conjecture~1.12 is now proved in full for $n=2$.
His Corollary~1.7 concerns a rational map for which the basin of infinity of $f$ is a periodic Fatou component, when $J_f$ is connected and has a nondegenerate locally connected model.
With the connected curve classification supplied by Theorem~\ref{thm:bialg}(b), his argument shows that a return map is then a polynomial with Julia set $J_f$.
The conclusion stated there, an identity with an iterative root of $f$ and a commuting linear map, does not hold in general (Remark~\ref{bi:saleh17}).
Theorem~\ref{thm:intro-basin} gives the corrected conclusion for every nonexceptional $f$.

For disconnected $J_f$, the pair theorem applies Saleh's Theorem~1.15 after proving that the inputs in a putative counterexample parametrize an algebraic curve (the last proof of Section~\ref{sec:pairs-disc}).
The pair theorem enters Lemma~\ref{tr:pairs}, and Lemma~\ref{tr:pairs} enters Lemma~\ref{su:pairhyp}, which is used in the nonspecial clauses of the main theorem.
The disconnected case of Theorem~\ref{thm:degone} uses Saleh's Theorem~1.15 directly.
For disconnected $J_f$ the finite-output assertion of Theorem~\ref{thm:intro-bialg} and its classification follow from Saleh's Corollary~1.16.
Saleh's disconnected results use the monodromy and slicing argument in his Section~7 and the reduction in his Theorem~1.14.
The printed proof of his Proposition~3.2 starts from an iterate relation of Dujardin, Favre and Gauthier~\cite[Remark~3.4]{DFG23}, whose proof there assumes the Topological Collet--Eckmann condition of their Theorem~3.1.
Proposition~3.2 enters the connected case of his Proposition~8.1, hence the connected case of his Theorem~1.1 and his Corollary~1.7, while his disconnected results (Theorem~1.15, Corollary~1.16 and the disconnected case of Theorem~1.1) do not use it.
No result of this paper depends on his Proposition~3.2, and Theorem~\ref{thm:bialg} supplies the connected classification for curves.
For connected $J_f$ the curve bound is proved here, and Section~\ref{sec:bialg} uses it in Saleh's reduction from the graph bound to specialness.

\subsection{What is needed beyond the existing methods}
The Ax method uses the logarithmic differentials of the exponential, which are invariant under every vector field.
For a B\"ottcher chart no such invariant forms exist.
The functional equation gives only the relation $\Psi(w^d)=f(\Psi(w))$ between the outputs at $w$ and at $w^d$.
For disconnected Julia sets the chart has a first singular circle, and monodromy around its points can be used.
For connected Julia sets the chart is univalent on the whole punctured disk and the unit circle is a natural boundary.
There is no monodromy to read off, and one needs another way to extract information at the circle.

Moreover, there are tuples that never see the circle.
For such tuples the relation among the outputs is an identity of germs on a surface where $\Psi$ is holomorphic and bounded, and no argument that studies continuation to the boundary has anything to start from.
We show in Theorem~\ref{thm:intro-trapped} that this case is equivalent to the whole problem.

\subsection{New ideas}
The new ingredients are the following.
\begin{enumerate}
\item \emph{Monomial transport.}
Inputs $w_i=c_iv^{p_i}$ in one rational class are moved by the shifts $\log v\mapsto\log v+h$.
The Ax argument then applies over a field that is stable under the shifts and contains the other inputs and their outputs.
The resulting rank identity (Theorem~\ref{thm:rankid}) counts the independent outputs of a rational class over that field.
\item \emph{A boundary observable.}
Near an arc of the circle the logarithm of the derivative of the chart, at scale $d^{-N}$, has a Gaussian limit law after normalization by $\sqrt N$ (Proposition~\ref{tr:gauss}).
Fluctuations of this size are classical for one phase: they are the subject of Makarov's law of the iterated logarithm for conformal maps~\cite{Makarov85} and of its dynamical counterpart for harmonic and Gibbs measures on repellers by Przytycki, Urba\'nski and Zdunik~\cite{PUZ89}, and the finite-sum step is related to Kac's central limit theorem~\cite{Kac46}.
What is new is the joint law of two boundary parametrizations, which is independent in the limit when their phases are not rationally related, for every connected Julia set, and its use to separate rational classes of inputs.
A second observable is the limit of the rescaled charts along the arc (Lemma~\ref{pc:obs}).
These distinguish pairs $(w_1,w_2)$ with $w_2$ not a monomial in $w_1$.
\item \emph{Separation by natural boundary.}
A relation over the field of meromorphic functions on a larger disk continues across the circle, and then contradicts the natural boundary of the chart (Theorem~\ref{thm:separation}).
The same idea, with loops around the first singularity, gives the independence of jets in the disconnected case (Theorem~\ref{thm:nested}).
\item \emph{Rank on a common surface.}
When the inputs are meromorphic on one surface and each leaves the unit disk, the transcendence degree of the outputs over the meromorphic functions of the surface equals the number of inequivalent entries (Theorem~\ref{thm:surface}).
\item \emph{Rigidity of the test class.}
A function with algebraic rotations and the pair bound is, after an iterate of $f$, a chart $\Psi(cw^q)$ (Theorem~\ref{thm:rigid}).
So no weaker class of functions separates the unresolved case from the genuine chart.
\item \emph{Trapped reduction.}
The feedback $v=cwY$ makes every tuple trapped and preserves $D-n$ (Theorem~\ref{thm:trapped}).
\item \emph{Equivalent forms of the remaining statement.}
The problem is equivalent to an assertion about the continuation of projected arcs at the landing points of trapped tuples, and to an assertion about samples drawn from the same landing law, the joint distribution of the boundary values of the pairs along a random radius of a disk that uniformizes a curve through the graph (Theorem~\ref{thm:equiv}).
\end{enumerate}

\subsection{Organization and notation}
Section~\ref{sec:setting} fixes the chart, special sets and the natural boundary.
Section~\ref{sec:pairs} proves the pair theorem.
Section~\ref{sec:transport} proves monomial transport, the rank identity and the case of inputs on a curve.
Section~\ref{sec:separation} proves the separation theorem and its limits.
Section~\ref{sec:several} treats inputs that depend on several parameters.
Section~\ref{sec:surface} proves the main theorem.
Section~\ref{sec:rigidity} proves the rigidity theorem.
Section~\ref{sec:trapped} proves the trapped reduction.
Section~\ref{sec:bialg} applies the input-curve theorem to Saleh's Conjecture~1.10 and the classification of bialgebraic curves, and in Subsection~\ref{bi:basin} to rational maps that share a periodic basin of infinity with $f$.
Section~\ref{sec:open} states what remains.

All fields have characteristic zero.
For a finite family $H$ of germs, $\C(H)$ is the field they generate over $\C$.
We write $\trdeg$ for transcendence degree over $\C$ unless a field is indicated.
The unit disk is $\D$.
The results concern germs and give no information about the numbers obtained by evaluating the inputs at a fixed point.
For families satisfying the hypotheses of \cite[Theorem~7.1]{LitBottcher}, that theorem bounds the order of vanishing of the series obtained by substituting the inverse charts into a polynomial. It also gives a lower bound for the absolute value at a common algebraic argument when the modulus exceeds a threshold depending on the degree, height and field degree of the test. At fixed argument, \cite[Theorems~8.1 and~8.2]{LitBottcher} gives height bounds for any relations along sufficiently late forward levels, with separate hypotheses for pairs and minimally dependent tuples.

\section{Charts, special sets and the natural boundary}\label{sec:setting}

This section fixes the objects of the paper and proves the one-variable facts that every later section uses.
These are the definition of the chart and of its escape function, the definition of a special set, the differential transcendence of the chart, and the fact that the unit circle is a natural boundary of the chart when the Julia set is connected.

\subsection{The chart}
A polynomial $f$ of degree $d\ge2$ is \emph{exceptional} if it is affinely conjugate to $X^d$ or to $\pm C_d$, where $C_d(u+u^{-1})=u^d+u^{-d}$.
Otherwise $f$ is \emph{nonexceptional}.
Throughout the paper $f$ is a nonexceptional polynomial over $\C$ of degree $d\ge2$, unless it is said that the polynomial is arbitrary.
Let $K_f$ be its filled Julia set, $J_f=\partial K_f$ its Julia set and $B_\infty=\C\setminus K_f$ the basin of infinity.

B\"ottcher's theorem~\cite[Theorem~9.1]{Milnor} gives a holomorphic function $\Psi$ on a punctured disk $0<|w|<R$ with a simple pole at $0$ and
\begin{equation}\label{eq:functional}
  \Psi(w^d)=f(\Psi(w)).
\end{equation}
It is unique up to $\Psi(w)\mapsto\Psi(\zeta w)$ with $\zeta^{d-1}=1$.
We fix one such $\Psi$, the \emph{chart}.
Its local inverse $\Phi$ at infinity is the \emph{direct coordinate}.
It satisfies $\Phi(f(y))=\Phi(y)^d$ and $\Phi(y)\to0$ as $y\to\infty$.
In the notation of the previous paragraph $\Phi=1/\phi_f$ for monic $f$.
The \emph{escape function} is $G(y)=\lim_{k\to\infty}d^{-k}\log^+|f^k(y)|$.

Milnor's theorem on the immediate basin and his connectedness criterion give the following description.

\begin{proposition}[{\cite[Theorems~9.3 and 9.5]{Milnor}}]\label{prop:domain}
There is a largest $R_f\le1$ such that $\Psi$ extends to a holomorphic function on $0<|w|<R_f$.
If $R_f=1$, then $\Psi$ is a biholomorphic map from $0<|w|<1$ onto $B_\infty$, the Julia set $J_f$ is connected, and $\infty$ is the only critical point of $f$ in $B_\infty$.
If $R_f<1$, then $J_f$ is disconnected.
\end{proposition}

Hence $R_f=1$ whenever $J_f$ is connected.
We write $R_f$ for this radius.
In the disconnected case Lemma~\ref{lem:first} shows that $\Psi$ is univalent on $0<|w|<R_f$ and that the continuation of $\Psi$ around a point of the circle $|w|=R_f$ is not trivial.

\begin{lemma}\label{lem:green}
The following hold.
\begin{enumerate}
\item[(a)] The function $G$ is continuous and subharmonic on $\C$, harmonic and positive on $B_\infty$, zero on $K_f$, and satisfies $G\circ f=dG$ and $G(y)=\log|y|+O(1)$ as $y\to\infty$. The measure $\mu_f=\Delta G/2\pi$ is a probability measure supported on $J_f$. It has no atoms, since its logarithmic potential is continuous.
\item[(b)] $G(\Psi(w))=-\log|w|$ for $0<|w|<R_f$.
\item[(c)] The constant
\begin{equation}\label{tp:L}
L=\sup_{y\in\C}|y|\,e^{-G(y)}
\end{equation}
is finite.
\item[(d)] If $R_f=1$, then $\Psi$ is bounded on $|w|\ge\tfrac12$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is classical~\cite[\S9]{Milnor}, \cite[\S3]{DM08}.
For (b), the identity theorem gives $f^k(\Psi(w))=\Psi(w^{d^k})$ throughout the punctured chart disk. The simple pole gives $\log^+|\Psi(w^{d^k})|=-d^k\log|w|+O(1)$ as $k\to\infty$. Divide by $d^k$ and use the definition of $G$.
For (c), continuity bounds $|y|e^{-G(y)}$ on compact sets, and the estimate in (a) bounds it near infinity.
For (d), (b) gives $G(\Psi(w))\le\log 2$ on $|w|\ge\frac12$, and $G(y)\ge\log|y|-C$.
\end{proof}

\subsection{Special sets}
Let $F=(f,\dots,f):\C^n\to\C^n$.
An algebraic set $W\subseteq\C^n$ is \emph{preperiodic} if $F^a(W)=F^b(W)$ for some integers $0\le a<b$.
Here and below images are replaced by their Zariski closures.

\begin{definition}\label{def:special}
A tuple $(Y_1,\dots,Y_n)$ of nonconstant germs is \emph{nonspecial} if it lies in no proper preperiodic algebraic subset of $\C^n$.
Otherwise it is \emph{special}.
\end{definition}

This is the exclusion in Saleh's conjecture~\cite[Conjecture~1.12]{Saleh}.
Saleh calls an algebraic set $f$-special if it lies in a fiber of the projection to some set of coordinates, and its projection to the other coordinates is preperiodic.
For nonconstant germs no coordinate is fixed, so the two notions agree.
The graph $Y_2=f(Y_1)$ is the basic special set.
The inputs $(s,s^d)$ have outputs on this graph, and so show that the hypothesis cannot be dropped.

\begin{lemma}\label{lem:cylinder}
Let $(Y_1,\dots,Y_n)$ be nonspecial.
Then every subtuple is nonspecial.
Equivalently, if $(Y_i)_{i\in I}$ lies in a proper preperiodic subset $W\subset\C^I$, then $(Y_1,\dots,Y_n)$ lies in the proper preperiodic subset $W\times\C^{n-|I|}$.
\end{lemma}

\begin{proof}
The map $f$ is surjective on $\C$.
So $F^a(W\times\C^{n-|I|})$ is the closure of $F_I^a(W)\times\C^{n-|I|}$, which is $\overline{F_I^a(W)}\times\C^{n-|I|}$.
Thus $F^a(W\times\C^{n-|I|})=F^b(W\times\C^{n-|I|})$ whenever $F_I^a(W)=F_I^b(W)$.
\end{proof}

\subsection{Differential transcendence of the chart}
The only analytic input from the theory of functional equations is the theorem of Becker and Bergweiler.
We state it in the form that we need.
A germ $h$ is \emph{differentially transcendental} over $\C(s)$ if $h,h',h'',\dots$ are algebraically independent over $\C(s)$.

\begin{lemma}\label{lem:chartdt}
Let $f$ be a nonexceptional polynomial.
Then $\Psi$ and $1/\Psi$ are differentially transcendental over $\C(s)$.
The direct coordinate $\Phi$ is differentially transcendental over $\C(y)$.
For every integer $p\ne0$ the function $\Phi/\Phi'$ is differentially transcendental over $\C(y)$, and so is $p\,\Phi/\Phi'$.
\end{lemma}

\begin{proof}
Let $R(x)=1/f(1/x)$.
Then $1/\Psi$ is the B\"ottcher chart of the rational map $R$ at the superattracting fixed point $0$.
By the theorem of Becker and Bergweiler~\cite[Theorem~(ii)]{BB95}, as restated by Fernandes~\cite[Theorem~3.1]{Fer}, a differentially algebraic B\"ottcher chart of a rational map forces a M\"obius conjugacy of the map to a power map $X^{\pm d}$ or to $\pm C_d$.
We show that for a polynomial this conjugacy can be taken affine, which contradicts the hypothesis on $f$.

A polynomial has a totally invariant point at infinity.
Suppose it has a finite totally invariant point $c$.
Then $f(X)=c+b(X-c)^d$ with $b\ne0$, and $f$ is affinely conjugate to a power map.
The map $X^{-d}$ has no totally invariant point, since $0$ and $\infty$ are exchanged and every other point has $d$ distinct preimages.
A polynomial that is M\"obius conjugate to $X^d$ has two totally invariant points.
So it is affinely conjugate to a power map.
A signed Chebyshev map has a unique totally invariant point, namely $\infty$.
For $d>2$ it has $d-1$ distinct finite critical points, coming from the pairs $u,u^{-1}$ with $u^{2d}=1$ and $u\ne\pm1$.
So no finite critical point has local degree $d$.
For $d=2$ the only finite critical point is $0$, and it is not fixed.
Hence a M\"obius conjugacy of a polynomial to a signed Chebyshev map sends $\infty$ to $\infty$ and is affine.
In every case $f$ would be exceptional.
So $1/\Psi$ is differentially transcendental.

Changes of argument and value by M\"obius maps preserve differential transcendence.
Let $A,B$ be M\"obius maps.
For $j\ge1$ the derivative $(A\circ F\circ B)^{(j)}$ has the form $A'(F(B(s)))B'(s)^jF^{(j)}(B(s))$ plus terms that are rational in $s$ and the lower derivatives of $F$ at $B(s)$.
The leading coefficient is a nonzero germ.
So the fields generated with the argument by the first $j$ derivatives agree.
This gives the assertion for $\Psi$.

Suppose $\Phi$ satisfied an algebraic differential equation over $\C(y)$.
Since $\Psi$ is the compositional inverse of $\Phi$, the formula for the derivatives of an inverse function gives an algebraic differential equation for $\Psi$ over $\C(s)$.
This contradicts the first part.
Finally suppose $U=p\,\Phi/\Phi'$ were differentially algebraic.
Then $\Phi'=(p/U)\Phi$ expresses $\Phi'$ as a rational function of $\Phi$ and $U$.
By induction every derivative of $\Phi$ is a rational function of $\Phi$ and the derivatives of $U$.
So the field generated by all derivatives of $\Phi$ over $\C(y)$ would be contained in a field of finite transcendence degree.
Hence $\Phi$ would be differentially algebraic, which is excluded.
\end{proof}

\subsection{The natural boundary}
When $J_f$ is connected, $\Psi$ is single valued and holomorphic on $0<|w|<1$ by Proposition~\ref{prop:domain}.
The next result says that this domain cannot be enlarged at any point of the unit circle.
It is the source of all the separation in the paper.
The unit circle is a \emph{natural boundary} if no point of the circle admits a holomorphic continuation from the disk.

\begin{proposition}\label{prop:natbdry}
Let $f$ be a nonexceptional polynomial with connected Julia set.
Then $\Psi$ is transcendental over $\C(w)$, and the unit circle is a natural boundary of $\Psi$.
\end{proposition}

\begin{proof}
Transcendence over $\C(w)$ follows from Lemma~\ref{lem:chartdt}, since an algebraic function satisfies an algebraic differential equation.
Suppose $\Psi$ extends holomorphically across one point of the unit circle.
Then it extends across an open arc $I$ of the circle.
For $\xi\in I$, a local inverse of $w\mapsto w^{d^j}$ taking $\xi^{d^j}$ to $\xi$, followed by $\Psi$ and then by $f^{\circ j}$, extends $\Psi$ across $\xi^{d^j}$.
This uses the functional equation~\eqref{eq:functional}.
For large $j$ the image of $I$ under $w\mapsto w^{d^j}$ covers the circle.
The small disks of extension centered on the circle fit together by the identity theorem, since two such disks that meet have an intersection that meets the unit disk.
By compactness $\Psi$ extends to a holomorphic function on $0<|w|<R'$ for some $R'>1$.

For a $d$th root of unity $\zeta$ we have $f(\Psi(\zeta w))=\Psi(w^d)$.
So $f\circ\Psi$ is invariant under $w\mapsto\zeta w$ on $0<|w|<R'$.
It therefore descends through $w\mapsto w^d$ to a holomorphic function on $0<|w|<R'^d$.
This function agrees with $\Psi$ on the unit disk, so it extends $\Psi$ to $0<|w|<R'^d$.
Iteration extends $\Psi$ to $\C^\times$.

Put
\[
  M(\rho)=\max\Big(1,\max_{|w|=\rho}|\Psi(w)|\Big).
\]
Choose $C\ge1$ with $\max(1,|f(v)|)\le C\max(1,|v|)^d$ for all $v$.
Then $M(\rho^d)\le C\,M(\rho)^d$.
Every $\rho\ge 2$ can be written as $\rho=r^{d^j}$ with $2\le r\le2^d$.
It follows that
\[
  \log M(\rho)\le d^j\,K\le C'\log\rho,\qquad K=\max_{2\le q\le2^d}\log M(q)+\frac{\log C}{d-1}.
\]
So $\Psi$ has polynomial growth at infinity.
By Cauchy's coefficient formula all sufficiently high Laurent coefficients vanish.
The simple pole at $0$ leaves only finitely many negative coefficients.
So $\Psi$ is a Laurent polynomial, which contradicts transcendence.
\end{proof}

\section{Pairs of inputs}\label{sec:pairs}

A pair theorem bounds the transcendence degree of the graph of two inputs and their two outputs. Two inputs are the smallest case in which the graph can fail to have the expected size, because the relation $\Psi(w^d)=f(\Psi(w))$ already produces a degree-two graph for the pair $(s,s^d)$. Every later count in this paper reduces a relation among many outputs to a relation among two. So the pair theorem is the base of the whole argument.

Let $f$, $d$, $\Psi$ and $\Phi$ be as in Section~\ref{sec:setting}. Let $w_1,w_2$ be nonconstant holomorphic germs with values in the domain of $\Psi$, and put $Y_i=\Psi(w_i)$. The graph of the pair is the field $\C(w_1,w_2,Y_1,Y_2)$.

\begin{theorem}\label{thm:pair}
Let $f$ be a complex polynomial of degree $d\ge2$, not affinely conjugate to a power map or to a signed Chebyshev polynomial. Let $\Psi$ be one inverse B\"ottcher chart in the small variable. Let $w_1,w_2$ be nonconstant holomorphic germs with values in the domain of $\Psi$. If $(Y_1,Y_2)$ is nonspecial, then
\[
  \trdeg_{\C}\C(w_1,w_2,Y_1,Y_2)\ \ge\ 3
\]
for either topology of the Julia set. If $J_f$ is connected and the graph has degree two, then locally $w_1=v^q$ and $w_2=\eta v^p$ for a nonconstant germ $v$, positive integers $p,q$ and a root of unity $\eta$. If $J_f$ is disconnected and the graph has degree two, then $w_1,w_2$ are algebraically dependent.
\end{theorem}

The degree of the graph is at least two for any pair, because $Y_1$ is transcendental over $\C(w_1)$. The proof splits by the topology of $J_f$. This section treats the connected case. Section~\ref{sec:pairs-disc} treats the disconnected case. There the dependence of the inputs is the meeting point of the two cases. For dependent inputs and disconnected $J_f$ the bound three is Saleh's Theorem~1.15~\cite{Saleh}.

For connected $J_f$ the chart extends to a univalent map on $0<|w|<1$, and Proposition~\ref{prop:natbdry} says that the unit circle is its natural boundary. We use both facts throughout. The proof has three parts. First we show that a degree-two graph forces dependent inputs, by following the algebraic relation to the boundary circle. Then we show by a dynamical limit along the circle that dependent inputs are monomials in a common germ. Finally we show that monomial inputs with a small graph give a special output pair.

\subsection{Independent inputs}\label{pc:sub-indep}

\begin{proposition}\label{pc:indep}
Let $J_f$ be connected. If $w_1,w_2$ are algebraically independent holomorphic germs with values in $0<|w|<1$, then $\trdeg_{\C}\C(w_1,w_2,Y_1,Y_2)\ge3$. No continuation hypothesis on the inputs is needed.
\end{proposition}

\begin{proof}
Suppose the degree is at most two. Both pairs $(w_i,Y_i)$ are algebraically independent, since $\Psi$ is transcendental over $\C(w)$ and substitution by $w_i$ is injective. So the degree is two. Let $X$ be the Zariski closure of the graph in $\C^4$ with coordinates $(x,y,a,b)$ for $(w_1,Y_1,w_2,Y_2)$. It is an irreducible surface. The two projections $\pi_1,\pi_2$ to the pair planes are dominant and generically finite.

\emph{Continuation.} There is a nonzero polynomial $\Xi(x,y)$ such that over $\{\Xi\ne0\}$ the map $\pi_1$ is a finite unramified cover. To see this, localize the coordinate ring of the plane so that $a,b$ become integral and then remove the branch locus. Remove also the projected closures of $\{a=0\}$ and of the rank-drop locus of $\pi_2$. Each has dimension at most one because both projections are generically finite. On each branch we have holomorphic functions $a=A(x,y)\ne0$ and $b=B(x,y)$ with $\pi_2$ of full rank. Pull the cover back by $s\mapsto(s,\Psi(s))$ on the punctured unit disk minus the discrete zero set $E$ of $\Xi(s,\Psi(s))$. This set is discrete since the pair $(s,\Psi(s))$ is Zariski dense in the plane. Let $S$ be the connected component of the pullback that contains a point of the original germ. It exists by the open mapping theorem. It is a finite covering of a path-connected base. On it, $a$ and $b$ are holomorphic and initially $|a|<1$ and $b=\Psi(a)$.

Let $S_0$ be the component of $\{|a|<1\}$ in $S$ that contains the initial germ. By the identity theorem $b=\Psi(a)$ on $S_0$. We claim $S_0=S$. At a boundary point of $S_0$ in $S$ we have $|a|=1$. Locally $a=a_0+\zeta^k$ for a coordinate $\zeta$ and some $k\ge1$. A local sector of the preimage of the disk abutting this point lies in $S_0$. Its boundary contains regular points of $a$. At such a point $b\circ a^{-1}$ extends $\Psi$ across the unit circle. This contradicts Proposition~\ref{prop:natbdry}. So $S=S_0$, and $b=\Psi(a)$ with $|a|<1$ on all of $S$.

\emph{Radial traces.} The chart is bounded on $|s|\ge1/2$, since $G(\Psi(s))=-\log|s|\le\log2$ there. So $s^k\Xi(s,\Psi(s))$ is a bounded holomorphic function on the disk for some $k$. By Fatou's theorem and boundary uniqueness, for almost every endpoint $s_1$ of the unit circle the chart has a radial limit $y_*$ and $\Xi(s_1,y_*)\ne0$. Near $(s_1,y_*)$ the cover splits, and the lift to $S$ of the terminal radial segment runs along one branch. Each such lift has a radial limit $A(s_1,y_*)$ of $a$.

Suppose some limit has modulus less than one. It is nonzero by the choice of $\Xi$, and $\Psi$ is holomorphic near it. So
\[
  \mathcal F(x,y)=B(x,y)-\Psi(A(x,y))
\]
is holomorphic near $(s_1,y_*)$. It is not identically zero. Indeed the dominant generically finite map $\pi_2$ is open at general points of $X$, whereas the graph of $\Psi$ is a curve. On the radial segment $\mathcal F(s,\Psi(s))=0$. Write $\mathcal F=(x-s_1)^m\tilde{\mathcal F}$ with $\tilde{\mathcal F}(s_1,\cdot)\not\equiv0$. Then $\tilde{\mathcal F}$ still vanishes on the segment, and $\tilde{\mathcal F}(s_1,y_*)=0$ by radial convergence. The Weierstrass preparation theorem gives a monic polynomial in $y-y_*$ with coefficients holomorphic in $x$ near $s_1$ and with the same zeros. Its square-free part over the meromorphic germs in $x$ still annihilates $\Psi$ and has nonzero discriminant. Choose a disk $\Delta$ about $s_1$ with no poles or discriminant zeros except possibly at $s_1$. The set $\Delta\cap\D$ is convex, hence simply connected. So the polynomial has holomorphic root branches there. The chart agrees with one of them on the radial segment, hence on $\Delta\cap\D$. A branch extends across every boundary point of $\Delta\cap\D$ other than $s_1$, since the roots are simple there. So $\Psi$ extends across the circle. This contradicts Proposition~\ref{prop:natbdry}.

Therefore, for almost every endpoint, every lift has $|A|=1$. Let $q$ be the degree of the cover $S\to\{0<|s|<1\}\setminus E$. Let $e_0=1,e_1,\dots,e_q$ be the elementary symmetric functions of the $q$ values of $a$ above $s$. They are bounded and holomorphic off $E$, so they extend over $E$ and $0$ by removability. They are algebraic over $\C(s,\Psi(s))$. At least one $e_j$ is transcendental over $\C(s)$. Otherwise the monic equation with these coefficients, which $w_2$ satisfies, would make $w_2$ algebraic over $\C(w_1)$. By the unit modulus of the traces, almost everywhere on the circle
\begin{equation}\label{pc:sym}
  e_j=e_q\,\overline{e_{q-j}},\qquad |e_q|=1 .
\end{equation}
Indeed $\overline{e_{q-j}}$ is the sum of products of $q-j$ numbers of modulus one, and multiplying by the full product gives the complementary products of $j$ of them.

\emph{Algebraicity over the exterior field.} Let $K_-$ be the field of meromorphic functions of bounded type on $\{|z|>1\}\cup\{\infty\}$. These are quotients of bounded holomorphic functions of $1/z$. We represent them by their radial boundary values, which exist almost everywhere. Boundary uniqueness makes the representation injective. The field $K_-$ contains $\C(z)$ and is stable under $G(z)\mapsto G(z^d)$. By \eqref{pc:sym} the trace of $e_j$ is the trace of the element $\overline{e_{q-j}(1/\bar z)}/\overline{e_q(1/\bar z)}$ of $K_-$, since $\overline{e_q}^{-1}=e_q$ on the circle.

Choose $e_j$ transcendental over $\C(z)$. Then $\C(s,e_j)$ has degree two, so $\Psi$ is algebraic over $\C(s,e_j)$. A nonzero polynomial relation transfers to radial traces. Its nonzero coefficients stay nonzero by boundary uniqueness, after clearing denominators and the pole of $\Psi$ at zero. So the trace $\psi$ of $\Psi$ satisfies a nonzero polynomial over $K_-$. Let $\mathcal R$ be the ring of measurable functions on the circle modulo null sets. Consider evaluation $K_-[Y]\to\mathcal R$ at $Y=\psi$. Its kernel is a nonzero proper ideal of a principal ideal domain. Let $\Pi(z,Y)$ be its monic generator. It is square-free, since $\mathcal R$ has no nilpotents. If $\Pi=\Pi_1^2\Pi_2$, then $(\Pi_1\Pi_2(\psi))^2=\Pi_2(\psi)\Pi(\psi)=0$, so $\Pi_1\Pi_2$ would lie in the kernel with smaller degree. Also no factor $Y-c$ with $c\in\C$ divides $\Pi$, since $\psi\ne c$ almost everywhere by boundary uniqueness.

\emph{The functional equation.} The equation $\Psi(s^d)=f(\Psi(s))$ gives $\psi(z^d)=f(\psi(z))$ almost everywhere. Pullback by $z\mapsto z^d$ preserves null sets. So $\Pi(z^d,f(\psi(z)))=\Pi(z^d,\psi(z^d))=0$ almost everywhere, and therefore
\[
  \Pi(z,Y)\ \big|\ \Pi(z^d,f(Y))\quad\text{in }K_-[Y].
\]
The coefficients of $\Pi$ are meromorphic at infinity. Let $Y_j(z)$ be its distinct convergent Puiseux roots there, with fractional powers chosen on a sector about the positive real ray. No root is a constant, since there is no factor $Y-c$. The divisibility gives a map $\sigma$ of the finite set of roots with
\begin{equation}\label{pc:perm}
  f(Y_j(z))=Y_{\sigma(j)}(z^d)
\end{equation}
as Puiseux germs. Substitution by $z^d$ multiplies exponents, as one sees on the positive ray.

Suppose a root has a finite limit at infinity. Then so do its successors, and eventually they enter a cycle. On the cycle write $Y_j(z)=p_j+\gamma_jz^{-m_j}+\cdots$ with $m_j>0$ and $\gamma_j\ne0$. Equation \eqref{pc:perm} gives $f(p_j)=p_{\sigma(j)}$ and $\ell_jm_j=d\,m_{\sigma(j)}$, where $\ell_j$ is the local degree of $f$ at $p_j$. Multiplying around a cycle of length $k$ gives $\prod\ell_j=d^k$. Since $\ell_j\le d$, every $\ell_j=d$. A polynomial of degree $d$ has at most one finite point of local degree $d$. So all $p_j$ coincide with one fixed point $p$, and $f(X)=p+c(X-p)^d$. Then $f$ is affinely conjugate to a power map, which is excluded. Hence every Puiseux root has a pole at infinity.

Put $h_j(z)=\Phi(Y_j(z))$. These are Puiseux germs vanishing at infinity. By $\Phi\circ f=\Phi^d$ and \eqref{pc:perm},
\[
  h_j(z)^d=h_{\sigma(j)}(z^d).
\]
A root on a cycle of length $k$ satisfies $h_j(z)^{d^k}=h_j(z^{d^k})$. Write its leading term as $c_jz^{-r_j}$ with $r_j>0$. A first nonconstant relative correction on the left would have strictly lower order than the first one on the right. So there is none, and $h_j=c_jz^{-r_j}$ with $c_j^{d^k-1}=1$. The same equation, read backwards along any path that feeds into a cycle, gives a monomial of the same order with $c_j^d=c_{\sigma(j)}$. So every $c_j$ has modulus one, and
\[
  Y_j(z)=\Psi(c_jz^{-r_j}),\qquad r_j\in\Q_{>0},\quad|c_j|=1 .
\]

\emph{The contradiction.} Choose a slit exterior domain on which the determinations of $z^{-r_j}$ are single-valued. There $|c_jz^{-r_j}|<1$, so the displayed expressions are holomorphic. The factorization $\Pi=\prod(Y-Y_j)$ holds there by the identity theorem. Let $\Lambda(\theta)$ denote the radial landing value of $\Psi$ at $e^{i\theta}$. For almost every $\theta$ in the interval cut out by the slit, $\Pi(e^{i\theta},\psi)=0$. So $\Lambda(\theta)=\Lambda(\arg c_j-r_j\theta)$ for some $j$. Each map $\theta\mapsto\arg c_j-r_j\theta$ has negative slope, so $\arg c_j-r_j\theta\equiv\theta\pmod{2\pi}$ only at finitely many $\theta$ in the interval. These maps pull back null sets to null sets. So for some $j$ a set of positive measure of angles $\theta$ has the same landing point as a different angle. These landing points are biaccessible. By Zdunik's theorem~\cite{Zdunik00}, the harmonic measure of the biaccessible points of a connected polynomial Julia set is zero unless the Julia set is an interval. An interval Julia set means that $f$ is conjugate to a signed Chebyshev polynomial, which is excluded. The harmonic measure is the push-forward of normalized arc length under $\Lambda$. This contradiction proves the proposition.
\end{proof}

\subsection{The boundary observable}\label{pc:sub-obs}

For dependent inputs the relation lives on a boundary arc, and we need a finer tool. We study $F(z)=\Psi(e^{iz})$ on the upper half-plane. Then $F(dz)=f(F(z))$. Put $L=F''/F'$. The key point is that the rescaled functions $d^{-j}L(x_j+d^{-j}u)$, taken along an inverse history $x_j$ of a boundary angle, converge to a nonconstant limit. This limit encodes the dynamics at the boundary point and is the observable used in the transfer proposition and in the Gaussian estimate of Section~\ref{sec:transport}.

Let $\mathbb S=\{(x_0,x_1,\dots)\in(\R/2\pi\Z)^{\N_0}:dx_{j+1}=x_j\}$ be the solenoid with its Haar probability measure. Put $Dx=dx$, coordinatewise. Then $D$ is an automorphism, and it is ergodic, since multiplication by $d$ has infinite orbits on the nonzero characters, which are indexed by $\Z[1/d]$. Write $\iota(t)=(t,t/d,t/d^2,\dots)$ modulo $2\pi$.

\begin{lemma}\label{pc:obs}
Let $J_f$ be connected and let $g(w)=\log(w^2\Psi'(w))=\sum_{n\ge0}c_nw^n$ on $\D$.
\begin{enumerate}
\item[(a)] There is $C$ with $|g'(w)|\le C(1-|w|)^{-1}$ on $\D$. Hence $\sum_{d^l\le n<d^{l+1}}|c_n|^2\le C'$ for every $l\ge0$, and for $0<\eps<1$
\[
  \frac1{2\pi}\int_0^{2\pi}|\Re g(e^{-\eps+it})|^2\,dt\ \le\ C''\,(1+\log(1/\eps)).
\]
\item[(b)] For almost every $x\in\mathbb S$ the functions $R_j(x,u)=d^{-j}L(x_j+d^{-j}u)$ converge locally uniformly on the upper half-plane to a holomorphic function $R(x,u)$. For every $b>0$ the random variable $R(x,ib)$ is bounded and not almost surely constant. Moreover, for fixed real $t$, almost surely $R(x+\iota(t),u)=R(x,u+t)$, and $R(Dx,du)=R(x,u)/d$.
\item[(c)] For almost every $x$ let $T_x$ be the primitive normalized by $T_x(i)=0$, $T_x'(i)=1$ and $T_x''/T_x'=R(x,\cdot)$. It is the locally uniform limit of the normalized maps $u\mapsto F(x_j+d^{-j}u)$, in the sense that one subtracts the value at $i$ and divides by the derivative at $i$. It is univalent and not a polynomial. Let $Q(x)=[T_x'']$ be the class of $T_x''$ modulo nonzero constant multiples. It is measurable, $Q(x+\iota(t))$ is the translate of $Q(x)$ by $t$ in $u$, and $Q(Dx)$ is the class of $u\mapsto T_x''(u/d)$. For each fixed $\kappa>0$ the class $x\mapsto[T_x''(\kappa\,\cdot)]$ is not almost surely constant.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $\Psi$ is univalent on $0<|w|<1$ and $w^2\Psi'(w)$ tends to the negative of the nonzero pole coefficient. So $w^2\Psi'$ has no zeros on $\D$, $g$ is holomorphic, and $g'$ is bounded on $|w|\le1/2$. For $|w|>1/2$ the disk of radius $\rho=(1-|w|)/2$ about $w$ lies in the punctured disk. The normalized univalent map on this disk has second coefficient of modulus at most two. Thus $|\Psi''/\Psi'(w)|\le4/\rho$. Since $g'=2/w+\Psi''/\Psi'$, we obtain the first bound. By Parseval on the circle of radius $1-1/N$, $\sum n^2|c_n|^2(1-1/N)^{2n}\le CN^2$. For $N\le n<2N$ the weight $(1-1/N)^{2n}$ is at least $e^{-8}$ for $N\ge2$. So $\sum_{N\le n<2N}|c_n|^2=O(1)$. The block $[d^l,d^{l+1})$ is covered by a bounded number of such dyadic blocks. For the mean square, sum over the blocks up to $n\approx1/\eps$ and use the decay $e^{-2n\eps}$ beyond. The constant coefficient contributes a bounded term.

(b) We first set up the landing map. The chart is bounded near the circle, so by Fatou's theorem $F(x+it)$ has a limit $a(x)$ as $t\to0^+$ for almost every $x$. The map $a$ pushes normalized arc length to the equilibrium measure $\mu_f$ of $J_f$, since $\Phi$ is a conformal map of the complement of the filled Julia set onto the exterior of the disk. We have $a(dx)=f(a(x))$. For a history $x\in\mathbb S$ put $a_j=a(x_j)$. Then $f(a_j)=a_{j-1}$. Put $b_j=f'(a_j)$, $P_j=\prod_{l\le j}|b_l|$ and $P_0=1$.

Normalize $f$ affinely to be monic. The equilibrium measure satisfies $\int\log|y-c|\,d\mu_f(y)=G(c)$. This is the classical formula, which follows from $\Delta G=2\pi\mu_f$ and the normalization at infinity. All finite critical points are nonescaping, since $J_f$ is connected. So $G=0$ at each of them, and $\log|f'|=\log d+\sum_k\log|y-c_k|$ has $\mu_f$-mean $\log d$. In particular $\log|f'|$ is integrable. The shift $x\mapsto(x_1,x_2,\dots)$ is $D^{-1}$, which is measure preserving and ergodic. Birkhoff's theorem gives $P_j=d^{j+o(j)}$ almost surely. Subtracting consecutive Birkhoff sums gives $|b_j|^{\pm1}=e^{o(j)}$.

Now fix such a history. Put $r_j=rP_j^{-1}\prod_{l\le j}(1+(3/4)^l)$. Since $a_j$ lies in the compact set $J_f$, there is $C$ with $|f(a_j+w)-a_{j-1}-b_jw|\le C|w|^2$ for $|w|\le1$. By the exponential estimates above, for $r$ small we have $Cr_j/|b_j|<(3/4)^j/(1+(3/4)^j)$ for every $j$. On $|w|\le r_j$ the error is therefore at most a fraction of $|b_jw|$ that is small enough for Rouch\'e's theorem. We get a unique simple inverse branch $h_j$ of $f$ from the disk of radius $r_{j-1}$ about $a_{j-1}$ into the disk of radius $r_j$ about $a_j$. Let $g_j=h_j\circ\cdots\circ h_1$ on the disk of radius $r$ about $a_0$, and put $H_j=(g_j-a_j)/g_j'(a_0)$. The Taylor estimate gives $|H_j-H_{j-1}|\le CP_{j-1}r_j^2$, which is summable. So $H_j$ converges locally uniformly to a holomorphic $H$ with $H(a_0)=0$ and $H'(a_0)=1$. By Hurwitz's theorem $H$ is univalent, since each $H_j$ is.

For $0<t<t_0$ the point $F(x_0+it)$ lies in the initial disk. For each $j$,
\[
  F(x_j+d^{-j}it)=g_j(F(x_0+it)).
\]
This holds first near $t=0$ by landing and local inversion, and then on the whole segment by continuation. Hence on a neighborhood of an interior subsegment, $R_j(x,\cdot)$ converges to the logarithmic derivative of the derivative of $u\mapsto H(F(x_0+u))$. By Koebe distortion on disks of radius less than $\min(\Im u,\pi)$, the functions $R_j$ are uniformly bounded on compact subsets of the half-plane. Montel's theorem and the identity theorem give locally uniform convergence everywhere. The limit is not identically zero. Otherwise $H(F(x_0+u))$ would be affine in $u$ on the half-plane and vanish at $u\to0$. Then $F(x_0+u)=H^{-1}(\beta u)$ for some $\beta$, and since $H^{-1}$ is holomorphic near $0$, the chart $\Psi$ would extend across $e^{ix_0}$. This contradicts Proposition~\ref{prop:natbdry}.

The relations are formal. Indeed $R_j(x+\iota(t),u)=R_j(x,u+t)$ after replacing $x_j$ by $x_j+d^{-j}t$, and $R_j(Dx,du)=R_{j-1}(x,u)/d$. Suppose $R(x,ib)$ were almost surely a constant $c$. Then for rational $t$, almost surely $R(x,ib+t)=c$. The set $\{ib+t\}$ has limit points, so $R(x,\cdot)\equiv c$ almost surely. The relation $R(Dx,du)=R(x,u)/d$ and the invariance of Haar measure under $D$ force $c=c/d$. So $c=0$, and $R\equiv0$, which is excluded. This proves (b).

(c) Integrating the logarithmic derivative gives the stated convergence of normalized maps. Each normalized map is univalent on compact sets for large $j$, since $F$ is univalent on strips of width $2\pi$ and the scaling shrinks these. So $T_x$ is univalent by Hurwitz's theorem and exhaustion. On a small segment, $T_x$ is an affine transform of $H(F(x_0+u))$. If $T_x$ were a polynomial, then inversion of $H$ would continue $F$ through $x_0$, contrary to Proposition~\ref{prop:natbdry}. The equivariance of $Q$ follows from the relations in (b). Suppose $x\mapsto[T_x''(\kappa\,\cdot)]$ were almost surely a constant class $[\varphi]$. Then by equivariance $\varphi(u+\kappa t)\propto\varphi(u)$ for rational $t$, hence for every real $t$ by continuity. Differentiating at $t=0$ gives $\varphi=Ce^{\lambda u}$. Equivariance under $D$ gives $[\varphi(u/d)]=[\varphi]$, which forces $\lambda=0$. So $T_x''$ is a nonzero constant and $T_x$ is quadratic, which is excluded.
\end{proof}

\subsection{Transfer to a common arc}\label{pc:sub-transfer}

Suppose two values of the chart on the upper side of a real interval satisfy a polynomial relation with holomorphic coefficients. We show that this forces the two angles to be rationally related. The argument samples the relation along the boundary at the scales $d^{-k}$ and compares the limiting rescaled functions of Lemma~\ref{pc:obs}.

\begin{proposition}\label{pc:transfer}
Let $J_f$ be connected. Let $h$ be real analytic and real valued on an open real interval, with $h'>0$. Suppose that on the upper side of the interval the functions $F(z)$ and $F(h(z))$ satisfy a polynomial relation $\mathcal P(z,F(z),F(h(z)))=0$ whose coefficients are holomorphic across the interval, and that both partial derivatives of $\mathcal P$ in the value variables are nonzero after substitution as germs. Then
\[
  h(t)=(p/q)\,t+\beta,\qquad p,q\in\Z_{>0},\quad \beta/(2\pi)\in\Q .
\]
\end{proposition}

\begin{proof}
We work on a compact subinterval of positive length and shrink it when needed.

\emph{Solving for the second value.} Both values are locally bounded, so they have nontangential limits almost everywhere by Fatou's theorem. Both substituted partials are bounded holomorphic germs on a half disk, so they have nonzero limits almost everywhere by boundary uniqueness. Near each such limiting triple we can solve $F(h(z))=B(z,F(z))$ with $B$ holomorphic and $B_y\ne0$, along the terminal vertical segment and in a neighborhood of its points.

\emph{Derivative estimates.} Write $\eps=d^{-k}$, $z=t+i\eps$, $U=F$ and $V=F\circ h$. With normalized Lebesgue measure in $t$,
\begin{equation}\label{pc:small}
  \eps|U'|\to0,\quad \eps/|U'|\to0,\quad \eps|V'|\to0,\quad \eps/|V'|\to0
\end{equation}
in probability. To see this, put $w=e^{iz}$. Then $F'(z)=iw\Psi'(w)=iw^{-1}e^{g(w)}$ with $g$ as in Lemma~\ref{pc:obs}, so $|F'|=e^{\eps}e^{\Re g(w)}$ with $|w|=e^{-\eps}$. By Lemma~\ref{pc:obs}(a) the mean square of $\Re g$ on this circle is $O(1+\log(1/\eps))$. Chebyshev's inequality gives $|\Re g|\le\frac12\log(1/\eps)$ outside a set whose probability tends to zero. This proves \eqref{pc:small} for $U'$. For $V'$ we have $V'(t+i\eps)=F'(h(t+i\eps))h'(t+i\eps)$ and $h(t+i\eps)=h(t)+i\eps h'(t)+O(\eps^2)$. The derivative $h'$ is bounded above and below, so distortion lets us compare with $F'(h(t)+i\eps h'(t))$. A change of variable $t\mapsto h(t)$ with bounded density gives the estimate.

\emph{The limit objects.} By Lemma~\ref{pc:obs}(c), $T_x$ is the limit of the normalized maps built from the history $x$. For fixed $m$, replace $k$ by $m\le k$ in the finite normalization of $T_x$ while keeping the history. The resulting error on a compact set depends only on the coordinate $x_k$. For either sample, the density of this coordinate relative to uniform measure is bounded uniformly in $k$ by the change of variable. So the probability of an error larger than $\delta$ is at most a constant times its Haar probability, which tends to zero uniformly in $k\ge m$ as $m\to\infty$ by almost sure convergence. For fixed $m$ the observable is continuous on $\mathbb S$. The bounded density estimate passes to the marginals of the limiting histories by testing against nonnegative continuous functions. Thus the finite-coordinate approximation works for those histories as well. Distortion bounds the normalized maps on each compact set, so Montel's theorem gives tightness in the topology of locally uniform convergence. The sampled normalized functions
\[
  u\mapsto F(t+\eps u),\qquad u\mapsto F(h(t)+\eps u)
\]
converge in law, jointly with $t$, to $T_{X_1}$ and $T_{X_2}$, where $(X_1,X_2)$ is a limit of the pair of sampled histories $(D^k\iota(t),D^k\iota(h(t)))$. The same holds for derivatives by Cauchy's formula.

\emph{The limiting laws of the histories.} Along a subsequence on which $D^k\iota(\beta)\to b$ in the affine case below, the joint laws of $(t,D^k\iota(t),D^k\iota(h(t)))$ converge. The limit has the uniform law in the first variable, and the last two entries are independent of it with the following laws.
\begin{itemize}
\item For nonlinear $h$, or affine $h$ of irrational slope, they are independent Haar variables.
\item For $h(t)=(p/q)t+\beta$ with $p,q$ positive integers, they are $(qX,pX+b)$ with $X$ Haar.
\end{itemize}
Indeed each Fourier test against a character reduces to a phase $d^k(rt+sh(t))$ with $r,s\in\Z[1/d]$. A nonconstant phase gives zero in the limit, by deleting small neighborhoods of its finitely many stationary points and integrating by parts. Constant phases give exactly the stated Haar integrals. Approximation by characters gives weak convergence.

\emph{Proportionality.} Put $A_k(u)=F(t+\eps u)$, $C_k(u)=F(h(t+\eps u))$ and $a_k=A_k'(i)\ne0$. On compact subsets of the half-plane, the implicit expression is valid eventually almost surely by nontangential convergence. Let $c(t)\ne0$ be the limit of $B_y$. Then $C_k(u)=B(t+\eps u,A_k(u))$ and
\[
  C_k''=\eps^2B_{zz}+2\eps B_{zy}A_k'+B_{yy}A_k'^2+B_yA_k''.
\]
By distortion, $A_k'/a_k$ and $A_k''/a_k$ are locally bounded. After division by $a_k$, the terms other than $B_yA_k''/a_k$ are bounded on each compact set by a finite random constant times $\eps^2/|a_k|+\eps+|a_k|$. This tends to zero in probability by \eqref{pc:small}, since $\eps^2/|a_k|=\eps/|F'|$ and $|a_k|=\eps|F'|$. Moreover $B_y\to c(t)$ almost surely. So
\[
  C_k''/a_k-c(t)A_k''/a_k\to0
\]
locally uniformly in probability. Write $b_k=\eps F'(h(t)+i\eps)$ and let $S_k$ be the second normalized sample. Then $C_k''/b_k=(S_k\circ h_k)''$, where $h_k(u)=(h(t+\eps u)-h(t))/\eps$. Since $h_k\to h'(t)u$ locally uniformly, the joint limit of $A_k''/a_k$ and $C_k''/b_k$ is
\[
T_{X_1}'',\qquad h'(t)^2T_{X_2}''(h'(t)\,\cdot).
\]
Both limits are nonzero holomorphic functions by Lemma~\ref{pc:obs}(c). Use the supremum norm on a fixed closed disk in the upper half-plane with nonempty interior. The norms of both normalized samples are bounded away from zero in probability, in the sense that the probability of norm at most $\delta$ tends to zero as $\delta\downarrow0$ in the limit. The displayed proportionality estimate and $c(t)\ne0$ give the same fact for $C_k''/a_k$. The norms are also tight. Taking the ratios of the norms of $C_k''/a_k$ and $C_k''/b_k$ proves tightness of $b_k/a_k$ and its reciprocal. Passing to a joint subsequential limit in the proportionality estimate now gives a nonzero scalar relating the two limiting functions. Therefore
\begin{equation}\label{pc:prop}
  Q(X_1)=[\,T_{X_2}''(h'(t)\,\cdot)\,]\quad\text{almost surely.}
\end{equation}

\emph{Conclusion.} In the first case of the list above $X_1,X_2$ are independent of each other and of $t$. For fixed $t$ the left side of \eqref{pc:prop} is a function of $X_1$ and the right side a function of $X_2$. Two independent random variables that are almost surely equal are almost surely constant. So $Q(X_1)$ would be constant, which contradicts Lemma~\ref{pc:obs}(c) with $\kappa=1$. So $h(t)=at+\beta$ with $a=p/q$ rational and positive.

In this case \eqref{pc:prop} reads $Q(qX)=[T_{pX+b}''(a\,\cdot)]$ for every cluster point $b$ of $D^k\iota(\beta)$. Compare two cluster points $b,b'$ and put $Y=pX$, a Haar variable. Let $Q_a(y)=[T_y''(a\,\cdot)]$. Then $Q_a(Y+b)=Q_a(Y+b')$ almost surely. By translation invariance of Haar measure, $Q_a(Y)=Q_a(Y+s)$ almost surely for $s=b'-b$. By Lemma~\ref{pc:obs}(c) with $\kappa=a$, $Q_a$ is not almost surely constant. So some bounded measurable scalar function $\varphi$ of $Q_a$ is not constant and has a nonzero Fourier coefficient at a nontrivial character $\chi(x)=e^{imx_l}$, $m\ne0$. The invariance $\varphi(Y+s)=\varphi(Y)$ gives $\chi(s)=1$. If $D^k\iota(\beta)\to b$ along a subsequence, then $D^{k+1}\iota(\beta)\to Db$ along it. So $b$ and $Db$ are cluster points. Hence $\chi((d-1)b)=1$, that is $m(d-1)b_l\equiv0$ modulo $2\pi$. Since $b_0=d^lb_l$, also $m(d-1)b_0\equiv0$. As $b_0$ ranges over cluster points of $d^k\beta$, we get $m(d-1)d^k\beta\to0$ modulo $2\pi$. Let $\theta_k\in(-\pi,\pi]$ represent $m(d-1)d^k\beta$. Then $\theta_k\to0$, and for large $k$ we have $|\theta_k|<\pi/d$, so $\theta_{k+1}=d\theta_k$ exactly. A sequence that tends to zero and is multiplied by $d$ at every step is eventually zero. So $m(d-1)d^k\beta\in2\pi\Z$ for large $k$, and $\beta/(2\pi)\in\Q$.
\end{proof}

\subsection{Dependent inputs and the connected case}\label{pc:sub-dep}

The last step is to turn the transfer proposition into an algebraic statement about the inputs. We first show that torsion monomial inputs with a small graph give a special tuple. This uses the classification of invariant subvarieties of Medvedev and Scanlon, and it is used again in Section~\ref{sec:transport}.

\begin{proposition}\label{pc:monomialspecial}
Let $J_f$ be connected or disconnected. Let $v$ be a nonconstant germ and let $w_i=\eta_iv^{p_i}$ for $1\le i\le n$, with roots of unity $\eta_i$ and positive integers $p_i$. Put $Y_i=\Psi(w_i)$. If $\trdeg_{\C}\C(w_i,Y_i:i\le n)<n+1$, then $(Y_1,\dots,Y_n)$ is special.
\end{proposition}

\begin{proof}
Adjoining $v$ changes no degree. Indeed $v$ is algebraic over $\C(w_1)$, and each $w_i$ is algebraic over $\C(v)$. So $\C(v,Y_1,\dots,Y_n)$ has degree at most $n$. For a tuple $\eta=(\eta_i)$ of roots of unity let $\Gamma_\eta$ be the Zariski closure in $\C^{1+n}$ of the germ $\{(v,\Psi(\eta_iv^{p_i}))\}$. It is irreducible, and the case of the proposition is $\dim\Gamma_\eta\le n$.

Let $\Theta(v,y)=(v^d,f(y_1),\dots,f(y_n))$. It is a finite map. Since $f(\Psi(\eta_iv^{p_i}))=\Psi(\eta_i^d(v^d)^{p_i})$, the map $\Theta$ sends the germ of $\Gamma_\eta$ onto the germ of $\Gamma_{\eta^d}$, by the identity theorem. By finiteness, $\Theta(\Gamma_\eta)=\Gamma_{\eta^d}$ and the dimensions agree. The roots of unity $\eta_i$ have finite order, so the sequence $\eta,\eta^d,\eta^{d^2},\dots$ is eventually periodic. So there are $a<b$ with $\Gamma_{\eta^{d^a}}=\Gamma_{\eta^{d^b}}$. Let $Z$ be the union of the closures $\Gamma_{\eta^{d^k}}$ for $a\le k<b$. Then $\Theta(Z)=Z$.

Apply Medvedev and Scanlon~\cite[Theorem~2.30]{MS14} with the identity automorphism to the invariant variety $Z$ and the map $\Theta$. The theorem treats a component of a skew-invariant variety over an algebraically closed field of characteristic zero. Here the map is the product of the power map on the first coordinate and of $f$ on the others. A nonexceptional polynomial is disintegrated. So each component of $Z$ splits as a product of the first coordinate line and an output variety $W_k\subset\C^n$, since the projection to the first coordinate is dominant. All the components have dimension at most $n$, so $\dim W_k\le n-1$. Put $F=(f,\dots,f)$. The set $W=\bigcup W_k$ is a proper subset of $\C^n$ with $F(W)=W$.

The outputs of the original tuple lie in the projection of $\Gamma_\eta$, which is contained in $F^{-a}(W)$. This set is proper, since $F$ is surjective and finite. It satisfies $F^a(F^{-a}(W))=W$ and $F^{a+1}(F^{-a}(W))=F(W)=W$. So it is preperiodic, and the outputs are special.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair} for connected $J_f$]
Suppose the graph has degree two. By Proposition~\ref{pc:indep} the inputs are algebraically dependent. So $w_1,w_2$ have transcendence degree one and parametrize an algebraic curve. Normalize its projective closure and use the two meromorphic coordinates $w_1,w_2$ on it. Passing to a regular point and a local parameter preserves every identity and nonidentity by the open mapping theorem. Let $k$ be the field of meromorphic functions of the curve. It is finite over $\C(w_1)$ and over $\C(w_2)$. So each $Y_i$ is transcendental over $k$, by the one-variable transcendence of $\Psi$. The field $k(Y_1,Y_2)$ has degree one over $k$. So $Y_2$ is algebraic over $k(Y_1)$, and their relation is generated by an irreducible polynomial $\mathcal P$ in two variables over $k$. Both partials of $\mathcal P$ are nonzero after substitution, by characteristic zero and minimality.

Let $\Omega$ be the component containing the germ of the set where $|w_1|<1$ and $|w_2|<1$ on the curve, with zeros of the inputs allowed. The functions $Y_i=\Psi\circ w_i$ are meromorphic on $\Omega$, since $\Psi$ is single valued on the punctured disk. So the relation $\mathcal P(Y_1,Y_2)=0$ holds on $\Omega$. The set $\Omega$ is proper with nonempty boundary, since a bounded holomorphic function on a compact surface is constant. Locally each level set $\{|w_i|=1\}$ is a finite union of real analytic arcs, by the power normal form of $w_i$ at its critical points. Away from critical points the arcs of the two levels either coincide or meet discretely. So there is a regular boundary arc of $\Omega$ on which one input has modulus one and the other either has modulus one throughout or is strictly inside. We choose it to avoid the poles of the coefficients of $\mathcal P$, the zeros of the inputs and the critical points.

A lone boundary input is impossible. Suppose $|w_1|=1$ on the arc and $|w_2|<1$ there. Then $Y_2$ is meromorphic across the arc, so $\mathcal P(Y_1,Y_2)=0$ is a polynomial equation for $Y_1$ with coefficients meromorphic across the arc. Its square-free part has a nonzero discriminant, since $\partial\mathcal P/\partial Y_1\ne0$. Away from isolated discriminant zeros its roots are holomorphic near the arc. Using $w_1$ as a local coordinate, $\Psi$ would extend across a point of the unit circle. This contradicts Proposition~\ref{prop:natbdry}. The same argument applies with the roles exchanged.

So both inputs have modulus one on the arc. In a common upper-side coordinate $z$ write $w_1=e^{iz}$ and $w_2=e^{ih(z)}$. Both inputs map the inside of $\Omega$ into the disk, so $h$ is real analytic on the arc with $h'>0$. The relation reads $\mathcal P(z,F(z),F(h(z)))=0$ with coefficients holomorphic across the arc after clearing poles. Proposition~\ref{pc:transfer} gives $h(t)=(p/q)t+\beta$ with $\beta/(2\pi)\in\Q$. So $w_2^q=e^{iq\beta}w_1^p$ on the arc, with $e^{iq\beta}$ a root of unity. By uniqueness this identity holds on the curve. At a regular point where $w_1\ne0$ choose a local root $v$ with $v^q=w_1$. Then $w_2^q=\eta_0v^{pq}$, so $w_2=\zeta\eta_1v^p$ with $\zeta^q=1$ and $\eta_1^q=\eta_0$ fixed. Put $\eta=\zeta\eta_1$. Then $w_1=v^q$ and $w_2=\eta v^p$ with $\eta$ a root of unity. This is the stated form.

Finally let $(Y_1,Y_2)$ be nonspecial. By Proposition~\ref{pc:monomialspecial} with $n=2$ and $\eta_1=1$, a pair of the form $(v^q,\eta v^p)$ with graph degree $2<3$ is special. This contradicts nonspeciality. So the graph has degree at least three.
\end{proof}

\subsection{Disconnected Julia sets}\label{sec:pairs-disc}

Assume now that the Julia set $J=J_f$ is disconnected. In this case the pair theorem has a different shape. The input pair must first be shown to be algebraically dependent, and then the dependent case is Saleh's Theorem~1.15.
The proof that a graph of degree two forces dependent inputs replaces the natural boundary by the Green function.
The idea is to continue the input $x$ as a function of the output $y$ over the universal cover of the basin of infinity. The modulus of $x$ is then $e^{-G(y)}$, and the phase is free on a dense set.
This produces a branch of the second pair along which the Green function of the output $b$ is $-\log|a|$. Near a point of the Julia set this identity can hold only if $|a|=1$ and $b$ lies in $J$.
The resulting rigidity of $a$ is incompatible with the independence of the inputs.

Write $K=\{G=0\}$ for the filled Julia set, $\Omega=\C\setminus K$ for the basin of infinity and $\mu$ for the equilibrium measure. The escape rate $G$ is continuous on $\C$, harmonic on $\Omega$, and $\mu=\Delta G/2\pi$ in the sense of distributions. The set $K$ is the complement of the connected set $\Omega$, and $J=\partial K$ is the support of $\mu$. Since $G$ is continuous, the logarithmic potential of $\mu$ is continuous and $\mu$ has no atoms.

\begin{lemma}\label{lem:pd:green}
Let $J$ be disconnected.
\begin{enumerate}
\item[(a)] The measure $\mu$ gives full mass to the set of points of $J$ whose component in $J$ is a point. Such a point is also a component of $K$.
\item[(b)] Let $y_0\in J$ be a singleton component of $J$. There are Jordan domains $W_1\Supset W_2\Supset\cdots$ containing $y_0$ with $\bigcap_k W_k=\{y_0\}$, with $\partial W_k=\{G=\varepsilon_k\}\cap\overline{W_k}$ for regular values $\varepsilon_k\downarrow 0$, and with $W_k\cap\Omega$ connected. The period of the one-form $-2\partial G$ along $\partial W_k$ is $\pm 2\pi i\,\mu(W_k)$, and $\mu(W_k)>0$.
\item[(c)] Either no nonempty relatively open subset of $J$ lies in a smooth real arc, or $J$ lies on a real line.
\item[(d)] In the second case of (c), after an affine change of the coordinate $y$ the set $J$ lies in $\R$, $K=J$ and $G(\bar y)=G(y)$. Moreover $J$ contains no interval.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The first assertion is DeMarco and McMullen \cite[Theorem~3.2]{DM08}. Let $y_0$ be a singleton component of $J$. Take regular values $\varepsilon_k\downarrow0$ of $G$, which exist because the critical values of $G$ in $\Omega$ form a discrete set in $(0,\infty)$. Let $W_k$ be the component of $\{G<\varepsilon_k\}$ containing $y_0$. By the maximum principle for $G$ it is simply connected, and its boundary is the regular level curve $\{G=\varepsilon_k\}\cap\partial W_k$, a Jordan curve. After a subsequence the curves $\partial W_k$ converge in the Hausdorff metric to a continuum $C$. Points of $\partial W_k$ have $G=\varepsilon_k\to0$ and lie in $\Omega$, so $C\subset K$ and $C$ consists of limits of points of $\Omega$. Hence $C\subset J$. Let $K_0$ be the component of $K$ containing $y_0$. Every $p\in\partial K_0$ belongs to $J$. An open disk about $p$ contained in $K$ would lie in $K_0$, contradicting $p\in\partial K_0$. Choose an escaping point arbitrarily close to $p$. It lies outside $W_k$ for all large $k$, whereas $p\in W_k$. The segment between them meets $\partial W_k$, so $p\in C$. Since $y_0\in J=\partial K$ and $y_0\in K_0$, we have $y_0\in\partial K_0\subset C$. The continuum $C$ is connected and lies in $J$, so $C\subset\{y_0\}$. Thus $\partial K_0=\{y_0\}$. A compact connected set with one boundary point is a point. So $K_0=\{y_0\}$.

(b) The sets $\overline{W_k}$ are nested compact connected sets. Their intersection is connected and lies in $K$, so it is the component $K_0=\{y_0\}$. Hence $\bigcap_kW_k=\{y_0\}$. To see that $W_k\cap\Omega$ is connected, take $u\in W_k\setminus K$. The set $\Omega$ is connected and contains a neighborhood of infinity. So there is a path in $\Omega$ from $u$ to infinity. Its first exit from $W_k$ is a point of $\partial W_k$, reached through $W_k\cap\Omega$. The collar $\{\varepsilon_k-\delta<G<\varepsilon_k\}\cap W_k$ is an annulus, hence connected. So every point of $W_k\cap\Omega$ is joined to this collar inside $W_k\cap\Omega$.

Let $\nu$ be the outward normal on $\partial W_k$. Green's formula gives $\int_{\partial W_k}\partial_\nu G\,ds=2\pi\mu(W_k)$. The form $-2\partial G$ is $d\log x$ for any local branch $x$ with $|x|=e^{-G}$. Its period along $\partial W_k$ is therefore $\pm2\pi i\,\mu(W_k)$ by the Cauchy--Riemann equations. Finally $y_0\in\operatorname{supp}\mu$, so $\mu(W_k)>0$. Also $\mu(W_k)\to\mu(\{y_0\})=0$.

(c) and (d) Suppose a nonempty relatively open subset of $J$ lies in a smooth arc. Bergweiler and Eremenko \cite[Theorem~2]{BE} then show that $J$ lies in a generalized circle. If this is a finite circle, then $f$ maps $J$ into $J$, and by real analytic uniqueness $f$ maps the circle into itself. A polynomial that maps a circle into itself is, in coordinates centered at the center of the circle, a monomial, since $|f|$ is constant on the circle. This is the excluded case. So $J$ lies on a line, and we normalize the line to be $\R$. Then $K=J$, since the complement of a compact subset of a line is connected. The function $G(\bar y)$ is the escape rate of the polynomial $\bar f(y)=\overline{f(\bar y)}$, and $f$ has real coefficients after the normalization because $f(J)\subset J\subset\R$ and $J$ is infinite. Uniqueness of the Green function gives $G(\bar y)=G(y)$. If $J$ contained an interval $I_0$, then $I_0$ would be relatively open in $J\subset\R$. So $\mu(I_0)>0$. But $I_0$ is contained in a nondegenerate component of $J$, and by (a) almost every point of $J$ is a singleton component. This is a contradiction.
\end{proof}

\begin{lemma}\label{lem:pd:unique}
Let $J$ be disconnected. Let $\Delta$ be a disk meeting $J$ and let $\varphi$ be real analytic on $\Delta$ with $\varphi=0$ on $J\cap\Delta$.
\begin{enumerate}
\item[(a)] If no nonempty relatively open subset of $J$ lies in a smooth arc, then $\varphi\equiv0$ on $\Delta$.
\item[(b)] If $J\subset\R$ and $\varphi$ is a real analytic function on a real interval $\Delta\cap\R$ meeting $J$, then $\varphi\equiv0$ on that interval.
\end{enumerate}
\end{lemma}

\begin{proof}
(b) The Julia set has no isolated points, so $J\cap\Delta$ has an accumulation point. One-variable uniqueness gives the claim.

(a) If $\varphi$ vanishes identically near one point of $J\cap\Delta$, then $\varphi\equiv0$ on $\Delta$ by analytic continuation. Suppose this does not happen. Then $\varphi$ has a finite vanishing order at every point of $J\cap\Delta$, and the order is at least one. Let $m$ be the least vanishing order on $J\cap\Delta$, attained at $p$. At every point of $J\cap\Delta$ all derivatives of $\varphi$ of order below $m$ vanish. Some derivative $\psi$ of order $m-1$ has $\nabla\psi(p)\ne0$. Then $\psi$ vanishes on $J\cap\Delta$, so $J$ near $p$ lies in the smooth arc $\{\psi=0\}$. This contradicts the hypothesis.
\end{proof}

The next lemma is the continuation observation. It controls the identity $G(b)=-\log|a|$ along a whole surface. It is used again in the proof of Lemma~\ref{lem:bound}.

\begin{lemma}\label{lem:contobs}
Let $J$ be disconnected. Let $S$ be a connected Riemann surface, let $a$ be a nonvanishing holomorphic function on $S$ and let $b$ be a nonconstant holomorphic function $S\to\C$. Suppose $G(b)=-\log|a|>0$ on a nonempty open subset of $S$. Then $G(b)=-\log|a|>0$ on all of $S$. In particular $|a|<1$ and $b(S)\subset\Omega$.
\end{lemma}

\begin{proof}
Let $U$ be the connected component of $b^{-1}(\Omega)$ that contains the given open set. On $U$ the functions $G\circ b$ and $h=-\log|a|$ are harmonic, and they agree on an open set. So they agree on $U$ and $h>0$ on $U$. Suppose $U\ne S$. Since $S$ is connected, $U$ has a boundary point $p$ in $S$. Then $b(p)\in K$, so $G(b(p))=0$. By continuity $h(p)=0$.

The harmonic function $h$ is not constant near $p$, since $h>0$ on $U$ near $p$ and $h(p)=0$. By the local structure of a nonconstant harmonic function, the zero set of $h$ near $p$ is a finite union of real analytic arcs through $p$. The complement is a union of sectors on which $h$ alternates in sign. Let $\Sigma$ be a sector with $h>0$ that meets $U$. We claim $\Sigma\subset U$. The set $\Sigma\cap U$ is open and nonempty. Let $q\in\Sigma$ be a limit of points $u\in U$. Then $G(b(u))=h(u)\to h(q)>0$. By continuity $G(b(q))=h(q)>0$, so $q\in b^{-1}(\Omega)$. Since $q$ lies in the closure of $U$, it lies in $U$. So $\Sigma\cap U$ is relatively closed, and $\Sigma\subset U$ because $\Sigma$ is connected.

Choose a point $q'$ on a boundary arc of $\Sigma$ that is neither $p$ nor a critical point of $b$, and at which $\nabla h\ne0$. Such points exist since the critical points of $b$ are discrete. Then $h(q')=0$, and $G(b(q'))=\lim G(b(u))=h(q')=0$ for $u\to q'$ inside $\Sigma$. Let $N$ be a small disk about $q'$ on which $b$ is biholomorphic. Write $\gamma=b(\{h=0\}\cap N)$ and let $N_+=b(\Sigma\cap N)$. Then $\gamma$ is a smooth arc of points of $K$ that are limits of points of $\Omega$, so $\gamma\subset J$. On $N_+$ the function $G$ equals $h\circ b^{-1}$. It is positive and harmonic, it tends to zero at $\gamma$, and its normal derivative along $\gamma$ is nonzero and has a fixed sign, since $\nabla h(q')\ne0$.

Let $u_+$ be the function equal to $G$ on $N_+$ and to $0$ on the other side of $\gamma$ in $b(N)$. By Green's formula its distributional Laplacian is $|\partial_\nu G|\,ds$ on $\gamma$, a positive measure. The function $G-u_+$ is continuous and nonnegative. It vanishes on $N_+\cup\gamma$ and is subharmonic on the other side, where it equals $G$. So it is subharmonic, because at the points of $\gamma$ the value $0$ is at most every mean value. Hence $\Delta G\ge\Delta u_+$ on $b(N)$, and $\mu(\gamma)>0$. The arc $\gamma$ is connected and contained in $J$. So every point of $\gamma$ lies in a nondegenerate component of $J$. By Lemma~\ref{lem:pd:green}(a) the set of such points is $\mu$-null. This contradicts $\mu(\gamma)>0$. Hence $U=S$.
\end{proof}

We now prove the key step of the disconnected pair theorem. Throughout, $w_1,w_2$ are nonconstant holomorphic germs with values in the punctured chart disk, and $Y_i=\Psi(w_i)$.

\begin{proposition}\label{prop:pd:indep}
Let $J$ be disconnected. If $w_1,w_2$ are algebraically independent, then $\trdeg_\C\C(w_1,w_2,Y_1,Y_2)\ge3$.
\end{proposition}

\begin{proof}
We argue by contradiction and assume the degree is at most two.

\emph{The cover.} Each pair $(w_i,Y_i)$ is algebraically independent, since $\Psi$ is transcendental over $\C(s)$ and substitution of a nonconstant germ is injective. So the Zariski closure $X$ of $(w_1,Y_1,w_2,Y_2)$ is an irreducible surface, and both projections to the coordinate planes are dominant and generically finite. Write $(x,y)$ for the first pair and $(a,b)$ for the second. There is a nonzero polynomial $H(x,y)$ such that, over $\{H\ne0\}$, the first projection is a finite unramified cover, the function $a$ does not vanish and the map $(a,b)$ is a local biholomorphism on $X$. This uses localization of the coordinate ring to make $a,b$ integral, removal of the branch locus and of the projected closure of $\{a=0\}$, which is proper by dimension, and the generic finiteness of the second projection. Over this set each local branch gives holomorphic functions $a=A(x,y)\ne0$ and $b=B(x,y)$.

\emph{Continuation of $x$.} The one-form $-2\partial G$ is holomorphic on $\Omega$. Let $\widetilde\Omega$ be the universal cover of $\Omega$. Exponentiating a primitive of $-2\partial G$ on $\widetilde\Omega$ continues the initial input to a holomorphic function $x$ on $\widetilde\Omega$ with $|x|=e^{-G(y)}$ and $d\log x=-2\partial G$. The graph $\{(x(\tilde y),y)\}$ is a holomorphic leaf. Near infinity its phase is a constant times that of the direct coordinate $\Phi$, so each leaf is Zariski dense in the first plane. The function $H(x(\tilde y),y)$ is therefore not identically zero, and its zeros are discrete. Remove them. The remaining surface $\widetilde\Omega'$ is connected. Pull back the cover. The connected component $S$ of the pullback that contains the original germ is a finite covering of $\widetilde\Omega'$, and it surjects onto it. On $S$ the function $a$ is holomorphic and nonvanishing, and $b$ is nonconstant, since $(a,b)$ is a local biholomorphism. Initially $|a|<1$ and $b=\Psi(a)$, so $G(b)=-\log|a|>0$ there.

\emph{Phases.} Fix $y\in\Omega$. The points of $\widetilde\Omega$ above $y$ carry the phases $\arg x(\tilde y)$ of one fiber. These form a coset of a subgroup of the circle, namely the group generated by the periods of $-2\partial G$ divided by $2\pi i$. Let $y_0\in J$ be a singleton component, which exists by Lemma~\ref{lem:pd:green}(a). By Lemma~\ref{lem:pd:green}(b) the loops $\partial W_k$ lie in $\Omega$ and give periods $\pm2\pi i\mu(W_k)$ with $0<\mu(W_k)\to0$. So the phase group contains infinitely many nontrivial elements. An infinite subgroup of the circle has an infinite closed subgroup as its closure. So it is dense. The same holds for every $y\in\Omega$, because the group is the same. Lemma~\ref{lem:contobs} applied to $a,b$ on $S$ shows that $G(b)=-\log|a|>0$ holds on all of $S$. Hence for every $y\in\Omega$ and every phase $\theta$ in a dense set, some branch above $(x,y)=(e^{-G(y)+i\theta},y)$ satisfies the strict identity $G(B)=-\log|A|>0$. By continuity and finiteness, for every $\theta$ at least one branch satisfies the weak identity $G(B)=-\log|A|$.

\emph{One branch on a parameter box.} Choose a singleton $y_0$ as above and a unit $x_0=e^{i\theta_0}$ with $H(x_0,y_0)\ne0$. This is possible, because $H(\cdot,y_0)\equiv0$ for only finitely many $y_0$. Near $(x_0,y_0)$ the cover splits into finitely many branches $(A_j,B_j)$. Choose a regular piece $W=W_k$ about $y_0$ and an interval $I$ about $\theta_0$ so small that $x=e^{-G(y)+i\theta}$ stays in the neighborhood for $y\in W\cap\Omega$ and $\theta\in I$. The parameter box $P=(W\cap\Omega)\times I$ is connected. Let $C_j\subset P$ be the closed set where branch $j$ satisfies the weak identity. By the previous paragraph the dense set of reachable parameters lies in $\bigcup_jC_j$. A finite union of closed sets is closed, so $P=\bigcup_jC_j$. By Baire's theorem some $C_j$ has interior. On that interior $|A_j|<1$ at a dense set of points. Indeed, if $|A_j|=1$ on an open set of $P$, choose a local holomorphic leaf $x(y)$ through an interior parameter of that open set. Its phase varies continuously with $y$, so $A_j(x(y),y)$ has constant modulus for nearby $y$. So it is constant along a leaf. A leaf lifted to $X$ is Zariski dense, since the cover is finite. So $A_j$ would be constant on $X$. This contradicts that $(a,b)$ has full rank. Therefore the set $T$ of points of $P$ near which branch $j$ satisfies the strict identity is nonempty and open.

To see that $T$ is closed in $P$, take a limit point $(y_*,\theta_*)$. On a small disk $\Delta$ about $y_*$ fix a holomorphic determination $x_*(y)$ of modulus $e^{-G(y)}$ and phase $\theta_*$ at $y_*$. Use local coordinates $(y,\vartheta)$ with $x=e^{i\vartheta}x_*(y)$. Choose approaching points of $T$ with offsets $\vartheta_k\to0$. On each of these slices Lemma~\ref{lem:contobs} gives the strict identity throughout $\Delta$. At offset zero the weak identity follows by continuity. If $B_j$ never escaped on that slice, $A_j$ would have constant modulus one on a leaf, which was just excluded. The strict identity therefore holds on the whole zero slice by Lemma~\ref{lem:contobs}. Shrink $\Delta$ so its closure lies in that slice's region of strict positivity. The difference of the two sides is then real analytic on a product neighborhood of $(y_*,0)$. If infinitely many distinct offsets approach zero, uniqueness in $\vartheta$ gives an identity there. If the approaching offsets are eventually zero, openness of $T$ at one of those points supplies an interval of offsets, and Lemma~\ref{lem:contobs} propagates the identity across the disk at each such offset. Thus $(y_*,\theta_*)\in T$. Since $P$ is connected, $T=P$. So one branch $(A,B)=(A_j,B_j)$ satisfies the strict identity
\[
G\big(B(e^{-G(y)+i\theta},y)\big)=-\log\big|A(e^{-G(y)+i\theta},y)\big|>0
\qquad (y\in W\cap\Omega,\ \theta\in I).\label{pd:strict}
\]

\emph{Singleton boundary values.} Let $y_1\in W\cap J$ be a singleton component and $\theta\in I$. We claim that
\begin{equation}\label{pd:bdry}
|A(e^{i\theta},y_1)|=1,\qquad B(e^{i\theta},y_1)\in J .
\end{equation}
Letting $y\to y_1$ in \eqref{pd:strict} through $\Omega$ gives $G(B_1)=-\log|A_1|$ for $A_1=A(e^{i\theta},y_1)$ and $B_1=B(e^{i\theta},y_1)$. So $|A_1|\le1$, with equality if and only if $B_1\in K$. Moreover $B_1$ is a limit of points $B(\cdot)\in\Omega$, so $B_1\in K$ implies $B_1\in J$. It remains to exclude $|A_1|<1$, that is $B_1\in\Omega$. Suppose $B_1\in\Omega$. Then
\[
E(y,s,\theta)=G\big(B(e^{-s+i\theta},y)\big)+\log\big|A(e^{-s+i\theta},y)\big|
\]
is real analytic for $y$ near $y_1$ and for $(s,\theta)$ near $(0,\theta)$. By \eqref{pd:strict} it vanishes at $s=G(y)$ for every escaping $y$ near $y_1$. Expand $E=\sum_{k\ge0}E_k(y,\theta)s^k$. Letting $y\to y^*\in J$ gives $E_0(y^*,\theta)=0$ for all $y^*\in J$ near $y_1$.

Consider first the case in which no nonempty relatively open subset of $J$ lies in a smooth arc. Lemma~\ref{lem:pd:unique}(a) gives $E_0(\cdot,\theta)\equiv0$ near $y_1$. Now $E/s$ is real analytic and vanishes at $s=G(y)>0$. The same argument gives $E_1\equiv0$, and inductively every $E_k\equiv0$. Hence $E\equiv0$ near $(y_1,0,\theta)$. In the other case $J\subset\R$ by Lemma~\ref{lem:pd:green}(c). Restrict $y$ to the real axis. Real points of $\Omega$ approach every point of $J$, and the same induction works with Lemma~\ref{lem:pd:unique}(b). It gives $E\equiv0$ for real $y$ in an interval about $y_1$ and for $(s,\theta)$ near $(0,\theta)$.

In both cases the identity $G(B(x,y))=-\log|A(x,y)|$ holds for $x$ in an open complex set and for $y$ in an open set or, in the line case, in a real interval. Fix a generic such $y$. The functions $A(\cdot,y)$ and $B(\cdot,y)$ are algebraic in $x$. If $B(\cdot,y)$ is constant in $x$, then $|A(\cdot,y)|$ is constant, so $A(\cdot,y)$ is constant. For generic such $y$ this gives $A_x=B_x=0$ on an open set. By holomorphy $A_x=B_x\equiv0$, so $A$ and $B$ are functions of $y$ alone. This contradicts that $(a,b)$ has full rank. If $B(\cdot,y)$ varies with $x$, then near a point where $B\in\Omega$ we have $G=-\log|\Phi|$ for a local branch of the direct coordinate $\Phi$. So $|A|=|\Phi(B)|$. The ratio $A/\Phi(B)$ is holomorphic of constant modulus, hence a constant phase. Then $\Phi(B)$ is algebraic over $\C(x)$. Since $B(\cdot,y)$ is a nonconstant algebraic function, $\C(x)$ is algebraic over $\C(B)$. So the local direct coordinate $\Phi$ would be an algebraic function. Its continuation to infinity is the transcendental germ $\Phi$, a contradiction. Hence $B_1\notin\Omega$. This proves \eqref{pd:bdry}.

\emph{Conclusion in the case with no smooth arc in $J$.} By Lemma~\ref{lem:pd:green}(a) the singleton points are dense in $J\cap W$. Since $A$ is continuous, \eqref{pd:bdry} gives $|A(e^{i\theta},y)|=1$ for all $y\in J\cap W'$ and $\theta\in I$, where $W'\Subset W$ is a small disk about $y_0$. Fix $\theta$. The function $\varphi=|A(e^{i\theta},\cdot)|^2-1$ is real analytic on $W'$ and vanishes on $J\cap W'$. Lemma~\ref{lem:pd:unique}(a) gives $\varphi\equiv0$. So $|A(e^{i\theta},y)|=1$ for all $y$ in $W'$. For fixed $\theta$ the function $y\mapsto\log A(e^{i\theta},y)$ is holomorphic with zero real part, so it is constant. Thus $A_y(e^{i\theta},y)=0$ for $\theta\in I$ and $y\in W'$. The function $A_y$ is holomorphic in $(x,y)$ and vanishes on the product of an arc and an open set, so $A_y\equiv0$.

\emph{Conclusion in the line case.} Now $J\subset\R$ and $K=J$. By \eqref{pd:bdry} the map $\theta\mapsto B(e^{i\theta},y_1)$ is continuous with values in $J\subset\R$. Its image is connected, and $J$ contains no interval by Lemma~\ref{lem:pd:green}(d). So the image is a point. Hence $B_x(\cdot,y_1)$ vanishes on an arc, and so identically, for every singleton $y_1\in J\cap W'$. These $y_1$ accumulate in $W'$. For fixed $x$ the function $B_x(x,\cdot)$ is holomorphic and vanishes on them, so $B_x\equiv0$ and $B=B(y)$. Take $W'$ symmetric about $y_0$, which we may take real. Since $B(J\cap W')\subset J\subset\R$, uniqueness gives $\overline{B(\bar y)}=B(y)$.

For every $y\in W\cap\Omega$ the modulus $|A(x,y)|$ is constant along the phase arc, by \eqref{pd:strict} and because $B$ does not depend on $x$. Differentiating $\log|A|$ in $\theta$ shows that $xA_x/A$ is real along each arc. On a fixed holomorphic leaf $y\mapsto(x(y),y)$ this holomorphic function of $y$ is real, hence constant. A leaf lifted to $X$ is Zariski dense, so the algebraic function $xA_x/A$ is a real constant $r$. Therefore $A=x^rC(y)$ locally, with $C$ holomorphic and nonvanishing. Now \eqref{pd:strict} gives
\[
\log|C(y)|=rG(y)-G(B(y))\qquad(y\in W\cap\Omega).
\]
The right side is invariant under $y\mapsto\bar y$, by $G(\bar y)=G(y)$ and the symmetry of $B$. The left side is harmonic on the symmetric disk $W'$, so it is even across $\R$ and its normal derivative on $\R$ vanishes. On $J\cap W'\subset\R$ the right side is zero, since $G(y)=0$ and $B(y)\in J$. A real analytic function of one variable that vanishes on a set with an accumulation point vanishes on the whole interval, so $\log|C|=0$ on the real interval of $W'$. Together with the vanishing normal derivative, harmonic uniqueness gives $\log|C|\equiv0$ on $W'$. Hence $C$ is a constant and $xA_x=rA$, $A_y=0$.

\emph{End of the proof.} In both cases $A_y=0$ on a nonempty open set. The relation $da=A_x\,dx+A_y\,dy$ holds for the algebraic differentials on $X$, because $x,y$ are independent and the coefficients are the analytic partial derivatives of the algebraic function $a$. So $da$ is a multiple of $dx$ in the space of algebraic differentials of $\C(X)$. By the formula $\dim\Omega=\trdeg$, the field $\C(x,a)$ has transcendence degree one. Hence $w_1=x$ and $w_2=a$ are algebraically dependent over $\C$, contrary to the assumption.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:pair} for a disconnected Julia set]
Let $(Y_1,Y_2)$ be nonspecial and suppose $\trdeg_\C\C(w_1,w_2,Y_1,Y_2)\le2$. Each pair $(w_i,Y_i)$ already has degree two, so equality holds and $\C(w_1,w_2,Y_1,Y_2)$ is algebraic over $\C(w_1,Y_1)$. Proposition~\ref{prop:pd:indep} shows that $w_1,w_2$ are algebraically dependent. This is the second assertion of the theorem. Both inputs are nonconstant, so $\trdeg_\C\C(w_1,w_2)=1$. The inputs therefore parametrize a branch of an irreducible algebraic curve. Pass to its normalization and to a regular point. A local parameter there gives the inputs as holomorphic germs of one variable and preserves every algebraic identity and nonidentity. Saleh's Theorem~1.15 \cite{Saleh} applies to this branch, since $J$ is disconnected and the input image is a branch of an irreducible algebraic variety. It gives $\trdeg_\C\C(w_1,w_2,Y_1,Y_2)\ge3$ for the nonspecial pair. This contradicts the assumption. Hence the degree is at least three.
\end{proof}

\section{Monomial transport and the rank over shifted fields}\label{sec:transport}

This section proves that inputs in one rational class cannot hide an algebraic relation among their outputs.
The device is a translation.
Let $w=c\,e^{p\zeta}$ be an input and let $h=2\pi i/d^k$.
The translate $w(\zeta+h)$ is a $d^k$-th root of unity times $w$.
The output at the translated input is then a root of $f^{k}(T)=f^{k}(Y)$, so it is algebraic over the original output.
A relation among outputs of one class therefore transports to a relation among the translates.
Letting $k\to\infty$ and differentiating in the shift turns the relation into a first order differential equation for the velocity of the chart.
That velocity is differentially transcendental by the theorem of Becker and Bergweiler, and the equation cannot hold.

Throughout, $f$ is nonexceptional with chart $\Psi$, direct coordinate $\Phi$ and escape rate $G$ as in Section~\ref{sec:setting}.
Inputs are nonconstant holomorphic germs with values in the punctured chart disk, and $Y_i=\Psi(w_i)$.
The results hold for both topologies of the Julia set unless the connectedness of $J_f$ is stated.

\subsection{Rational classes, the velocity and pairs}\label{tr:sec:classes}

Two inputs $w_i,w_j$ are \emph{proportional} if there are nonzero integers $a,b$ with $a\,dw_i/w_i=b\,dw_j/w_j$.
Equivalently $w_i^{a}=c\,w_j^{b}$ for a constant $c\ne0$.
This is an equivalence relation on a finite list of inputs.
Its classes are the \emph{rational classes}.

\begin{lemma}\label{tr:straight}
Let $I_0$ be a rational class and let $\zeta_0$ be a point where the inputs of $I_0$ are holomorphic, nonzero and have nonzero derivative.
There is a local coordinate $\zeta$ at $\zeta_0$, constants $c_i\in\C^\times$ and nonzero integers $p_i$ such that $w_i=c_ie^{p_i\zeta}$ for all $i\in I_0$.
\end{lemma}

\begin{proof}
Fix $i_0\in I_0$.
For $i\in I_0$ choose nonzero integers $a_i,b_i$ with $a_i\,d\log w_i=b_i\,d\log w_{i_0}$.
Let $q$ be the product of the $|a_i|$, so that $qb_i/a_i\in\Z$ for all $i$.
Put $\zeta=q^{-1}\log w_{i_0}$ for a local branch.
Then $d\log w_i=(b_i/a_i)\,q\,d\zeta$, so $p_i=qb_i/a_i$ is a nonzero integer and $w_i=c_ie^{p_i\zeta}$.
The function $\zeta$ is a local coordinate because $dw_{i_0}\ne0$.
\end{proof}

Fix a rational class with the coordinate of Lemma~\ref{tr:straight}.
Write $U_i(x)=p_i\,\Phi(x)/\Phi'(x)$ for the \emph{velocity} of the chart.
Since $\Phi(Y_i)=w_i$ and $\Psi'(\Phi(x))=1/\Phi'(x)$, the output satisfies
\begin{equation}\label{tr:velocity-eq}
  \frac{dY_i}{d\zeta}=p_i\,w_i\,\Psi'(w_i)=U_i(Y_i).
\end{equation}

\begin{lemma}\label{tr:velocity}
For every nonzero integer $p$ the function $U=p\,\Phi/\Phi'$ is not differentially algebraic over $\C(x)$ on any open disk where it is defined.
\end{lemma}

\begin{proof}
This follows from Lemma~\ref{lem:chartdt}. A differential polynomial identity on a disk continues to the connected domain of the coordinate by the identity theorem.
\end{proof}

\begin{lemma}\label{tr:pairs}
Let $(Y_1,\dots,Y_n)$ be nonspecial and let $i\ne j$ lie in one rational class.
Then $Y_i,Y_j$ are algebraically independent over $\C$.
\end{lemma}

\begin{proof}
The pair $(Y_i,Y_j)$ is nonspecial by Lemma~\ref{lem:cylinder}.
Since $w_j^{a}=c\,w_i^{b}$, the input $w_j$ is algebraic over $\C(w_i)$.
Theorem~\ref{thm:pair} gives $\trdeg_\C\C(w_i,w_j,Y_i,Y_j)\ge3$.
Hence $\trdeg_\C\C(w_i,Y_i,Y_j)\ge3$, so $w_i,Y_i,Y_j$ are algebraically independent.
\end{proof}

\subsection{Germs, shifts and coefficient fields}\label{tr:sec:fields}

We treat the interior and the boundary at once.
In the \emph{interior setting} $\mathcal F$ is the field of germs of meromorphic functions at a point $\zeta_0$, and the variable is $\zeta$.
In the \emph{boundary setting} $J_f$ is connected.
We use the notion of a regular arc.

\begin{definition}\label{tr:arcdef}
A \emph{regular arc} is a triple $(V,\gamma,(w_i)_{i\in A})$.
Here $V$ is an open disk in the $z$-plane centered at a real point, $\gamma=V\cap\R$, and $V^+=V\cap\{\Im z>0\}$.
Each $w_i=e^{ia_i(z)}$ with $a_i$ holomorphic on $V$, real on $\gamma$, with $a_i'>0$ on $\gamma$ and $\Im a_i>0$ on $V^+$.
For connected $J_f$ the outputs on $V^+$ are $Y_i=\Psi(w_i)$. For disconnected $J_f$ we use the continued germs specified in Theorem~\ref{thm:arcsurf}.
For $x_0\in\gamma$ let $\mathcal M_{x_0}$ be the field of germs at $x_0$ of meromorphic functions on neighborhoods of $x_0$ in $\C$.
Let $\mathcal F_{x_0}$ be the fraction field of the ring of germs at $x_0$ of holomorphic functions on $U^+=U\cap\{\Im z>0\}$ for discs $U$ about $x_0$.
This ring is a domain, since $U^+$ is connected.
The field $\mathcal M_{x_0}$ embeds in $\mathcal F_{x_0}$.
Outputs are \emph{independent over the meromorphic germs across $\gamma$} if for every $x_0\in\gamma$ they are algebraically independent over $\mathcal M_{x_0}$ inside $\mathcal F_{x_0}$.
\end{definition}

For a rational class of active inputs the coordinate of Lemma~\ref{tr:straight} becomes $\zeta=iz$ after a real analytic change of the coordinate on $\gamma$.
Precisely, let $\alpha_i=a_i'$ for $i$ in the class.
Then $\alpha_i/\alpha_{i_0}$ is a positive rational constant $p_i/p_{i_0}$.
Put $x=a_{i_0}/p_{i_0}$.
Then $a_i=p_ix+\beta_i$ with positive integers $p_i$ and real constants $\beta_i$.
The function $x$ is a coordinate on a neighborhood of $\gamma$ with $x'>0$ on $\gamma$.
We call it the \emph{class coordinate}.
In it $w_i=e^{i\beta_i}e^{ip_ix}$, which is the form $c_ie^{p_i\zeta}$ with $\zeta=ix$.

A field $K\subset\mathcal F$ containing the class functions $e^{\zeta}$ is \emph{shift-stable} if for every finite subset $S\subset K$ there is $\delta>0$ with the following property.
For every $h\in2\pi i\,\Z[1/d]$ with $|h|<\delta$ and every $s\in S$ the translate $s(\zeta+h)$ is a germ in $\mathcal F$ and lies in $K$.
In the boundary setting $\zeta=ix$ and the allowed shifts are $x\mapsto x+2\pi u$ with $u\in\Z[1/d]$.
For example $\C(e^\zeta)$ is shift-stable.
So is the field generated over $\C(e^\zeta)$ by all germs $s(\zeta+h)$, $h\in2\pi i\Z[1/d]$, $|h|<\delta_0$, where $s$ runs over a fixed finite family.
In the boundary setting $\mathcal M_{x_0}$ and the field generated by $\mathcal M_{x_0}(e^{ix})$ and shifted outside outputs are shift-stable.

\subsection{Exact transport}\label{tr:sec:transport}

\begin{proposition}\label{tr:core}
Let $\mathcal F$ be a germ field as above, either interior or boundary.
Let $I_0$ be a finite family of inputs $w_j=c_je^{p_j\zeta}$ with $p_j\in\Z\setminus\{0\}$ and outputs $Y_j=\Psi(w_j)$ in $\mathcal F$.
Let $K\subset\mathcal F$ be shift-stable.
Assume that

\medskip
\noindent(P)\quad any two distinct outputs $Y_i,Y_j$ with $i,j\in I_0$ are algebraically independent over $\C$.
\medskip

Then for every $I\subset I_0$,
\begin{equation}\label{tr:rank}
  \trdeg_K K(Y_i:i\in I)=\#\{i\in I:\ Y_i\text{ is transcendental over }K\}.
\end{equation}
\end{proposition}

\begin{proof}
Let $T$ be the set of $i\in I$ with $Y_i$ transcendental over $K$.
The other outputs are algebraic over $K$, so it suffices to show that $(Y_i)_{i\in T}$ are algebraically independent over $K$.
Suppose not.
Choose a minimal dependent sublist of $(Y_i)_{i\in T}$.
It has size $m=r+1\ge2$, since every single output is transcendental.
Relabel it $Y_1,\dots,Y_r,Y_m$.
Let $P(\zeta,x_1,\dots,x_r,y)$ be an irreducible polynomial over $K$ in $x_1,\dots,x_r,y$ with $P(Y_1,\dots,Y_r,Y_m)=0$.
Its coefficients are germs of functions of $\zeta$.
By minimality $Y_1,\dots,Y_r$ are independent over $K$.
Each variable of $P$ has nonzero partial derivative along the germ.
Indeed $Y_i$ is algebraic over $K(Y_k:k\ne i)$, and the partial of an irreducible polynomial in its own variable is a nonzero polynomial of lower degree.
Characteristic zero gives that it does not vanish on the germ.

Choose a point $\zeta_1$ of the domain, in the interior setting equal to $\zeta_0$ and in the boundary setting a point of $V^+$ near $x_0$.
We require $\Psi'(w_j(\zeta_1))\ne0$ and $w_j(\zeta_1)$ in the punctured chart disk.
By the implicit function theorem there is a holomorphic $A(\zeta,x)$ on a polydisk about $(\zeta_1,Y_1(\zeta_1),\dots,Y_r(\zeta_1))$ with $P(\zeta,x,A)=0$ and $A(\zeta,Y_1(\zeta),\dots,Y_r(\zeta))=Y_m(\zeta)$.
Write $A_i=\partial A/\partial x_i$.
Then $A_i=-P_{x_i}/P_y\ne0$.

\emph{Translation.}
For small complex $h$ put $R_{j,h}(x)=\Psi(e^{p_jh}\Phi(x))$ near $Y_j(\zeta_1)$.
Here $\Phi$ is the local inverse of $\Psi$.
Then $Y_j(\zeta+h)=R_{j,h}(Y_j(\zeta))$.
Let $h_k=2\pi i/d^k$.
The functional equation gives
\[
  f^{k}(R_{j,h_k}(x))=\Psi\big((e^{p_jh_k}\Phi(x))^{d^k}\big)=\Psi(\Phi(x)^{d^k})=f^{k}(x),
\]
because $e^{p_jh_kd^k}=1$.
So $R_{j,h_k}$ is a root of $f^{k}(T)=f^{k}(x)$.
It is algebraic over $\C(x)$.

The coefficients of $P$ form a finite set $S\subset K$.
By shift-stability there is $k_0$ such that for $k\ge k_0$ the translates $s(\zeta+h_k)$ lie in $K$.
Let $L_k\subset K$ be the field generated by $S$ and these translates.
Put
\begin{equation}\label{tr:identity}
  E(h,\zeta,x)=P^{(h)}\big(\zeta,R_{1,h}(x_1),\dots,R_{r,h}(x_r),R_{m,h}(A(\zeta,x))\big),
\end{equation}
where $P^{(h)}$ has the coefficients of $P$ translated by $h$.
This is holomorphic in $(h,\zeta,x)$ on a small polydisk.
We claim $E(h_k,\cdot,\cdot)\equiv0$ for $k\ge k_0$.

Fix such $k$.
The function $E(h_k,\zeta,x)$ is algebraic over $L_k(x)$ in the free variables $x$.
Indeed the $R_{j,h_k}$ are algebraic over $\C(x_j)$, and $A$ is algebraic over $L_k(x)$ as a root of $P$.
Suppose $E(h_k,\cdot,\cdot)\not\equiv0$.
Let $Q(x,T)=T^s+\cdots+q_0(x)$ be its minimal polynomial over $L_k(x)$.
Then $q_0\ne0$.
Clear denominators, so $q_0$ is a nonzero polynomial over $L_k$ in $x$.
Substitute $x_i=Y_i(\zeta)$.
Then $A=Y_m$, and the translated original identity $P^{(h_k)}(\zeta,Y_1(\zeta+h_k),\dots,Y_m(\zeta+h_k))=0$ shows that $E(h_k,\zeta,Y(\zeta))=0$.
Hence $q_0(Y_1,\dots,Y_r)=0$.
This is a nonzero relation over $K$.
It contradicts the independence of $Y_1,\dots,Y_r$.
In the boundary setting the relation holds on an open subset of the connected set $U^+$.
So it holds as a relation of germs in $\mathcal F_{x_0}$.

\emph{Differentiation in the shift.}
Since $E(h_k,\cdot,\cdot)\equiv0$ for a sequence $h_k\to0$, the identity theorem in $h$ gives $E(h,\cdot,\cdot)\equiv0$ for all small $h$.
Differentiate at $h=0$.
We have $\partial_hR_{j,h}(x)|_{h=0}=p_j\Psi'(\Phi(x))\Phi(x)=U_j(x)$.
Using $A_i=-P_{x_i}/P_y$ and $A_\zeta=-P_\zeta/P_y$, where $P_\zeta$ is the derivative of the coefficients, we obtain on the polydisk
\begin{equation}\label{tr:diff}
  U_m(A)=A_\zeta+\sum_{i=1}^{r}A_i\,U_i(x_i).
\end{equation}

\emph{Elimination.}
Suppose $r\ge2$.
Apply $A_2\partial_{x_1}-A_1\partial_{x_2}$ to \eqref{tr:diff}.
The left side contributes $U_m'(A)A_1A_2-U_m'(A)A_2A_1=0$.
Hence
\[
  A_1A_2\,U_1'(x_1)-A_1A_2\,U_2'(x_2)+\sum_{i=1}^{r}(A_2A_{i1}-A_1A_{i2})\,U_i(x_i)+(A_2A_{\zeta1}-A_1A_{\zeta2})=0.
\]
Freeze $\zeta$ and $x_2,\dots,x_r$ at generic values with $A_1A_2\ne0$.
All derivatives of $A$ are rational functions of $x$, of $A$ and of the values at the frozen point of the coefficients of $P$ and their derivatives.
So the coefficients are algebraic over $\C(x_1)$.
The terms $U_i(x_i)$ for $i\ge2$ and $U_2'(x_2)$ are constants.
We get a first order linear equation
\[
  A_1A_2\,U_1'+(A_2A_{11}-A_1A_{12})\,U_1+g=0
\]
with $g$ and the coefficients algebraic over $\C(x_1)$ and with leading coefficient $A_1A_2\ne0$.
Let $E_1$ be the algebraic closure of $\C(x_1)$ inside the meromorphic germs.
It is closed under derivation and has finite transcendence degree.
The equation puts $U_1'$ in $E_1(U_1)$.
Hence $U_1$ is differentially algebraic over $\C(x_1)$.
This contradicts Lemma~\ref{tr:velocity}.

Suppose $r=1$.
Then \eqref{tr:diff} reads $U_2(A)=A_\zeta+A_1U_1(x)$.
Assume first $A_\zeta\not\equiv0$.
Apply $A_\zeta\partial_x-A_1\partial_\zeta$.
The left side gives $U_2'(A)A_\zeta A_1-U_2'(A)A_1A_\zeta=0$.
We obtain
\[
  A_\zeta A_1\,U_1'(x)+(A_\zeta A_{11}-A_1A_{1\zeta})\,U_1(x)+(A_\zeta A_{\zeta1}-A_1A_{\zeta\zeta})=0.
\]
Freeze $\zeta$ at a generic point.
The coefficients are algebraic over $\C(x)$ and the leading one is nonzero.
This contradicts Lemma~\ref{tr:velocity} as before.
Assume $A_\zeta\equiv0$.
Then $A=A(x)$ and $P(\zeta',x,A(x))=0$ for every $\zeta'$ in the polydisk.
Choose $\zeta'$ outside the poles of the coefficients and the zero set of one nonzero coefficient. Then $P(\zeta',\cdot,\cdot)$ is a nonzero polynomial with constant coefficients.
It vanishes at $(Y_1(\zeta),Y_2(\zeta))$ for all $\zeta$.
So $Y_1,Y_2$ are algebraically dependent over $\C$.
This contradicts (P).
\end{proof}

\begin{remark}\label{tr:flag-core}
The proof uses nonspeciality only through (P).
It does not use the theorem for outputs outside $I_0$, which are absorbed in the field $K$.
\end{remark}

We now prove the monomial transport theorem.
Two inputs of the form $c\,v^{p}$ and $c'v^{p'}$ with a common germ $v$ and integers $p,p'\ne0$ are proportional.
So the whole tuple below is one rational class.

\begin{theorem}[Monomial transport]\label{thm:transport}
Let $v$ be a nonconstant holomorphic germ.
Let $w_i=c_iv^{p_i}$ for $1\le i\le n$, with $c_i\in\C^\times$ and $p_i\in\Z\setminus\{0\}$, take values in the punctured chart disk.
If $(Y_1,\dots,Y_n)$ is nonspecial, then
\[
  \trdeg_\C\C(w_i,Y_i:1\le i\le n)=n+1
\]
for either topology of $J_f$.
Suppose $J_f$ is connected.
Let $(V,\gamma,(w_i)_{i\le n})$ be a regular arc with $w_i=c_iv^{p_i}$ for a nowhere zero holomorphic function $v$ on $V$, so that all inputs have modulus one on $\gamma$ and enter the chart from the same side.
Then the outputs are algebraically independent over the meromorphic germs across $\gamma$.
\end{theorem}

\begin{proof}
\emph{The graph.}
At a regular point of $v$ with $v\ne0,\infty$ use $\zeta=\log v$ as a coordinate.
Then $w_i=c_ie^{p_i\zeta}$.
Take $K=\C(e^\zeta)$.
This field is shift-stable.
Put $\mathcal F$ the germs of meromorphic functions at the point.
By Lemma~\ref{tr:pairs} the condition (P) holds.
Each $Y_i$ is transcendental over $K$.
Otherwise $Y_i=\Psi(w_i)$ would be algebraic over $\C(w_i)$ because $e^\zeta$ is algebraic over $w_i$.
Then $\Psi$ would be algebraic over $\C(x)$, contradicting Lemma~\ref{lem:chartdt}.
Proposition~\ref{tr:core} with $I=\{1,\dots,n\}$ gives $\trdeg_KK(Y_1,\dots,Y_n)=n$.
The field $\C(w_i)$ has transcendence degree $1$ and $K$ is algebraic over it.
Hence $\trdeg_\C\C(w_i,Y_i)=1+n$.

\emph{The arc.}
All inputs have modulus one on $\gamma$.
Write $w_i=e^{ia_i}$.
Then $a_i=p_iu+\theta_i$ for $u=-i\log v$ and real constants $\theta_i$.
Since $\Im(p_iu)$ is constant on $\gamma$, after subtracting a constant we may take $u$ real on $\gamma$.
The condition $a_i'>0$ forces $u'\ne0$ and all $p_i$ of the sign of $u'$.
Replace $u$ by $-u$ if necessary.
Then $a_i=p_i'x+\theta_i$ with positive integers $p_i'$ and $x$ a class coordinate.
Fix $x_0\in\gamma$ and $K=\mathcal M_{x_0}(e^{ix})$.
Then (P) holds by Lemma~\ref{tr:pairs}.
Proposition~\ref{tr:core} gives $\trdeg_KK(Y_1,\dots,Y_n)$ equal to the number of $Y_i$ transcendental over $K$.
It remains to show that every $Y_i$ is transcendental over $K$.

Suppose $Y_i$ satisfies a nonzero polynomial over $K$.
Clearing denominators and taking a minimal polynomial, we may assume it is separable and has coefficients that are meromorphic on a disc $U$ about $x_0$.
Then the leading coefficient and the discriminant are nonzero meromorphic functions on $U$.
Choose $x_1\in\gamma\cap U$ at which they and the coefficients are holomorphic and nonzero.
The roots of the polynomial at $x_1$ are distinct and finite in number.
The chart is bounded near $|w|=1$ since $\Psi$ maps $\D$ onto the complement of the filled Julia set.
So $Y_i$ is bounded on $U^+$.
It is continuous and takes values in the set of roots.
Hence on a small disk about $x_1$ it coincides with one holomorphic root branch.
This branch is holomorphic across $\gamma$.
Since $x\mapsto e^{ip_i'x+i\theta_i}$ is a local biholomorphism near $x_1$, the chart $\Psi$ extends holomorphically across a neighborhood of $e^{ia_i(x_1)}$ on the unit circle.
This contradicts Proposition~\ref{prop:natbdry}.
\end{proof}

\begin{remark}\label{tr:invariant}
The assumption of nonspeciality cannot be dropped.
The pair $(s,s^d)$ has $Y_2=\Psi(s^d)=f(Y_1)$.
Its graph field is $\C(s,\Psi(s))$ of degree $2<3$.
It is the invariant graph that the nonspecial hypothesis excludes.
\end{remark}

\subsection{The rank over shifted fields}\label{tr:sec:rank}

Outputs of one class may coexist with outputs of other classes.
We let the other classes act as coefficients, together with all their small primary translates.
The next theorem says that the outputs of the chosen class stay independent over this larger field as far as each is individually free.

\begin{theorem}[Rank identity]\label{thm:rankid}
Let $(Y_1,\dots,Y_n)$ be the outputs of inputs $w_1,\dots,w_n$, let $I_0$ be a rational class, and let $\zeta$ be the coordinate of Lemma~\ref{tr:straight}, with $w_i=c_ie^{p_i\zeta}$ for $i\in I_0$.
For $\delta>0$ let $K_\delta$ be the field generated over $\C(e^\zeta)$ by the germs $w_k(\zeta+h)$ and $Y_k(\zeta+h)$ for $k\notin I_0$ and $h\in2\pi i\Z[1/d]$ with $|h|<\delta$.
Let $K$ be $K_\delta$ or any shift-stable field containing $K_\delta$.
\begin{enumerate}
\item[(a)] Suppose the tuple is nonspecial.
Then for every $I\subset I_0$ the identity \eqref{tr:rank} holds.
\item[(b)] The identity \eqref{tr:rank} holds under the weaker hypothesis that any two distinct outputs $Y_i,Y_j$ with $i,j\in I_0$ are algebraically independent over $\C$.
\item[(c)] Suppose $J_f$ is connected.
Let $(V,\gamma,(w_i)_{i\in A})$ be a regular arc and let $I_0\subset A$ be a rational class with class coordinate $x$.
Fix $x_0\in\gamma$.
Let $K_\delta$ be generated over $\mathcal M_{x_0}(e^{ix})$ by the germs $w_k(x+h),Y_k(x+h)$ for $k\in A\setminus I_0$ and $h\in2\pi\Z[1/d]$, $|h|<\delta$.
Let $K$ be $K_\delta$ or any shift-stable field containing it.
Then \eqref{tr:rank} holds under the hypothesis (b), and so if the outputs of $I_0$ form a nonspecial tuple.
\end{enumerate}
\end{theorem}

\begin{proof}
The field $K_\delta$ is shift-stable.
A finite subset uses finitely many shifts $s_1,\dots,s_l$ with $|s_j|<\delta$.
Translation by $h$ with $|h|<\delta-\max|s_j|$ gives the shifts $s_j+h$, which are allowed.
Translation also keeps $\C(e^\zeta)$ and $\mathcal M_{x_0}$.
So Proposition~\ref{tr:core} applies in all three cases once (P) is known.
Under (a) the condition (P) is Lemma~\ref{tr:pairs}.
It is the hypothesis in (b).
In (c) the class of $I_0$ is nonspecial by assumption, or satisfies (P).
\end{proof}

\begin{remark}\label{tr:enlarge}
Locally shift-stable meromorphic enlargements are allowed in (a) and (c), as stated.
This is what is needed when the coefficients are meromorphic functions on a Riemann surface, as in Section~\ref{sec:surface}.
\end{remark}

\subsubsection*{Least counterexamples}

\begin{proposition}\label{tr:least}
Assume there is a nonspecial tuple with $D=\trdeg_\C\C(w_i,Y_i)\le n$, and let $n$ be the least arity of such a tuple.
Then $D=n$ and every deletion has degree $n$.
The graph field is finite over the field generated by any deletion.
For every rational class $I_0$, every $\delta>0$ and every $i\in I_0$, the output $Y_i$ is algebraic over $K_\delta$.
\end{proposition}

\begin{proof}
A deleted tuple is nonspecial by Lemma~\ref{lem:cylinder}.
By minimality it has degree at least $(n-1)+1=n$.
It is contained in the full graph field, so $D\ge n$.
Hence $D=n$ and each deletion has degree $n$.
Both fields are finitely generated of the same transcendence degree, so the extension is finite.

Fix $i\in I_0$.
The graph field is algebraic over the field generated by the pairs with index $k\ne i$.
So $Y_i$ is algebraic over $K_\delta(Y_j:j\in I_0\setminus\{i\})$.
The inputs of $I_0$ are algebraic over $\C(e^\zeta)$.
Let $T$ be the set of indices of $I_0$ whose outputs are transcendental over $K_\delta$.
If $i\in T$ then $\trdeg_{K_\delta}K_\delta(Y_j:j\in I_0)=|T|$ by Theorem~\ref{thm:rankid}(a).
Removing $Y_i$ lowers the right side to $|T|-1$.
But the left side does not drop, since $Y_i$ is algebraic over the other outputs.
This is a contradiction.
So $Y_i$ is algebraic over $K_\delta$.
\end{proof}

\subsection{Derivative separation at a connected boundary}\label{tr:sec:sep}

For the arcs we need quantitative information about the chart near its natural boundary.
In this subsection $J_f$ is connected.
Then $\Psi$ is univalent on $\D$ with a simple pole at $0$.
Put $F(z)=\Psi(e^{iz})$ for $\Im z>0$.
Then $F(dz)=f(F(z))$ and $F$ has period $2\pi$.
Write $L=F''/F'$.
Let
\[
  g(w)=\log\big(w^2\Psi'(w)\big)=\sum_{n\ge0}c_nw^n
\]
for a branch on $\D$.
This is holomorphic and zero-free since $w^2\Psi'(w)\ne0$ and $w^{2}\Psi'(w)\to-\lim w\Psi$ at $0$.
By $F'(z)=ie^{-iz}\exp g(e^{iz})$ we have
\begin{equation}\label{tr:logF}
  \log|F'(z)|=\Re g(e^{iz})+\Im z,\qquad L(z)=ie^{iz}g'(e^{iz})-i.
\end{equation}
Univalence of $1/\Psi$ gives the estimate $|g'(w)|\le C_0/(1-|w|)$ on $\D$.
This is the standard distortion theorem for univalent functions applied to $1/\Psi$ and to $w/(1/\Psi)$.
Parseval on the circle $|w|=1-1/N$ then gives
\begin{equation}\label{tr:band}
  \sum_{N\le n<2N}|c_n|^2\le C_1\qquad(N\ge2).
\end{equation}
Indeed $\sum n^2|c_n|^2r^{2n}\ll(1-r)^{-2}$, so the dyadic sum at $r=1-1/N$ is bounded.
Summing over dyadic ranges gives, for $l\ge0$,
\begin{equation}\label{tr:band2}
  \sum_{d^l\le n<d^{l+1}}|c_n|^2\le C_1'.
\end{equation}

We use the solenoid.
Let $S=\{x=(x_0,x_1,\dots)\in(\R/2\pi\Z)^{\N_0}:\ dx_{j+1}=x_j\}$ with Haar probability.
Each coordinate $x_j$ is uniformly distributed.
For $x\in S$ put $R_j(x,u)=d^{-j}L(x_j+d^{-j}u)$ for $\Im u>0$.
Lemma~\ref{pc:obs} gives two facts.
First, for Haar-almost every $x$ the functions $R_j(x,\cdot)$ converge locally uniformly on the upper half-plane to a holomorphic function $R(x,\cdot)$.
Second, for every $b>0$ the random variable $R(x,ib)$ is not almost surely constant.
Distortion on the disks $|u-u_0|<\Im u_0$ bounds the functions by $|R_j(x,u)|\le C_2/\Im u$.

\begin{proposition}\label{tr:gauss}
Let $\mathbb I$ be a compact real interval of positive length and let $a,b$ be real analytic on a neighborhood of $\mathbb I$ with $a'>0$, $b'>0$.
Assume that there is no identity $ma+nb=\mathrm{const}$ with integers $m,n$ both nonzero.
Let $E\subset\mathbb I$ be measurable of positive measure and let $t$ be uniform on $E$.
Put $\eps_N=d^{-N}$.
Then there is $\sigma>0$ depending only on $f$ such that, as $N\to\infty$,
\[
  \frac1{\sqrt N}\Big(\log\big|(F\circ a)'(t+i\eps_N)\big|,\ \log\big|(F\circ b)'(t+i\eps_N)\big|\Big)
  \Longrightarrow(G_1,G_2),
\]
where $G_1,G_2$ are independent centered real Gaussian variables of variance $\sigma^2$.
\end{proposition}

\begin{remark}\label{tr:classical}
A Gaussian law with the scaling $\sqrt N$ for $\log|\varphi'|$ at distance $d^{-N}$ from the boundary is classical for a single phase.
Makarov~\cite{Makarov85} proves a law of the iterated logarithm for the logarithm of the derivative of a conformal map near the boundary.
Przytycki, Urba\'nski and Zdunik~\cite{PUZ89} use a law of the iterated logarithm for Birkhoff sums with respect to Gibbs measures, which include harmonic measure, to compare harmonic and Hausdorff measures on repellers of holomorphic maps.
The finite-sum step below is the analogue, for two phases, of the central limit theorem of Kac~\cite{Kac46} for lacunary sums $\sum_kf(2^kt)$.
What is new here is threefold.
The statement is a joint central limit theorem for the inverse B\"ottcher coordinate of every connected Julia set, with no hyperbolicity assumption.
It is joint for two real analytic phases $a,b$, and the two coordinates are asymptotically independent unless $ma+nb$ is constant for integers $m,n$ not both zero.
This independence is what separates rational classes of inputs at an arc (Section~\ref{tr:sec:arc}).
The proof is self-contained: it uses a band estimate for the increments of $\log|F'|$ and a blocking argument with gaps, and it does not use the dynamics of harmonic measure.
\end{remark}

\begin{proof}
\emph{Reduction to radial increments.}
Put $g_j(\tau)=g(e^{i\tau-d^{-j}})$ and $\Delta_j=\Re(g_j-g_{j-1})$ for $j\ge1$.
For a real analytic phase $a$ with $a'>0$ we have $(F\circ a)'(z)=F'(a(z))a'(z)$.
At $z=t+i\eps$ the point $a(z)$ has imaginary part $\eps a'(t)(1+O(\eps))$ and real part $a(t)+O(\eps^2)$.
By \eqref{tr:logF} and the distortion bound $|g'|\le C_0/(1-|w|)$, moving from radius $e^{-\eps a'(t)}$ to $e^{-\eps}$ and shifting the angle by $O(\eps^2)$ changes $\Re g$ by $O(1)$.
Since $a'$ is bounded above and away from zero, we get
\[
  \log|(F\circ a)'(t+i\eps_N)|=\Re g_N(a(t))+O(1)=\sum_{j=1}^N\Delta_j(a(t))+O(1).
\]
The constant $O(1)$ includes $\Re g_0$ and $\Re g(0)$.
It disappears after division by $\sqrt N$.
Change of variables gives $\|\psi\circ a\|_{L^2(E)}\le C\|\psi\|_{L^2(\R/2\pi\Z)}$ for every function $\psi$ on the circle.
Indeed $a(t)$ has density bounded by a constant relative to the uniform measure on the circle.

\emph{Band estimate.}
The $n$-th Fourier coefficient of $\Delta_j$ is $c_n(e^{-nd^{-j}}-e^{-nd^{1-j}})$ up to conjugation.
For $d^l\le n<d^{l+1}$ the multiplier is bounded by $C\,d^{l-j}$ if $l\le j$ and by $C\exp(-d^{l-j})$ if $l\ge j$.
With \eqref{tr:band2} we obtain, for the projection $\Pi_l$ to $d^l\le|n|<d^{l+1}$,
\begin{equation}\label{tr:bandest}
  \|\Pi_l\Delta_j\|_{2}\le C\,b(l-j),\qquad b(k)=\min\big(d^{k},\exp(-d^{k})\big),
\end{equation}
with $\sum_{k\in\Z}b(k)<\infty$.

\emph{Convergence on the solenoid.}
By \eqref{tr:logF},
\[
  \Delta_j(t)=\Re\big(\log F'(t+id^{-j})-\log F'(t+id^{1-j})\big)+d^{1-j}-d^{-j}.
\]
Write $z=t+id^{-j}\sigma$ with $\sigma\in[1,d]$.
Then
\[
  \log F'(t+id^{-j})-\log F'(t+id^{1-j})=-i\int_1^dR_j(x,i\sigma)\,d\sigma,
\]
where $x\in S$ has $x_j=t$.
Therefore $\Delta_j(x_j)=\Theta_j(x)+O(d^{-j})$, where
\[
  \Theta_j(x)=\int_1^d\Im R_j(x,i\sigma)\,d\sigma.
\]
By the two facts above and the bound $|R_j|\le C_2/\sigma$, the functions $\Theta_j$ converge almost surely and boundedly to $\Theta(x)=\int_1^d\Im R(x,i\sigma)\,d\sigma$.
So $\Delta_j(X_j)\to\Theta$ in $L^2(S)$ for Haar-distributed $X$.

\emph{Approximation by trigonometric polynomials.}
A character $e^{iqx_0}$ of $S$ has $q\in\Z[1/d]$.
In the variable $x_j$ it is $e^{inx_j}$ with $n=qd^{j}$.
So the band $d^l\le|n|<d^{l+1}$ of $\Delta_j(x_j)$ is the band $d^{l-j}\le|q|<d^{l-j+1}$ of characters of $S$.
Let $\delta>0$.
By \eqref{tr:bandest} choose $L$ with $\sum_{|k|>L}b(k)\,C<\delta/3$.
For a fixed offset $k=l-j$ the projections $\Pi_{j+k}\Delta_j$, $j\ge1$, have disjoint frequency bands on the circle.
They are orthogonal.
So
\[
  \Big\|\sum_{j\le N}\Pi_{j+k}\Delta_j\Big\|_2\le C\,b(k)\sqrt N.
\]
Summing over $|k|>L$ shows that the part of $\sum_j\Delta_j$ outside the offsets $|k|\le L$ has norm at most $\delta\sqrt N/3$.
For $|k|\le L$ the band $\Pi_{j+k}\Delta_j(X_j)$ is the projection of $\Delta_j(X_j)$ to the characters of $S$ with $d^{k}\le|q|<d^{k+1}$.
This projection does not depend on $j$.
It converges in $L^2(S)$ to the same projection of $\Theta$.
Approximate the sum over $|k|\le L$ of these projections of $\Theta$ in $L^2(S)$ by a finite sum of characters, within $\delta'$.
Write it as $P(X_m)$ with $m$ large and $P$ a real trigonometric polynomial of mean zero.
For $j\ge m$ we have $X_m=d^{j-m}X_j$.
Hence $\sum_{|k|\le L}\Pi_{j+k}\Delta_j(\tau)$ is within $2\delta'$ of $P(d^{j-m}\tau)$ in $L^2$ for all $j$ beyond some $j_0$.
Again for fixed $k$ the errors at different $j$ are orthogonal.
Summing over the $2L+1$ offsets and over $j\le N$ gives
\begin{equation}\label{tr:approx}
  \limsup_{N\to\infty}N^{-1/2}\Big\|\sum_{j=1}^N\Delta_j-\sum_{j=m}^NP(d^{j-m}\,\cdot\,)\Big\|_2<\delta
\end{equation}
for $\delta'$ small.
The finitely many indices $j<\max(j_0,m)$ do not matter.
By the density bound the same holds after substituting $\tau=a(t)$ or $\tau=b(t)$ and sampling on any fixed positive-measure subset, with a larger constant.

\emph{Finite sums.}
Let $P$ be a real trigonometric polynomial with integer frequencies $0<|n|\le M$.
For real $u,v$ put $Z_j(t)=uP(d^ja(t))+vP(d^jb(t))$.
Put
\[
  V_P=\frac1{2\pi}\int_0^{2\pi}P^2+\frac2{2\pi}\sum_{q\ge1}\int_0^{2\pi}P(x)P(d^qx)\,dx,
\]
a finite sum.
We claim that $N^{-1/2}\sum_{j\le N}Z_j(t)\Rightarrow\mathcal N(0,(u^2+v^2)V_P)$ for $t$ uniform on $E$. We will also use the one-phase version, obtained by setting $v=0$ and omitting mixed terms.
For any set of indices the squared $L^2$ norm of $\sum Z_j$ is $O(\#\text{indices})$, by the density bound and the finite overlap of frequency bands.

Consider a product of terms $e^{i(nd^ja(t)+n'd^kb(t))}$ with $n,n'\ne0$ and $j\le k$.
The derivative of the phase is $nd^ja'+n'd^kb'$.
If $k-j$ is large, the second term dominates, and the derivative has size at least $c\,d^k$.
For $k-j$ bounded, divide by $d^k$.
We obtain finitely many functions $nd^{j-k}a+n'b$.
None is constant, by the assumption on $a,b$ after clearing powers of $d$.
Each is real analytic, so it has a derivative with finitely many zeros on $\mathbb I$.
After deleting small neighborhoods of these finitely many points, the phase derivative is at least $c\,d^k$.
The same applies with the roles of $a$ and $b$ exchanged, and for products involving only $a$ with $nd^j+n'd^k\ne0$.
Integration by parts then bounds the average of such a term over an interval of length $s$ by $C/(s\,d^k)$.
The only terms with constant phase are $P(d^ja)P(d^ka)$ and $P(d^jb)P(d^kb)$ with $nd^j+n'd^k=0$.
They give the correlations $\int P(x)P(d^{k-j}x)\,dx/2\pi$ and hence $V_P$.

Take blocks of length $L_N=\lfloor N^{1/4}\rfloor$ separated by gaps of $3H$ indices, with $H=\lceil5\log_dN\rceil$.
Discard the incomplete final block.
By the subset bound the discarded and gap indices contribute $o(\sqrt N)$ in $L^2$.
On each of the finitely many retained intervals, partition into $d^{k+H}$ equal cells after a block ending at index $k$.
The partitions are nested.
Replace each block sum by its average on the cells of its own ending partition.
Each term of the block has derivative $O(d^{k})$ on a cell of length $d^{-k-H}$.
So each term changes by $O(d^{-H})$ and the replacement changes the block by $O(L_Nd^{-H})$.
The next block starts at least $3H$ indices later.
So its terms oscillate at frequency at least $d^{k+3H}$ on a cell of length $d^{-k-H}$.
By the integration by parts bound, given the preceding partition the block sum has conditional mean $O(L_Nd^{-2H})$ and conditional second moment $L_N(u^2+v^2)V_P+O(1)+O(L_N^2d^{-2H})$.
The absolute value of a block is $O(L_N)$.
Expand the conditional characteristic function of each block divided by $\sqrt N$ to second order.
The cubic remainders sum to $O_\xi(L_N/\sqrt N)$.
The errors in mean and variance sum to $o(1)$.
Conditioning successively from the last block multiplies the quadratic approximations.
Since $L_N\cdot\#\text{blocks}=N(1-o(1))$, the characteristic function tends to $\exp(-\xi^2(u^2+v^2)V_P/2)$.
This proves the claim on $\mathbb I'$.
Approximating $E\cap\mathbb I'$ by finite unions of intervals and letting the deleted length tend to zero proves it for $t$ uniform on $E$.

\emph{Nondegeneracy.}
By \eqref{tr:logF} the scaled logarithmic derivative at $i$ is $R_j(x,i)=d^{-j}\big(iwg'(w)-i\big)$ with $w=e^{ix_j-d^{-j}}$.
The mean over $x_j$ of $d^{-j}wg'(w)$ is zero.
By the second fact, $R(x,i)$ is a bounded nonconstant random variable and $R_j(x,i)\to R(x,i)$ almost surely.
So its second moment is bounded below by a constant $c>0$ for large $j$.
The constant term $-id^{-j}$ contributes $d^{-2j}$. Subtracting that contribution and decreasing $c$ gives by Parseval
\[
  \sum_{n\ge1}|c_n|^2(nd^{-j})^2e^{-2nd^{-j}}\ge c.
\]
Sum over $j\le N$.
For $n\le d^N$ the sum over $j$ of $(nd^{-j})^2e^{-2nd^{-j}}$ is bounded by a constant.
For $n>d^N$ the total contribution is $O(1)$ by \eqref{tr:band2} and the exponential decay.
So $\sum_{1\le n\le d^N}|c_n|^2\gg N$.
By Parseval, $\|\Re g_N\|_2^2=(\Re c_0)^2+\tfrac12\sum_{n\ge1}|c_n|^2e^{-2nd^{-N}}\gg N$.

\emph{Conclusion.}
For the norms of the finite sums we have $N^{-1/2}\|\sum_{j=m}^NP(d^{j-m}\cdot)\|_2\to\sqrt{V_P}$ by direct integration.
By \eqref{tr:approx} these numbers form a Cauchy family as $\delta\to0$.
Their limit is $\sigma=\lim N^{-1/2}\|\Re g_N\|_2>0$.
The characteristic function of the pair $N^{-1/2}(\sum\Delta_j(a(t)),\sum\Delta_j(b(t)))$ differs from that of the finite sums by at most $(|\xi|+|\eta|)C\delta$.
This follows from the Lipschitz bound $|\mathbb{E}e^{iX}-\mathbb{E}e^{iX'}|\le\|X-X'\|_1$.
Letting $\delta\to0$ gives the limit with variance $\sigma^2$ in each coordinate and independence.
\end{proof}

\begin{corollary}\label{tr:ratio}
Let $a$ and $b_1,\dots,b_l$ ($l\ge0$) be real analytic with positive derivatives on a neighborhood of $\mathbb I$.
Assume that for each $k$ there is no identity $ma+nb_k=\mathrm{const}$ with nonzero integers $m,n$.
There is no condition between the $b_k$.
Then for almost every $t\in\mathbb I$ there are infinitely many $N$ with
\[
  \frac{|(F\circ a)'(t+id^{-N})|}{1+\sum_{k}|(F\circ b_k)'(t+id^{-N})|}\ \ge\ e^{\sqrt N}.
\]
\end{corollary}

\begin{proof}
Let $G$ be a Gaussian of variance $\sigma^2$.
Choose $A>1$ with $l\,\Pr(G\ge A)<\tfrac12$.
Let $\Omega_N$ be the event that the normalized logarithm of $|(F\circ a)'|$ exceeds $2A$ and all normalized logarithms of $|(F\circ b_k)'|$ are below $A$.
For every positive-measure subset $E$, Proposition~\ref{tr:gauss} applied to each pair $(a,b_k)$ and a union bound give
\[
  \liminf_N\Pr(\Omega_N\mid E)\ge\Pr(G>2A)\Big(1-l\Pr(G\ge A)\Big)>0,
\]
using the independence of each pair in the limit.
For $l=0$ the marginal limit gives the same.
Suppose the set $E'$ of $t$ lying in only finitely many $\Omega_N$ had positive measure.
Then some $E_M=\{t:\ t\notin\Omega_N\ \forall N\ge M\}$ would have positive measure.
But $\Pr(\Omega_N\mid E_M)=0$ for $N\ge M$, contradicting the liminf.
On $\Omega_N$ the numerator is at least $e^{2A\sqrt N-C}$ and the denominator at most $1+l\,e^{A\sqrt N+C}$.
Hence the ratio is at least $e^{\sqrt N}$ for large $N$ in the set of such $N$.
\end{proof}

\subsection{All classes on an arc}\label{tr:sec:arc}

\begin{theorem}[Arcs]\label{thm:arc}
Let $J_f$ be connected and let $(V,\gamma,(w_i)_{i\in A})$ be a regular arc.
\begin{enumerate}
\item[(a)] If the tuple $(Y_i)_{i\in A}$ is nonspecial, its members are algebraically independent over the meromorphic germs across $\gamma$.
\item[(b)] The same conclusion holds if instead, inside each rational class of $A$, any two distinct outputs are algebraically independent over $\C$.
\end{enumerate}
\end{theorem}

\begin{proof}
By Lemma~\ref{tr:pairs} it suffices to prove (b).
Fix $x_0\in\gamma$ and write $\mathcal M=\mathcal M_{x_0}$.
Suppose a relation over $\mathcal M$ exists.
Choose a dependent sublist $\Lambda\subset A$ over $\mathcal M$ of least size and a minimal relation.
Group the indices of $\Lambda$ into rational classes.
Fix one class $I_0\subset\Lambda$ and use its class coordinate $x$.
Then $w_i=e^{i\beta_i}e^{ip_ix}$ with positive integers $p_i$ for $i\in I_0$.
The phase of every other active input, expressed in $x$, is real analytic with positive derivative.
Group the minimal relation by monomials in $(Y_i)_{i\in I_0}$.
The coefficients are polynomials in the other outputs of $\Lambda$ over $\mathcal M$.
Not all of them vanish, since a vanishing of all of them would give a relation among a proper sublist, contradicting the minimality of $\Lambda$ (if $\Lambda=I_0$ there are no other outputs).
So the class outputs satisfy a nonzero polynomial over the field $K$ generated over $\mathcal M(e^{ix})$ by the shifted outside outputs.
Here the shifts $h\in2\pi\Z[1/d]$ are small.
Hence $(Y_i)_{i\in I_0}$ are algebraically dependent over $K$.
By Theorem~\ref{thm:rankid}(c) some $Y_i$ with $i\in I_0$ is algebraic over $K$.

Take a minimal polynomial.
A finite witness uses only finitely many shifted outside outputs $C_1,\dots,C_l$ with $C_k=Y_{i_k}(x+s_k)$.
After clearing denominators we obtain, on $V'^+$ for a small disc $V'$ about a point of $\gamma$,
\[
  P\big(x,Y_i(x),C_1(x),\dots,C_l(x)\big)=0,\qquad P_{Y_i}\ne0\text{ after substitution},
\]
where the coefficients of $P$ are holomorphic on $V'$ after removing a discrete set.
Here $Y_i(x)=F(a(x))$ with $a(x)=p_ix+\beta_i$ and $C_k(x)=F(b_k(x))$ with $b_k(x)=a_{i_k}(x+s_k)$ real analytic and increasing.

We claim that no $b_k$ satisfies $ma+nb_k=\mathrm{const}$ with $m,n\ne0$.
If $b_k'$ is not constant, then $b_k'=-(m/n)a'$ would be constant.
This contradicts $a'=p_i$ being constant.
If $b_k'$ is a constant $\lambda$, then $\lambda=-mp_i/n$.
This would make the input $w_{i_k}$ proportional to those of $I_0$, so $i_k\in I_0$, contrary to the choice of outside outputs.
Translation by $s_k$ does not change these properties.

Along a vertical segment $x=t+i\eps$ the equation differentiates to
\[
  P_{Y_i}\,Y_i'=-P_x-\sum_kP_{C_k}\,C_k'.
\]
All entries are bounded near $\gamma$, since $\Psi$ is bounded near the unit circle.
So $P_x$ and $P_{C_k}$ are bounded.
The substituted partial $P_{Y_i}$ is a nonzero bounded holomorphic function on a half disc.
By Fatou's theorem and boundary uniqueness it has a nonzero angular limit at almost every boundary point.
So for almost every $t$ there is $M(t)<\infty$ with
\[
  |(F\circ a)'(t+i\eps)|\le M(t)\Big(1+\sum_k|(F\circ b_k)'(t+i\eps)|\Big)
\]
for all small $\eps$.
This contradicts Corollary~\ref{tr:ratio} applied to $a$ and $b_1,\dots,b_l$ on a compact subinterval where the coefficients and phases are defined.
\end{proof}

The theorem gives the algebraic input curve.

\begin{theorem}[Input curves]\label{thm:degone}
Let $(Y_1,\dots,Y_n)$ be nonspecial with $\trdeg_\C\C(w_1,\dots,w_n)=1$.
Then $\trdeg_\C\C(w_i,Y_i:i\le n)=n+1$, for either topology of $J_f$.
\end{theorem}

\begin{proof}
The upper bound $n+1$ is clear.

\emph{Disconnected Julia set.}
The germs $(w_1,\dots,w_n)$ parametrize a branch of an irreducible algebraic curve.
Pass to a local parameter at a regular point.
Theorem~1.15 of Saleh~\cite{Saleh} applies with $m=1$.
It gives $\trdeg\ge n+1$ for a nonspecial tuple.

\emph{Connected Julia set.}
Let $X$ be the compact Riemann surface with function field $\C(w_1,\dots,w_n)$.
The inputs are meromorphic functions on $X$, and the germ is a germ at a regular point.
Suppose the outputs are dependent over $\C(X)$.
Choose a dependent sublist $S$ of least size and an irreducible relation $P$ over $\C(X)$.
Let $\Omega_0$ be the component of $\{q\in X:\ |w_i(q)|<1\ \forall i\in S\}$ containing the germ.
Zeros of the inputs are allowed.
Since $\Psi$ extends to a meromorphic function on $\D$, the outputs and the relation continue to $\Omega_0$ by the identity theorem.
We have $\Omega_0\ne X$ since a nonconstant meromorphic function takes the value $1$ in modulus.
So $\partial\Omega_0\ne\emptyset$.
At a boundary point $q$ every $|w_i(q)|\le1$.
Some $|w_i(q)|=1$, since otherwise a neighborhood of $q$ would lie in the set and hence in $\Omega_0$.

Near $q$ each input with $|w_i(q)|=1$ has the form $w_i=w_i(q)\exp(\kappa_i\xi^{e_i}\cdot(\cdots))$ in a local coordinate $\xi$.
More simply, $\log w_i$ is holomorphic near $q$ and is a power of a coordinate up to an invertible change.
So $\{|w_i|=1\}$ is the zero set of the real part of a holomorphic function with a critical point of finite order at $q$.
It is a finite union of real analytic half-arcs ending at $q$.
Different half-arcs are disjoint away from $q$ in a small disc $B$ unless they coincide.
The complement of the union of these half-arcs in $B$ is a finite union of sectors.
On each sector the functions $|w_i|-1$ with $|w_i(q)|=1$ have constant signs.
Some sector $\Sigma$ meets $\Omega_0$.
It then lies in $\Omega_0$, since it is connected and on it all moduli are less than $1$.
Choose a half-arc $\gamma_0$ bounding $\Sigma$.
Remove the discrete set of points where other half-arcs or critical points of the inputs meet $\gamma_0$, and the poles of the coefficients.
On $\gamma_0$ a fixed nonempty set $A\subset S$ of inputs has modulus one, and all others have modulus less than one.

Take a coordinate $z$ near a point of $\gamma_0$ with $\gamma_0$ real and $\Sigma$ in the upper half plane.
For $i\in A$ write $w_i=e^{ia_i(z)}$ with $a_i$ real on $\gamma_0$.
Since $|w_i|<1$ above, $a_i'>0$.
Take a disc $V$ small enough that for $i\in A$ the inputs have $\Im a_i>0$ on $V^+$ and for $i\notin A$ we have $|w_i|<1$ on $V$.
So $(V,\gamma,(w_i)_{i\in A})$ is a regular arc.
The inactive outputs $Y_i=\Psi(w_i)$, $i\notin A$, are meromorphic on $V$.
Grouping $P$ by monomials in $(Y_i)_{i\in A}$ gives coefficients in $\C(X)[Y_i:i\notin A]$.
They are meromorphic across $\gamma$.
Not all vanish, since otherwise a proper sublist would satisfy a relation.
The active tuple $(Y_i)_{i\in A}$ is nonspecial.
A proper preperiodic algebraic set containing its continuation on $V^+$ would contain the original germ, by the identity theorem on the connected set $\Omega_0$.
So Theorem~\ref{thm:arc} says that the active outputs are independent over the meromorphic germs across $\gamma$.
This contradicts the grouped relation.
\end{proof}

We can now collect the statements.

\begin{theorem}\label{thm:classes}
Let $f$ be nonexceptional.
Let $(Y_1,\dots,Y_n)$ be nonspecial.
\begin{enumerate}
\item Select a maximal rational class $I_0$ and straighten it as $w_i=c_ie^{p_i\zeta}$.
Let $K$ be generated by $\C(e^\zeta)$ and all outside pairs at shifts $h\in2\pi i\Z[1/d]$ in a short open interval about zero.
Then for every $I\subset I_0$,
\[
  \trdeg_KK(Y_i:i\in I)=\#\{i\in I:\ Y_i\text{ is transcendental over }K\}.
\]
The same identity holds with locally shift-stable meromorphic enlargements of $K$.
In angular coordinates on a connected regular common arc it holds for the nonspecial class with $w_i=c_ie^{ip_ix}$, real shifts in $2\pi\Z[1/d]$ and across-arc meromorphic germs included in $K$.
\item In a nonspecial counterexample of least arity to the bound $n+1$, every member is algebraic over its own $K$, for arbitrarily short shift intervals.
\item If $\trdeg_\C\C(w_1,\dots,w_n)=1$ the graph has transcendence degree exactly $n+1$, for either topology.
\item If $J_f$ is connected, the nonspecial active outputs at a regular upper-side common arc are independent over the meromorphic germs across that arc, which may include inactive outputs holomorphic or meromorphic there.
Hence a connected counterexample of least arity admits no simultaneous regular continuation of its inputs to such an arc with a nonempty active set and all remaining inputs strictly inside the chart.
\end{enumerate}
\end{theorem}

\begin{proof}
Part (1) is Theorem~\ref{thm:rankid}(a) and (c).
Part (2) is Proposition~\ref{tr:least}.
Part (3) is Theorem~\ref{thm:degone}.
The first sentence of (4) is Theorem~\ref{thm:arc}(a).

For the last sentence, let the tuple be a connected counterexample of least arity, so $D=n$.
Suppose its inputs continue jointly as meromorphic functions to a regular arc across which all of them extend.
Let $A\ne\emptyset$ be the set of inputs of modulus one on the arc and $I$ the complement, whose inputs have modulus less than one.
The active tuple is nonspecial by continuation.
By Theorem~\ref{thm:arc}(a) the active outputs are independent over a field containing all inputs and the inactive outputs.
So $D\ge|A|+\trdeg_\C\C(w_1,\dots,w_n,Y_i:i\in I)$.
If $I\ne\emptyset$ the last field contains $\C(w_I,Y_I)$, which has degree at least $|I|+1$ by Proposition~\ref{tr:least}, since $I$ is a proper nonspecial subtuple of smaller arity.
If $I=\emptyset$ the field contains the nonconstant $w_1$ and has degree at least $1$.
In both cases $D\ge n+1$, a contradiction.
\end{proof}

\section{Separated domains and the limits of the method}\label{sec:separation}

This section proves independence of the outputs when the input germs live on nested plane domains, as in a Runge-type situation.
Each input is a conformal coordinate of its own domain, and each domain sits compactly inside the next.
The unit circle is a natural boundary of the chart, so a relation over the later outputs cannot hold up to the boundary of an earlier domain.
This is the one place where the full independence of values can be proved without any condition on the arguments beyond their domains.
The section ends with two examples that show where independence stops.
They show that the full list of derivatives of the outputs is not independent in general, and that the independence of the outputs over the input field fails for charts with different multipliers.

\subsection{Nested domains}

Let $f_1,\dots,f_n$ be nonexceptional polynomials with connected Julia sets, possibly with repetitions, and let $\Psi_i$ be an inverse B\"ottcher chart of $f_i$.
Since the Julia set is connected, $\Psi_i$ is holomorphic on the punctured unit disk $0<|s|<1$.
Let $U_1\Subset U_2\Subset\cdots\Subset U_n$ be bounded plane domains containing $0$.
Let $V$ be a connected open neighborhood of $\overline{U_n}$.
Let $a_i$ be holomorphic on $V$ with $a_i(0)=0$, such that $a_i:U_i\to\D$ is biholomorphic.
For positive integers $p_i$ put $z_i=a_i^{p_i}$ and $Y_i=\Psi_i(z_i)$.
The $Y_i$ are meromorphic on $U_i$, with poles at the zeros of $a_i$.
We regard them as germs at a point $x_0\in U_1$ at which no $a_i$ vanishes.
Write $\M(V)$ for the field of meromorphic functions on $V$, restricted to germs at $x_0$.

\begin{theorem}\label{thm:separation}
The germs $Y_1,\dots,Y_n$ are algebraically independent over $\M(V)$.
Let $u$ be a nonconstant holomorphic local parameter with values near $x_0$, and put $w_i=z_i\circ u$.
Then
\[
  \trdeg_{\C}\C\big(w_i,\ Y_i\circ u:1\le i\le n\big)
  =n+\trdeg_{\C}\C(w_i:1\le i\le n)\ \ge\ n+1 .
\]
\end{theorem}

The proof applies the natural boundary of Proposition~\ref{prop:natbdry} to each $f_i$.
No nonspecial hypothesis is needed.

\begin{proof}
For each $i$ let $K_i$ be the field generated over $\M(V)$ by the $Y_j$ with $j>i$.
For $i<n$ its elements are meromorphic on a connected neighborhood of $\overline{U_i}$, namely $U_{i+1}$, since $\overline{U_i}\subset U_{i+1}\subset U_j$ for $j>i$.
For $i=n$ they are meromorphic on $V$.
We show that $Y_i$ is transcendental over $K_i$ for every $i$.
Suppose it is algebraic.
Let $P(T)$ be its monic minimal polynomial over $K_i$.
Its discriminant is nonzero because the characteristic is zero.
The coefficients of $P$ are meromorphic on the neighborhood just described.
By the identity theorem the equation $P(Y_i)=0$ holds on all of $U_i$.

Let $b\in\partial U_i$.
Then $|a_i(b)|=1$.
Indeed continuity gives $|a_i(b)|\le1$.
Suppose $|a_i(b)|<1$.
Take points $x_k\in U_i$ with $x_k\to b$.
The inverse of $a_i:U_i\to\D$ is continuous, so $x_k=a_i^{-1}(a_i(x_k))$ converges to $a_i^{-1}(a_i(b))\in U_i$.
Then $b\in U_i$, which is impossible since $U_i$ is open and $b$ is a boundary point.
The set $\partial U_i$ is compact.
It is infinite.
If it were finite, $U_i$ would be open and closed in the connected set $\C\smallsetminus\partial U_i$, hence equal to it, and $U_i$ would be unbounded.

The poles of the coefficients of $P$, the zeros and poles of its discriminant, and the zeros of $z_i'$ are discrete in the connected neighborhood.
Only finitely many of them lie on the compact set $\partial U_i$.
Choose $b\in\partial U_i$ away from all of them.
Then $z_i'(b)\ne0$, so $z_i$ is a local biholomorphism at $b$.
By the implicit function theorem $P$ has distinct holomorphic root branches on a small disk about $b$.
Choose a small connected open set $W\subset U_i$ near $b$ on which $Y_i$ is holomorphic.
Then $Y_i$ agrees on $W$ with one root branch $\rho$.
Let $\Delta$ be a small disk about $z_i(b)$ such that $z_i$ has a holomorphic inverse $\sigma:\Delta\to\C$ with $z_i(W)\subset\Delta$ after shrinking $W$.
The function $R=\rho\circ\sigma$ is holomorphic on $\Delta$.
For $s=z_i(x)$ with $x\in W$ we have $R(s)=\rho(x)=Y_i(x)=\Psi_i(s)$.
Here $z_i(W)$ is a nonempty open subset of $\Delta\cap\D$, since $|z_i|<1$ on $U_i$.
The set $\Delta\cap\D$ is connected.
Hence $R=\Psi_i$ on $\Delta\cap\D$, and $\Psi_i$ extends holomorphically across the unit circle at $z_i(b)$.
This contradicts Proposition~\ref{prop:natbdry} applied to $f_i$.
So $Y_i$ is transcendental over $K_i$.

Adjoining the outputs in the order $Y_n,Y_{n-1},\dots,Y_1$, each is transcendental over the field generated by $\M(V)$ and the previous ones.
This proves that the $Y_i$ are algebraically independent over $\M(V)$.

Now let $u$ be a nonconstant holomorphic local parameter.
Composition with $u$ is injective on meromorphic germs by the open mapping theorem.
Hence the $Y_i\circ u$ are algebraically independent over $\M(V)\circ u$.
This field contains $\C(w_1,\dots,w_n)$, since each $z_i$ is holomorphic on $V$.
So the graph has transcendence degree $n$ over $\C(w_i)$.
The degree of $\C(w_i)$ is at least one because the $w_i$ are nonconstant.
\end{proof}

\begin{example}\label{ex:sp:two}
Take $f_1=f_2=z^2-1$ and $V=\C$.
Put $a_1(s)=s$, $U_1=\D$, and
\[
  a_2(s)=2\big(e^{s/10}-1\big),\qquad U_2=\{10\log(1+v/2):v\in\D\},
\]
with the principal logarithm.
The map $v\mapsto10\log(1+v/2)$ is injective on $\D$ and its inverse on $U_2$ is $a_2$.
So $a_2:U_2\to\D$ is biholomorphic.
For $|s|\le1$ we have $|a_2(s)|\le2(e^{1/10}-1)<1$, and $10\operatorname{Log}(1+a_2(s)/2)=s$ because $|\operatorname{Im}(s/10)|<\pi$.
Hence $\overline{\D}\subset U_2$.
The polynomial $z^2-1$ has the critical point $0$ of exact period two.
Its critical orbit is bounded, so its Julia set is connected.
It is not conjugate to $z^2$, whose critical point is fixed.
It is not conjugate to $z^2-2$ or $2-z^2$, whose critical orbits are strictly preperiodic.
So it is nonexceptional.
Let $w_1=s$ and $w_2=a_2(s)$ with $s$ as local parameter.
The function $e^{s/10}$ is transcendental over $\C(s)$ by Lemma~\ref{lem:sp:periodic} below.
So the inputs have transcendence degree two.
Theorem~\ref{thm:separation} gives graph degree four.
\end{example}

\subsection{Failure of independence of the full list of derivatives}

We use the following fact on periodic functions several times.

\begin{lemma}\label{lem:sp:periodic}
A nonconstant entire function $g$ with a nonzero period $\tau$ is transcendental over $\C(t)$.
\end{lemma}

\begin{proof}
Suppose $P(t,g(t))=0$ for a nonzero polynomial $P(T,v)=\sum_jQ_j(v)T^j$.
Then $P(t+m\tau,g(t))=0$ for every integer $m$, since $g(t+m\tau)=g(t)$.
Fix $t_0$.
The polynomial $P(T,g(t_0))$ in $T$ has the infinitely many roots $t_0+m\tau$.
So it vanishes identically, and $Q_j(g(t_0))=0$ for every $j$.
This holds for all $t_0$.
The image of $g$ is open by the open mapping theorem, so every $Q_j$ vanishes on an open set.
Hence $P=0$, a contradiction.
\end{proof}

The next example shows that the outputs of Theorem~\ref{thm:separation} can be independent while the field generated by the ordinary jets of inputs and outputs has smaller degree than the number of its generators.

\begin{example}\label{ex:sp:jets}
Let $f(z)=z^2-1$ with one inverse chart $\Psi$.
Fix $n\ge2$.
Put $c_i=n+1-i$ and $a=1/(2n)$.
Near $t=0$ let
\[
  u=ae^{t},\qquad w_i=c_iu,\qquad y_i=\Psi(c_iu)\qquad(1\le i\le n).
\]
Apply Theorem~\ref{thm:separation} with $U_i=\{|s|<1/c_i\}$, $a_i(s)=c_is$, $p_i=1$ and $V=\C$.
Since $c_1>\cdots>c_n=1$, these domains are strictly nested.
The theorem shows that $y_1,\dots,y_n$ are algebraically independent over $\C(u)$.
So the outputs are algebraically independent, and they satisfy Saleh's exact nonspecial condition.
By Lemma~\ref{lem:sp:periodic} each $w_i=c_iae^t$ is transcendental over $\C(t)$, since $e^t$ has period $2\pi i$.

Let $r_i,k_i\ge0$ be orders.
Consider the field generated over $\C$ by $t$, by the derivatives $w_i^{(j)}$ for $0\le j\le r_i$, and by the derivatives $y_i^{(j)}$ for $0\le j\le k_i$.
All derivatives are taken with respect to $t$.
Every derivative of $w_i$ equals $c_iu$.
So the field lies in $\C(t,u,y_i^{(j)}:j\le k_i)$.
Its transcendence degree is at most
\[
  2+\sum_{i}(k_i+1)\ <\ 1+\sum_i(r_i+1)+\sum_i(k_i+1).
\]
The inequality holds because $n\ge2$ gives $\sum_i(r_i+1)\ge2$.
The right side is the number of generators.

At order zero, with $t$ included, the degree is exactly $n+2$.
The field is $\C(t,u,y_1,\dots,y_n)$, whose degree is at most $n+2$.
Its subfield $\C(u,y_1,\dots,y_n)$ has degree $n+1$.
We show that $t$ is transcendental over this subfield.
Its elements are meromorphic on the disk $|u|<1/n$, since each $y_i$ is meromorphic on $|u|<1/c_i$.
Suppose that $\sum_kP_kt^k=0$ with $P_k$ in the subfield and not all zero.
Each $P_k$ is meromorphic on the disk, and their poles form a discrete set.
Choose a circle $|u|=\varrho$ missing these poles and a point $u_0$ on it at which some $P_k(u_0)\ne0$.
Continue the identity along the circle.
Each $P_k$ is single valued, and $t=\log(u/a)$ increases by $2\pi i$ at every turn.
So $\sum_kP_k(u_0)(t_0+2\pi im)^k=0$ for all integers $m$.
This is a nonzero polynomial in $m$ with infinitely many roots, which is impossible.
Hence the degree is $n+2$.
Note that $\C(u,y_1,\dots,y_n)$ already has degree $n+1$, which is Saleh's bound.
\end{example}

\subsection{Relative independence of outputs over the input field}

\begin{example}\label{ex:sp:poincare}
Let $L_1$ be the normalized Poincar\'e function of $f_1(z)=z^2-1$ at its fixed point $\alpha=(1+\sqrt5)/2$.
So $L_1(0)=\alpha$, $L_1'(0)=1$ and $L_1(2\alpha s)=f_1(L_1(s))$, because $f_1'(\alpha)=2\alpha>1$.
Let $L_2$ be the normalized Poincar\'e function of $f_2(z)=z^3+4z$ at $0$.
So $L_2(0)=0$, $L_2'(0)=1$ and $L_2(4s)=f_2(L_2(s))$.
Both are entire, since $L(s)=f^{k}(L(s/\lambda^k))$ extends the germ to larger disks.
The polynomial $f_2$ is nonexceptional.
Its fixed points are $0$ and $\pm i\sqrt3$, with multiplier $4$ at $0$.
The fixed point multipliers are $\{0,3\}$ for $z^3$, $\{-3,9\}$ for $x^3-3x$ and $\{3,-3\}$ for $3x-x^3$.
So $f_2$ is conjugate to none of them.
Put
\[
  w_1=e^t-1,\qquad w_2=L_1(w_1),\qquad y_1=L_1(w_1),\qquad y_2=L_2(w_2).
\]
The inputs $w_1,w_2$ are nonconstant entire functions of period $2\pi i$.
By Lemma~\ref{lem:sp:periodic} each is transcendental over $\C(t)$.

First, the pair $(y_1,y_2)$ is Zariski dense.
Suppose $Q(y_1,y_2)=0$ for a polynomial $Q$.
Since $y_1=w_2$, we get $Q(w_2,L_2(w_2))=0$.
Substitution of the nonconstant germ $w_2$ is injective, so $Q(s,L_2(s))=0$ identically.
Then the entire function $L_2$ is algebraic over $\C(s)$ unless $Q=0$.
An algebraic function has a Puiseux expansion at infinity, hence polynomial growth.
So an entire algebraic function is a polynomial.
Let $m=\deg L_2\ge1$, since $L_2'(0)=1$.
The equation $L_2(4s)=L_2(s)^3+4L_2(s)$ has degree $m$ on the left and $3m$ on the right.
This is impossible.
So $L_2$ is transcendental, and $Q=0$.

Second, the relative degree is small.
The first output equals the second input.
So over $\C(t,w_1,w_2)$ the pair $(y_1,y_2)$ contributes at most one degree, from $y_2$.
Relative independence would give two.
Ordinary derivatives of $y_1$ and $w_2$ agree in every order.
So the same loss occurs with all input jets in the base field and output jets through any orders $k_1,k_2$.
The relative degree is at most $k_2+1$, below $k_1+k_2+2$.
\end{example}

This example uses Poincar\'e functions, not inverse B\"ottcher charts.
The arithmetic of the Poincar\'e function of $f_1$ at the same fixed point, at small algebraic arguments, is studied in \cite{LitPoinc}.
It does not give a relative jet counterexample for a single inverse B\"ottcher chart.
The degrees $2$ and $3$ have no common positive powers.
So no common iterate and no common semiconjugacy of iterates of $f_1$ and $f_2$ exist, and the situations covered by Nguyen's theorems~\cite[Theorems~1.2 and~1.3]{Nguyen13} do not arise.
The general theorem that nonexceptional Poincar\'e functions are differentially transcendental is in Di~Vizio and Fernandes~\cite{DVF}.
We used only the elementary argument above.

\begin{remark}\label{rem:sp:power}
The hypothesis of nonspeciality cannot be dropped from the statements of this paper, and the separation of domains cannot be dropped from Theorem~\ref{thm:separation}.
For one polynomial $f$ and one chart $\Psi$, take the arguments $s$ and $s^d$ on the same domain.
Then $\Psi(s^d)=f(\Psi(s))$.
The graph field is $\C(s,\Psi(s))$ of degree two, which is less than $n+1=3$.
The output pair lies on the invariant graph $y_2=f(y_1)$, which is a proper preperiodic set.
So the pair is special, and Saleh excludes it.
\end{remark}

Subsection~\ref{sp:disc} treats disconnected Julia sets.

\subsection{Disconnected Julia sets, with jets}\label{sp:disc}
When the Julia set is disconnected the chart is not defined on the whole punctured unit disk, and the natural boundary is replaced by a first singular circle.
The monodromy of the chart around a point of this circle plays the role of the boundary.
Loops around it separate one chart from all others.
This idea goes back to Schmidt~\cite[Section~6]{Schmidt} and Saleh~\cite[Section~6]{Saleh}, who use it to obtain rotations of the chart by roots of unity.
A prescribed path to a precritical value need not arrive on a prescribed branch, and Saleh handles this by an initial rotation.
We start instead with a singularity of the initial branch and apply an iterate to the output.
Nontrivial continuation of that iterate detects the rotation that we need.
This avoids specifying a branch at a deep precritical value.
The same loops are used in Section~\ref{sec:surface} to separate a chart from a finite array of shifted charts.

Let $f$ be a polynomial of degree $d\ge2$ with disconnected Julia set.
Then $f$ is nonexceptional, since the Julia sets of powers and of Chebyshev polynomials are connected.
Let $\Psi$ be its chart and $R=R_f<1$ as in Proposition~\ref{prop:domain}.

\begin{lemma}[First singularity]\label{lem:first}
\begin{enumerate}
\item[(a)] The chart $\Psi$ is injective on $0<|s|<R$, and $\Psi'$ has no zero there.
\item[(b)] There is a point $a$ with $|a|=R$ at which $\Psi$ does not extend holomorphically, and the continuation of $\Psi$ from the disk $|s|<R$ around a sufficiently small circle about $a$ is nontrivial. The circle is based just inside the disk.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Choose $R_1\le R$ so small that $\Psi$ is injective on $0<|s|<R_1$ and $\Psi'$ does not vanish there.
For $s\ne0$ in the disk and every $n\ge1$ the identity
\begin{equation}\label{eq:iter}
  f^{\circ n}(\Psi(s))=\Psi(s^{d^n})
\end{equation}
holds by the identity theorem.
Take $n$ so large that $|s|^{d^n}<R_1$.
Differentiating at $s$ gives $(f^{\circ n})'(\Psi(s))\,\Psi'(s)=\Psi'(s^{d^n})\,d^ns^{d^n-1}\ne0$.
So $\Psi'(s)\ne0$ and $f^{\circ n}$ is locally injective at $\Psi(s)$.
Suppose $\Psi(s)=\Psi(t)$ with $0<|s|,|t|<R$.
Choose $n$ with $|s|^{d^n},|t|^{d^n}<R_1$.
Then \eqref{eq:iter} gives $\Psi(s^{d^n})=\Psi(t^{d^n})$, so $t=\zeta s$ with $\zeta^{d^n}=1$.
Let $g$ be the local inverse of $f^{\circ n}$ near $\Psi(s^{d^n})=f^{\circ n}(\Psi(s))$ taking that value to $\Psi(s)$.
Then $\Psi(z)=g(\Psi(z^{d^n}))$ near $z=s$, and $\Psi(\zeta z)=g(\Psi(z^{d^n}))$ near $z=s$ as well, because $\Psi(\zeta s)=\Psi(s)$.
So $\Psi(\zeta z)=\Psi(z)$ near $s$, hence on $0<|z|<R$.
The simple pole at $0$ forces $\zeta=1$.

(b) Write $\Psi(s)=c/s+h(s)$ with $c\ne0$ and $h$ holomorphic on $|s|<R$.
The radius of convergence of $h$ is exactly $R$.
So $h$ does not extend holomorphically across some point $a$ of $|s|=R$.
Let $\Delta$ be a small disk about $a$ on which $s\ne0$ and $|s^d|<R$, which is possible since $R^d<R$.
The function $c(s)=\Psi(s^d)$ is holomorphic and nonconstant on $\Delta$.
The values of $s$ in $\Delta$ with $c(s)$ a critical value of $f$ form a discrete set.
Shrink $\Delta$ so that this set is contained in $\{a\}$.
The equation $f(Y)=c(s)$ has $d$ distinct roots for $s\in\Delta\setminus\{a\}$, with holomorphic branches locally there.
All roots are bounded on $\Delta$, since $f$ is proper and $c$ is bounded.
On $\Delta\cap\{|s|<R\}$ the chart $\Psi$ is one of the roots, by \eqref{eq:iter} with $n=1$.
If the continuation of $\Psi$ around a small circle about $a$ were trivial, then $\Psi$ would extend to a single-valued bounded holomorphic function on a punctured neighborhood of $a$.
By Riemann's theorem it would extend across $a$, which contradicts the choice of $a$.
\end{proof}

We now state the separation theorem for disconnected Julia sets.
It includes derivatives of the chart, which the connected case does not.
Let $f_1,\dots,f_k$ be polynomials of degrees $d_i\ge2$ with disconnected Julia sets, and let $\Psi_i$ be a chart of $f_i$ for each $i$.
Let $0\in U_1\Subset U_2\Subset\cdots\Subset U_k$ be plane domains.
The symbol $\Subset$ means that the closure of $U_i$ is a compact subset of $U_{i+1}$.
Let $\varphi_i$ be holomorphic on $U_k$ with $\varphi_i(0)=0$ and $\varphi_i:U_i\to\D$ biholomorphic.
Let $p_i\ge1$ be integers and $h_i=\varphi_i^{p_i}$.
Take $F_i=\Psi_i$ or $F_i=1/\Psi_i$ for each $i$, and integers $\ell_i\ge0$.
Let $\mathcal K(U_k)$ be the field of meromorphic functions on $U_k$.
We view all functions as germs at a point $w_0\ne0$ near $0$.

\begin{theorem}\label{thm:nested}
The family of germs $F_i^{(j)}(h_i(w))$ for $1\le i\le k$ and $0\le j\le\ell_i$ is algebraically independent over $\mathcal K(U_k)$.
The same holds after composition with any nonconstant holomorphic map $w(t)$ of several variables with values near $w_0$.
\end{theorem}

The theorem is the disconnected counterpart of Theorem~\ref{thm:separation}.
Its proof takes the rest of this subsection.
The idea is to follow a loop around the first singularity of one chart, on an iterate of its argument.
All other charts return unchanged.
The loop turns the one chart into infinitely many rotated copies of itself.

\begin{lemma}[Isolated rotations]\label{lem:rot}
Fix $i$ in a nested class and retain only the outputs with indices
$j\ge i$. At every sufficiently small nonzero base point $w_0$ there are
loops in $U_i$ such that
\begin{itemize}
\item every $\Psi_j(h_j(w))$ with $j>i$ continues back to its original germ,
\item $\Psi_i(h_i(w))$ returns to $\Psi_i(\zeta h_i(w))$ for infinitely many
distinct roots of unity $\zeta$.
\end{itemize}
The loops also work for the Euler jets $(s\,d/ds)^l\Psi_j$ composed with
$h_j$, with the same substitutions. Every meromorphic coefficient on
$U_k$ returns unchanged.
\end{lemma}

\begin{proof}
Put $\tau=\varphi_i(w)$ on $U_i$, so that $h_i=\tau^p$ with $p=p_i$. Write
$d=d_i$ and $\Psi=\Psi_i$. For each $j>i$ the compact set $\overline{U_i}$
lies in $U_j$. So $|h_j|$ has maximum strictly less than one there, and
vanishes there only at zero. Choose an integer $l_j$ so large that
\begin{equation}\label{eq:others}
  f_j^{\circ l_j}(Y)=\Psi_j\!\big(h_j(w)^{d_j^{\,l_j}}\big)
\end{equation}
has a single-valued meromorphic right side on a neighborhood of this
compact set, using the initial germ. It is nonconstant. Apart from zero
and the preimages of finitely many critical values, \eqref{eq:others}
permits the continuation of every branch along every path. The excluded
set on $\overline{U_i}$ is finite, by compactness and discreteness,
including near the pole. Its part inside $U_i$ maps by $\varphi_i$ to a
fixed finite subset of $\D$. Let $E$ be the union of these images and
zero. For $i=k$ take just zero. No boundary regularity of $\varphi_i^{-1}$
is needed.

Use $R,a$ of Lemma~\ref{lem:first} for $f_i$. For each large $n$ choose
$b_n$ with $b_n^{pd^n}=a$ and put $r_n=|b_n|=R^{1/(pd^n)}$. Then
$r_n\uparrow1$, so $b_n\notin E$ whatever the choice of root. Choose
$r_n<r_n'<r_{n+1}$. On the closed disk of radius $r_n'$ use
\begin{equation}\label{eq:target}
  f^{\circ(n+1)}(Y)=\Psi(\tau^{pd^{n+1}}).
\end{equation}
The right side is meromorphic on a neighborhood, with only a pole at
zero. As for \eqref{eq:others}, continuation is possible off a finite set
$E_n$ consisting of zero and the preimages of the critical values of the
iterate. The initial germ $Y=\Psi(\tau^p)$ satisfies \eqref{eq:target}.

At $\tau_0=\varphi_i(w_0)$ sufficiently close to zero and nonzero, all
$d^{n+1}$ solutions of \eqref{eq:target} are the distinct values
$\Psi(\xi\tau_0^p)$ with $\xi^{d^{n+1}}=1$. This follows from univalence
on a fixed initial punctured disk and \eqref{eq:iter}. It works
simultaneously for all $n$. So the base point is regular.
Choose it also outside $E$.

The map $\tau\mapsto\tau^{pd^n}$ is biholomorphic near $b_n$. Take the
inverse image there of a sufficiently small circle as in
Lemma~\ref{lem:first}, based at a point of modulus less than $r_n$ in the
$\tau$-plane. Its closed interior lies inside $D_{r_n'}$, misses $E$, and
meets $E_n$ at most at $b_n$. Join $\tau_0$ to its base point in
$D_{r_n}\setminus(E\cup E_n)$, go around the circle and retrace the
joining path. The disk with finitely many points removed is path
connected. The local loop bounds a disk regular for the other equations
\eqref{eq:others}, so each other branch returns, even if the outward path
changed its branch. Passing to $w=\varphi_i^{-1}(\tau)$ gives the required
closed path with no choice of an inverse $p$-th root. The loop has winding
number zero around the origin.

On the outward path the iterate $X=f^{\circ n}(Y)$ of the continued $Y$ is
exactly the initial single-valued germ $\Psi(\tau^{pd^n})$, since
$|\tau|<r_n$. Around the small circle $X$ changes branch by
Lemma~\ref{lem:first}, applied in the variable $\sigma=\tau^{pd^n}$. On
the reversed path it cannot become the original germ again, because the
reversal of analytic continuation along a path is injective on continued
germs. At the base point \eqref{eq:target} forces the returned $Y$ to be
$\Psi(\zeta\tau^p)$ with $\zeta^{d^{n+1}}=1$. If $\zeta^{d^n}=1$, then by
\eqref{eq:iter} its $n$-th iterate would be unchanged, a contradiction.
Thus
\begin{equation}\label{eq:rotation}
  \zeta^{d^{n+1}}=1,\qquad \zeta^{d^n}\ne1.
\end{equation}
These disjoint sets of rotations for successive $n$ give infinitely many
distinct returns. The argument detects the moved iterate without assuming
that every branch over a critical value ramifies.

All paths avoid zero. Each $h_j$ for $j\ge i$ has nonzero derivative there,
by its biholomorphic root coordinate. So the continuation can be taken in
the individual chart variables. Differentiation of analytic germs commutes
with continuation, and $s\,d/ds$ commutes with rotation by precomposition.
This proves the assertion about all Euler jets, with no scalar rotation
factor. The coefficients are single-valued as meromorphic functions on
the full domain of the paths.
\end{proof}
\begin{lemma}\label{lem:indep}
In one nested class, all ordinary jets of the indicated chart germs are
algebraically independent over $\mathcal K(U_k)$, the field of single-valued
meromorphic functions on $U_k$ restricted to the initial region.
\end{lemma}

\begin{proof}
First replace reciprocal outputs by the original $\Psi_i$, and ordinary
jets by the Euler jets
\[
  J_{ij}(s)=(s\,d/ds)^j\Psi_i(s).
\]
For every truncation these are invertible triangular changes over the
argument field. At positive order $j$, inversion of a value has the
coefficient $-\Psi_i^{-2}$ on its highest derivative, and the Euler
operator has $s^j$ on the $j$-th derivative. These are nonzero meromorphic
germs. At order zero inversion is its own inverse. It suffices to treat
complete initial lists at arbitrary truncations, because any finite
selection lies in such a list.

For a single map the $J_{ij}(s)$ are algebraically independent over $\C$.
Indeed $f_i$ is nonexceptional, so $\Psi_i$ is differentially transcendental over $\C(s)$ by Lemma~\ref{lem:chartdt}.
The triangular changes above give the assertion for the Euler jets.

We argue by descending induction on $i$, proving the independence of the
lists from $i$ through $k$. The empty list starts the induction. Suppose a
nonzero polynomial relation over $\mathcal K(U_k)$ exists. Collect the
monomials in the $i$-th list:
\begin{equation}\label{eq:rel}
  \sum_\nu A_\nu(w)\prod_{j=0}^{\ell_i}J_{ij}(h_i(w))^{\nu_j}=0.
\end{equation}
The $A_\nu$ are evaluations of polynomials in later lists with
single-valued meromorphic coefficients. At least one is a nonzero germ,
by induction. Choose a sufficiently small nonzero $w_0$ avoiding the poles
of these coefficients and evaluations. Such points form an open set. The
relation continues along each loop of Lemma~\ref{lem:rot}. Identities of
meromorphic germs continue through isolated poles, or one may make the
joining paths avoid them. On return all $A_\nu$ have the same germ as
initially. Consequently the one-variable function
\[
  s\longmapsto\sum_\nu A_\nu(w_0)\prod_jJ_{ij}(s)^{\nu_j}
\]
vanishes at the infinitely many points $\zeta h_i(w_0)$ of
\eqref{eq:rotation}. They lie on a circle strictly inside the initial
punctured disk. By compactness they have a limit point there, so the
function vanishes identically. The one-map independence makes every
$A_\nu(w_0)$ zero. Varying $w_0$ forces every coefficient germ to vanish.
This is a contradiction.

In this induction an argument $h_j$ with $j<i$ remains an allowed
coefficient, even if the corresponding output does not continue throughout
$U_i$. The use of $\mathcal K(U_k)$ removes that output from \eqref{eq:rel}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:nested}]
The first assertion is Lemma~\ref{lem:indep}.
Pullback by a nonconstant holomorphic $w(t)$ is injective on the field of one-variable meromorphic germs, by the open mapping property, or by restriction to a nonconstant complex line through the base point.
The statement concerns fields of germs, so quotients by nonzero functions vanishing at the base point are legitimate.
This proves the second assertion, also when the derivative of $w$ vanishes at the base point.
\end{proof}

\section{Several parameters}\label{sec:several}

The inputs of the earlier sections depend on one parameter.
In this section they are holomorphic functions of $m\ge1$ parameters, and the count includes the derivatives of the chart at the inputs.
The method is that of Ax~\cite{Ax71}.
A finite relation among values of the chart is turned into a relation among K\"ahler differentials, and Lie derivatives separate the contact forms of different inputs one at a time.
The hypothesis is that every two inputs have Jacobian rank two.
It is vacuous when $m=1$ and $n\ge2$.
So the result is complementary to the one-parameter theorems.
For two inputs it is the product case of Saleh's conjecture, which is Remark~1.13 in his paper~\cite{Saleh}.
The new feature is that any number of inputs is allowed, with jets of every order, charts of different polynomials and Poincar\'e charts.

All fields have characteristic zero.
$\M$ is the field of meromorphic germs at a point of a polydisk with coordinates $t=(t_1,\dots,t_m)$.
Spans are over $\M$ unless stated.
For a finite family $H$ the field generated over $\C$ is $\C(H)$.
A \emph{direction} is a class of inputs with proportional gradients over $\M$.
All results concern germs.
They give no information about the numbers obtained by evaluating the inputs at a fixed point.
For inverse values, see \cite[Theorem~7.1]{LitBottcher} for large-argument value estimates and \cite[Theorems~8.1 and~8.2]{LitBottcher} for fixed-argument relation bounds along the forward orbit.

\subsection{Differentials, contact forms and separation}\label{sec:forms}
This subsection turns a finite relation among values of charts into a relation among one-forms.
It then proves that the forms of different inputs can be separated by Lie derivatives.
The method is that of Ax's proof, in a setting where the forms need not be invariant.

Write $\Om=\Om_{\M/\C}$ for the
$\M$-vector space of K\"ahler differentials and $d$ for the universal
derivation. The analytic partial derivatives give an $\M$-linear map
\[
  \rho:\Om\longrightarrow\M^m,\qquad
  \rho(dh)=\nabla h=(\partial_1h,\dots,\partial_mh).
\]
We distinguish $dh$ from $\nabla h$. The analytic chain rule
gives an equality of gradients that may fail for universal differentials.

For a finite tuple $H$ in $\M$ put $V(H)=\spn_{\M}\{dh:h\in H\}$. Then
\begin{equation}\label{eq:dim}
  \dim_{\M}V(H)=\trdeg_{\C}\C(H).
\end{equation}
To see this, choose a maximal algebraically independent subtuple. Differentiating
separable minimal polynomials expresses all remaining differentials in
its span. Extend the subtuple to a transcendence basis of $\M$ over
$\C$. The coordinate derivations of the purely transcendental field
extend to the separable algebraic extension $\M$. Applying them to a
linear relation proves independence. This also explains why coefficients
from the whole field $\M$ may be used.

Let $z_i\in\M$ be nonconstant holomorphic germs. Write $i\sim h$ if
$\nabla z_i$ and $\nabla z_h$ are proportional over $\M$. Since each
gradient is nonzero this is an equivalence relation. We call each class a
\emph{direction}. For each $i$ take a one-variable meromorphic germ $F_i$ at
the value of $z_i$ and put
\[
  Y_{ij}=F_i^{(j)}(z_i),\qquad
  \omega_{ij}=dY_{ij}-Y_{i,j+1}\,dz_i\qquad(j\ge0).
\]
The differentiation in $F_i^{(j)}$ precedes the substitution. The
analytic chain rule gives $\rho(\omega_{ij})=0$. We call the $\omega_{ij}$
the \emph{contact forms}.

For a meromorphic vector field $D=\sum_ka_k\partial_k$ the Lie derivative
on $\Om$ is the additive operator determined by
\[
  \Lie_D(b\,dh)=D(b)\,dh+b\,d(Dh).
\]
It respects additivity and the rule $d(hg)=h\,dg+g\,dh$, because $D$
satisfies the product rule. It kills differentials of constants. Hence it
is well defined. Since $DY_{ij}=Y_{i,j+1}Dz_i$ we obtain
\begin{equation}\label{eq:lie}
  \Lie_D\omega_{ij}
  =d(Y_{i,j+1}Dz_i)-Y_{i,j+2}(Dz_i)\,dz_i-Y_{i,j+1}\,d(Dz_i)
  =(Dz_i)\,\omega_{i,j+1}.
\end{equation}
The calculation allows variable coefficients $a_k$.

\begin{lemma}\label{lem:sep}
Suppose that within each direction the forms $\omega_{ij}$ of all indices
of the direction and all orders $j\ge0$ are linearly independent over
$\M$. Then the union of these forms over all directions is linearly
independent over $\M$.

The conclusion also holds if, in \emph{one} direction with representative
$w$, the whole list is replaced by any independent finite list of forms
$\eta_b$ satisfying $\Lie_D\eta_b=0$ whenever $Dw=0$.
\end{lemma}

\begin{proof}
Suppose a finite nontrivial relation exists. If only the replacement list
occurs, this contradicts its independence. Otherwise fix an index $i$
with at least one nonzero coefficient of some $\omega_{ij}$, and let
$j_*$ be the largest such $j$ for this index.

Take any other direction present in the relation, with representative
$v$. The two rows $\nabla z_i,\nabla v$ are independent over $\M$.
Solving two linear equations over $\M$ gives a meromorphic vector field
with $Dz_i=1$ and $Dv=0$. All arguments of the direction of $v$ are
annihilated by $D$. Hence all their forms are fixed: their Lie derivatives
vanish. This includes the replacement list if it is the list being
removed.

Divide the relation by a nonzero coefficient in the direction of $v$ and
apply $\Lie_D$. In that direction only coefficients are differentiated.
The normalized term disappears and no new term appears in that direction.
At the index $i$ the coefficient of $\omega_{i,j_*+1}$ equals the
normalized coefficient of $\omega_{i,j_*}$ before differentiation, by
\eqref{eq:lie}. It is nonzero. So a nontrivial finite relation remains.

If there is a replacement list, remove it first. Then it is never
differentiated transversally. Repeat the operation until the chosen
direction disappears. The number of its terms falls at each step. No
direction already removed can recur, since \eqref{eq:lie} preserves
indices. The other lists may grow, but each is finite at the start of its
own elimination. After finitely many steps a nontrivial relation remains
in the direction of $i$, which contradicts its assumed independence.
\end{proof}

\begin{lemma}\label{lem:single}
For a single nonconstant $z$ the forms $\omega_j$ of all orders are
independent if and only if $F$ is differentially transcendental over
$\C(s)$ in its own variable $s$.
\end{lemma}

Here $F$ is differentially transcendental over $\C(s)$ if it satisfies no
nontrivial algebraic differential equation with coefficients in $\C(s)$.
Equivalently $F,F',F'',\dots$ are algebraically independent over $\C(s)$.

\begin{proof}
Substitution $s\mapsto z$ is injective on the field of one-variable
meromorphic germs at the value of $z$. Indeed a nonzero germ there is a
power of the local parameter times a unit, and its pullback is nonzero.
Thus differential transcendence is equivalent to the algebraic
independence of $z,Y_0,\dots,Y_k$ over $\C$ for every $k$. By
\eqref{eq:dim} this means independence of their differentials. The
triangular change from $dz,dY_0,\dots,dY_k$ to $dz,\omega_0,\dots,\omega_k$
has determinant one over $\M$. The first vector is independent of the
others whenever they are independent, because it has nonzero analytic
gradient and they have gradient zero. This gives both implications.
\end{proof}
\subsection{The rank inequalities}\label{sec:rank}
This section proves the two lower bounds for arbitrary one-variable germs
$F_i$. The only property of the germs that the proof uses is that their
contact forms are independent. Lemma~\ref{lem:single} reduces this to
differential transcendence. The next section verifies it for polynomial
charts. We also prove a version in which one direction carries arbitrary
germs.

For a finite list of nonconstant holomorphic germs $z_i$ and orders
$\ell_i\ge0$ put
\[
  r=\rk_{\M}(\partial_kz_i)_{i,k},\qquad
  N=\sum_i(\ell_i+1),\qquad
  \GG=(z_i,\ Y_{ij}:0\le j\le\ell_i).
\]
Each argument occurs once in $\GG$.

\begin{theorem}\label{thm:rank}
Suppose each $F_i$ is differentially transcendental and each pair of
distinct indices has $\rk\nabla(z_i,z_h)=2$. Then
\begin{equation}\label{eq:rank}
  \trdeg_{\C}\C(\GG)\ \ge\ N+r,\qquad
  \trdeg_{\C(t)}\C(t,\GG)\ \ge\ N.
\end{equation}
\end{theorem}

\begin{proof}
The directions are singletons. Lemmas~\ref{lem:sep} and~\ref{lem:single}
give $N$ independent forms $\omega_{ij}$ with $j\le\ell_i$. They belong to
$V(\GG)$, because $Y_{i,\ell_i+1}$ occurs only as a scalar in $\M$. The
analytic chain rule gives $\dim\rho(V(\GG))=r$. So \eqref{eq:dim} gives
\[
  \trdeg_{\C}\C(\GG)=r+\dim\big(V(\GG)\cap\ker\rho\big)\ \ge\ r+N.
\]
On adjoining $t$ the image of $\rho$ becomes all of $\M^m$, since
$\rho(dt_k)$ are its standard basis. The kernel still contains the same
$N$ forms. The coordinates $t_k$ are algebraically independent, so
\[
  \trdeg_{\C(t)}\C(t,\GG)=\dim V(t,\GG)-m
  =\dim\big(V(t,\GG)\cap\ker\rho\big)\ \ge\ N.
\]
We do not lose $m-r$ when the number of variables exceeds
the rank of the arguments. All Lie derivatives were taken before passing
to the relative count.
\end{proof}

If several indices lie in one direction, one may retain one index of
maximal $\ell_i$ from each direction. This leaves $r$ unchanged. A
stronger result keeps every entry in one such direction.

\begin{theorem}[One free direction]\label{thm:curve}
Let $B$ be one direction and let $\GG_B$ consist of its arguments and the
indicated finite jets. The functions $F_i$ for $i\in B$ may be arbitrary
holomorphic germs. In every other direction assume that its entire family
of forms of all orders is independent. This holds for singletons as in
Theorem~\ref{thm:rank}. Put
\[
  b_B=\trdeg_{\C}\C(\GG_B)-1.
\]
Then both bounds \eqref{eq:rank} hold with $N$ replaced by
\begin{equation}\label{eq:curveN}
  b_B+\sum_{i\notin B}(\ell_i+1).
\end{equation}
\end{theorem}

\begin{proof}
Choose $w=z_h$ with $h\in B$. For each entry $y\in\GG_B$ write
$\nabla y=a_y\nabla w$ with $a_y\in\M$. Such scalars exist because all
arguments of $B$ have proportional gradients and the jets satisfy the
analytic chain rule. The forms
\[
  \eta_y=dy-a_y\,dw
\]
span $V(\GG_B)\cap\ker\rho$. Indeed $dw$ together with these forms spans
$V(\GG_B)$, and $dw$ has nonzero image. By \eqref{eq:dim} a basis among
the $\eta_y$ has size $b_B$.

We check that $Da_y=0$ for every meromorphic vector field $D$ with $Dw=0$.
Differentiate $\partial_ky=a_y\partial_kw$ with respect to $t_l$ and
subtract the equation with $k,l$ exchanged. Commutation of the analytic
partial derivatives gives
\[
  (\partial_la_y)(\partial_kw)=(\partial_ka_y)(\partial_lw).
\]
Since some $\partial_kw\ne0$, the gradient of $a_y$ is proportional to
that of $w$. Thus $Dw=0$ gives $Da_y=Dy=0$, whence $\Lie_D\eta_y=0$.
Apply the second part of Lemma~\ref{lem:sep} to the chosen basis. This
gives the number of independent forms in \eqref{eq:curveN} inside both kernels
in the proof of Theorem~\ref{thm:rank}.
\end{proof}

The number $b_B$ is the exact dimension of the kernel of this list alone.
Locally at a regular point of $w$ the remaining coordinates of a
coordinate system containing $w$ have zero partial derivatives on every
entry of $\GG_B$. Thus these entries are indeed functions of one
variable. For instance, take order zero in $B$ and suppose that the
inverse B\"ottcher graph of the arguments in $B$ satisfies Saleh's
Theorem~1.15~\cite{Saleh} with one-dimensional input. This requires one
nonexceptional polynomial with disconnected Julia set, an algebraic input
branch, and an image outside the proper special subvarieties. Then
$b_B=|B|$. Specialness is tested in Saleh's coordinates, and reciprocating
a nonzero coordinate does not change the generated field. Theorem~\ref{thm:curve}
lets us adjoin transverse singleton directions with no algebraicity
assumption on the enlarged input image.

Here is another sufficient hypothesis within one direction. Suppose the
entire collection of chart jets of the direction is algebraically
independent over the field of its arguments. Extend a transcendence basis
of the argument field by any finite selection of jets. By \eqref{eq:dim}
their differentials are independent modulo the argument differentials.
Their images there agree with those of the corresponding $\omega_{ij}$.
This is a sufficient test only. No converse for several indices is used.
\subsection{Polynomial charts}\label{sec:charts}
We now specialize the inequalities to charts of polynomials.
Let $f$ be a nonexceptional polynomial of degree $d$.
At a finite repelling fixed point $a$ we use the Poincar\'e chart $L$ with $L(0)=a$, $L'(0)=1$ and $L(\lambda s)=f(L(s))$, where $\lambda=f'(a)$.
At infinity we use the germs at zero of $\Psi$ and of $1/\Psi$.
The arguments are taken on domains of the charts, or on branches obtained by analytic continuation of these germs.

\begin{lemma}\label{lem:chart}
If $f$ is nonexceptional, each of these charts is differentially transcendental over the rational function field in its argument.
\end{lemma}

\begin{proof}
For $\Psi$ and $1/\Psi$ this is Lemma~\ref{lem:chartdt}.
Consider a Poincar\'e chart at a finite fixed point, translated to zero.
By the theorem of Becker and Bergweiler~\cite[pp.~465--466]{BB95}, stated in Fernandes~\cite[Theorem~3.1]{Fer} and see also Di~Vizio and Fernandes~\cite[Theorem~1.2]{DVF}, a differentially algebraic Poincar\'e chart of a rational map $R$ is a M\"obius transform of $\exp(\alpha s^q)$, of $\cos(\alpha s^q+\beta)$ or of a Weierstrass-type elliptic function of $\alpha s^q+\beta$, with $q$ rational.
In the first two cases $R$ is M\"obius conjugate to $X^{\pm d}$ or to $\pm C_d$.
As shown in the proof of Lemma~\ref{lem:chartdt}, this makes the polynomial $f$ exceptional.
In the elliptic alternatives the chart is a M\"obius transform of a nonconstant elliptic function evaluated at $\alpha s^q+\beta$ with $q\ne0$ rational and $\alpha\ne0$.
Replace $s$ by a positive integral power of a variable $v$ to clear the denominator of $q$.
The elliptic function followed by the M\"obius map has infinitely many poles, by periodicity and compactness of its torus.
Choose a pole different from $\beta$.
Its preimage under $\alpha v^k+\beta$ with $k\ne0$ an integer contains a point of $\C^\times$.
This is impossible, because the Poincar\'e chart is entire.
Indeed $f^{\circ j}(L(s/\lambda^j))$ extends the initial germ to expanding disks.
\end{proof}

A change of argument by an affine map or an inversion preserves differential transcendence in both directions, as in the proof of Lemma~\ref{lem:chartdt}.
Any polynomial relation among jets of a continued germ would continue back along the same path after denominators are cleared.

\begin{theorem}\label{thm:charts}
Take a finite list of nonexceptional polynomials, possibly with repetitions. For each choose a repelling chart or either B\"ottcher
chart at infinity. Let $z_i(t)$ be nonconstant holomorphic arguments and
suppose that every two distinct indices have generic Jacobian rank two.
With $Y_{ij}=F_i^{(j)}(z_i)$ and $\GG,N,r$ as in Section~\ref{sec:rank},
both inequalities \eqref{eq:rank} hold. In particular, for \emph{two}
charts, with $N=(\ell_1+1)+(\ell_2+1)$,
\begin{equation}\label{eq:two}
  \trdeg_{\C}\C(\GG)=N+2,\qquad
  \trdeg_{\C(t)}\C(t,\GG)\ge N.
\end{equation}
There is no additional exceptional pair under the stated rank hypothesis.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:chart} and Theorem~\ref{thm:rank}. For two charts
$r=2$ and $\GG$ has precisely $N+2$ entries. This gives equality over the
constants.
\end{proof}

For one inverse B\"ottcher chart at order zero and $m=n$ the case of $n$ inputs is Remark~1.13 in Saleh's paper~\cite{Saleh}, and the proof there uses only the theorem of Becker and Bergweiler.
Theorem~\ref{thm:charts} gives it for jets of every order, for charts of different polynomials, for Poincar\'e charts and for $n$ larger than $m$.
For example one chart of $X^2-1$ at the three inputs $x,y,x+y$ in two variables has the five-dimensional graph $(x,y,x+y,Y_1,Y_2,Y_3)$ at order zero.
All three outputs are independent over $\C(x,y)$.
This is not a product of independent disks.

Here is a direct check of the two-chart statement that does not use Lie
derivatives. The submersion theorem at a point of rank two gives a product
of open disks in the image of $(z_1,z_2)$. A polynomial identity on $\GG$
holds there in two independent variables. Expand it in distinct monomials
in the first argument and its chart jets. For each fixed second argument
the monomials are linearly independent over the constants by
Lemma~\ref{lem:chart}. Hence their coefficient polynomials vanish on the
second graph. Lemma~\ref{lem:chart} again forces all these polynomials to
be zero. By \eqref{eq:dim} all $N+2$ differentials are independent.
Subtracting $Y_{i,j+1}dz_i$ from $dY_{ij}$ retains independence. The $N$
resulting forms have zero analytic gradient, so the intersection of their
span with the span of the $dt_k$ is zero. This verifies the relative
conclusion separately.

\subsection{Examples}\label{sec:sharp}
The first example attains both bounds for any number of charts.
The remaining ones show that one cannot add the transcendence degree of the inputs and that the pair-rank hypothesis cannot be dropped.

\begin{example}[Arbitrarily many charts]
Let $f(X)=X^2-1$. Its critical point zero has exact period two. It is
neither a fixed critical point of a power nor a strictly preperiodic
critical point as for the signed quadratic Chebyshev maps. Take one
reciprocal inverse B\"ottcher chart of $f$ and any number $n\ge2$ of
pairwise nonproportional linear forms in $x,y$ as arguments near zero.
They generate $\C(x,y)$. Both lower bounds of Theorem~\ref{thm:charts} are
equalities, since adjoining $N$ jet entries to that field can increase the
transcendence degree by at most $N$. At order zero the three arguments
$x,y,x+y$ give dimension five. For $z=t$ in one variable even a single
chart contributes at most one over $\C(t)$ at order zero. Adding the
Jacobian rank to the relative bound would already fail there.
\end{example}

\begin{example}[Analytic rank and algebraic rank]\label{ex:analyticrank}
Let $L$ be an entire nonexceptional repelling chart and take $x,y,y+L(x)$
as arguments for three copies of $L$. Each pair has rank two. The
arguments alone have transcendence degree three, by
Lemma~\ref{lem:chart} and the independence of $y$ from functions of $x$.
Yet the first value $L(x)$ is the difference of two arguments. At order
zero the total dimension is exactly five, by Theorem~\ref{thm:charts} and
this identity. One cannot always replace $r$ by the transcendence degree
of the inputs.
\end{example}

\begin{example}[A repeated direction]
For one repelling chart the pair $z,\lambda z$ has second output
$f(L(z))$. For one reciprocal B\"ottcher chart the pair $z,z^d$ has second
output $R(L(z))$. These rank-one pairs have graph dimension two at order
zero, by Lemma~\ref{lem:chart}. They show why deleting the pair-rank
hypothesis fails.
\end{example}

The conclusions of this section are functional.
Evaluating the inputs at a fixed point removes the analytic directions on which the proof depends.
For inverse values, see \cite[Theorem~7.1]{LitBottcher} for large-argument value estimates and \cite[Theorems~8.1 and~8.2]{LitBottcher} for fixed-argument relation bounds along the forward orbit.

\newcommand{\suK}{\mathcal{K}}
\section{Inputs on a common continuation surface}\label{sec:surface}

The count $n+r$ is attained when the inputs can be continued together to a place where one of them exceeds modulus one.
Up to that place all inputs lie in the disk where the chart is defined, and every output is obtained by continuing the chart along a compact path.
At the first exit from the unit disk, at least one input takes values of modulus one on a real analytic arc.
On that arc the active inputs behave like exponentials of real phases.
The outputs of exponentials are independent, because the chart has a natural boundary on the circle and the circle gives rise to all the separation we need.
This section turns that idea into a theorem.
It does so for every number of inputs and every transcendence degree of the inputs, and for both topologies of the Julia set.

\subsection{The theorem and its corollaries}\label{su:sec:statement}

Throughout, $f$ is nonexceptional and $\Psi$ is one chart, as in Section~\ref{sec:setting}.
Let $R_f$ be the radius of Proposition~\ref{prop:domain}.
It equals $1$ if $J_f$ is connected.
In both cases $\Psi$ extends to a meromorphic function on $|s|<R_f$ that is holomorphic on $0<|s|<R_f$ and has a simple pole at $0$.
We use that $\Psi$ is injective on $0<|s|<R_f$.
For connected $J_f$ this is Proposition~\ref{prop:domain}, and for disconnected $J_f$ it is Lemma~\ref{lem:first}(a).

Let $S$ be a connected Riemann surface and $w_1,\dots,w_n$ nonconstant meromorphic functions on $S$.
At a common ordinary point $p_0\in S$ assume that every $w_i$ is holomorphic with $0<|w_i(p_0)|<R_0$, where $R_0\le R_f$ is the radius on which $\Psi$ is the given germ.
Put $Y_i=\Psi(w_i)$ as germs at $p_0$.
We write $\M(S)$ for the field of meromorphic functions on $S$, viewed as germs at $p_0$.
A \emph{rational class} of inputs is a maximal set of inputs whose logarithmic differentials $dw_i/w_i$ are proportional over $\Q$.
Inside a rational class we call two entries \emph{equivalent} if their outputs are algebraically dependent over $\C$.
Two nonconstant germs that are algebraically dependent over $\C$ lie on a common irreducible curve.
So equivalence is an equivalence relation.
Write $r=\trdeg_{\C}\C(w_1,\dots,w_n)$ and $D=\trdeg_{\C}\C(w_i,Y_i:1\le i\le n)$.
We say that the inputs satisfy the \emph{exit condition} if
\begin{equation}\label{su:exit}
  \sup_S|w_i|>1\quad\text{for every }i .
\end{equation}
The supremum is $\infty$ if $w_i$ has a pole.
The points that witness \eqref{su:exit} may differ from one $i$ to another.

\begin{theorem}\label{thm:surface}
Let $w_1,\dots,w_n$ satisfy the exit condition \eqref{su:exit}.
Let $q$ be the total number of equivalence classes, summed over the rational classes.
Then the relative transcendence degree of the outputs over $\M(S)$ is $q$, and
\begin{equation}\label{su:rank}
  D=r+q .
\end{equation}
If the tuple $(Y_1,\dots,Y_n)$ is nonspecial, then $q=n$.
In that case $Y_1,\dots,Y_n$ are algebraically independent over $\M(S)$ and
\[
  \trdeg_{\C}\C(w_i,Y_i:1\le i\le n)=r+n\ \ge\ n+1 .
\]
\end{theorem}

The theorem is stated for germs at a point of $S$.
One may pull the germs back by any nonconstant local parameter, since substitution by a nonconstant germ is injective on meromorphic germs.
The theorem applies to a list of inputs on $S$ even when different inputs exceed modulus one at different points.

For a class whose outputs are pairwise independent the count $q$ is the number of entries.
The power pair is the example that shows the count is exact.
For inputs $(s,s^d)$ on $S=\C$ the two entries lie in one rational class and $Y_2=f(Y_1)$.
So they are equivalent.
Hence $q=1$ and $D=1+1=2$, as it must be, since the pair is special.

The exit condition holds automatically on many surfaces.

\begin{corollary}\label{cor:nobounded}
Let $S$ be a connected Riemann surface on which every bounded holomorphic function is constant.
Then \eqref{su:exit} holds for every list of nonconstant meromorphic functions on $S$.
This applies to the following surfaces.
\begin{enumerate}
\item[(a)] The plane $\C$, by Liouville's theorem.
Here the inputs may be arbitrary nonconstant meromorphic functions on $\C$, including functions with an essential singularity at infinity.
\item[(b)] Compact surfaces and finitely punctured compact surfaces.
A meromorphic function with a pole already satisfies \eqref{su:exit}.
A bounded holomorphic function on a punctured compact surface extends over the punctures by Riemann's theorem, hence is constant.
\end{enumerate}
In particular, Theorem~\ref{thm:surface} holds for the following inputs.
\begin{enumerate}
\item[(c)] Germs on an algebraic input curve.
Let $w_1,\dots,w_n$ be germs with $r=1$.
Let $X$ be the normalization of the closure of the curve they parametrize.
Then the $w_i$ are meromorphic on the compact surface $X$, and the theorem applies at a regular point with a local parameter.
For nonspecial outputs $D=n+1$.
\item[(d)] A finite array $w_i\circ T_\nu$, where each $T_\nu$ is a holomorphic automorphism of $S$ chosen independently, provided that the array has a common chart point.
The rational classes and $q$ are computed for the array.
\end{enumerate}
\end{corollary}

\begin{proof}
Suppose $\sup_S|w_i|\le1$.
Then $w_i$ has no pole and is a bounded holomorphic function on $S$, hence constant.
This contradicts nonconstancy.
For (b), a meromorphic function on a compact surface has a pole unless it is constant.
For (c) we pass to the normalization.
A nonconstant germ is injective on meromorphic germs by the open mapping theorem, so the passage preserves every field in Theorem~\ref{thm:surface}.
For (d), composition with a bijection of $S$ preserves the supremum and nonconstancy.
\end{proof}

For $r=1$ the corollary is Theorem~\ref{thm:degone} together with its disconnected counterpart, which is Saleh's Theorem~1.15 on a regular parameter of the input curve~\cite{Saleh}.
The new content is for $r\ge2$ and for connected $J_f$ with a transcendental input.
Theorem~\ref{thm:surface} also gives the connected-Julia-set analogue of Saleh's theorem for inputs lying on an algebraic curve, with no assumption that $J_f$ is disconnected.

Two sources of nonspeciality will be needed.
The first reduces the pair hypothesis to nonspeciality.

\begin{lemma}\label{su:pairhyp}
Let $(Y_1,\dots,Y_n)$ be nonspecial.
Then no two distinct entries of one rational class are equivalent.
That is, $Y_i$ and $Y_j$ are algebraically independent over $\C$ whenever $i\ne j$ lie in one rational class.
\end{lemma}

\begin{proof}
This is Lemma~\ref{tr:pairs}.
\end{proof}

The second is a test by heights.
It will give nonspecial tuples when the inputs are exponentials, and distinct scales of one input.
Write $g_j=-\log|w_j|$ on the domain where $w_j$ is holomorphic and nonzero.
For $m\in\N^n$ put $W_m=\sum_jm_jg_j$.

\begin{lemma}\label{su:heights}
Let $w_1,\dots,w_n$ be germs at a point $t_0$, with values in $0<|w|<R_0$.
Suppose that $W_m-W_{m'}$ is not identically zero near $t_0$ for any $m\ne m'$ in $\N^n$.
Then $(Y_1,\dots,Y_n)$ is nonspecial.
\end{lemma}

\begin{proof}
Suppose the tuple lies in a proper preperiodic algebraic set $W$, say $F^a(W)=F^b(W)$ with $a<b$, where $F=(f,\dots,f)$.
The closed sets $F^k(W)$ for $a\le k<b$ are proper, since $F$ is finite.
Let $P$ be a nonzero polynomial vanishing on their union.
For $k\ge a$ the set $F^k(W)$ is one of them.
So $P(F^k(Y))=0$ for all $k\ge a$.
By the functional equation $F^k(Y)=(\Psi(w_j^{d^k}))_j$ near $t_0$.
Write $\Psi(s)=c/s+O(1)$ with $c\ne0$.
For $|w_j(t)|<1$ we have
\[
  \log|\Psi(w_j(t)^{d^k})|=d^kg_j(t)+\log|c|+o(1)\qquad(k\to\infty).
\]
Hence for a monomial $Y^m$ the logarithm of the modulus of $F^k(Y)^m$ is $d^kW_m(t)+|m|\log|c|+o(1)$.
Let $P=\sum p_mx^m$.
The hypothesis says that each function $W_m-W_{m'}$, being real analytic and not identically zero near $t_0$, has a nowhere dense zero set.
So there is a point $t$ near $t_0$ at which the maximum of $W_m$ over the finitely many $m$ with $p_m\ne0$ is attained at a unique $m_0$.
At this point the term $m_0$ dominates the sum by a factor that grows like $e^{\delta d^k}$.
Hence $P(F^k(Y(t)))\ne0$ for large $k$.
This is a contradiction.
\end{proof}

\begin{lemma}\label{su:scales}
Let $u$ be a nonconstant germ with $u(t_0)\ne0$ small, and let $c\ne c'$ be small positive reals.
Then $\Psi(cu)$ and $\Psi(c'u)$ are algebraically independent over $\C$.
\end{lemma}

\begin{proof}
Here $g_1=g_u-\log c$ and $g_2=g_u-\log c'$ with $g_u=-\log|u|$.
For $m\ne m'$ the difference $W_m-W_{m'}$ equals $(|m|-|m'|)g_u-\sum_j(m_j-m_j')\log c_j$ with $c_1=c$ and $c_2=c'$.
It vanishes identically only if $|m|=|m'|$, because $g_u$ is not constant, and then $(m_1-m_1')(\log c-\log c')=0$.
This forces $m=m'$.
So the pair is nonspecial by Lemma~\ref{su:heights}.
The inputs $cu$ and $c'u$ have transcendence degree one.
By Lemma~\ref{su:pairhyp}, the outputs are independent over $\C$.
\end{proof}

The next result realizes every value of $r$ with nonspecial outputs.

\begin{proposition}\label{su:exp}
Let $1\le r\le n$.
There are inputs $w_j(t)=c_j\exp(\lambda_jt)$ on $S=\C$, with $\trdeg_{\C}\C(w_1,\dots,w_n)=r$, whose outputs near $t=0$ are nonspecial and for which
\[
  \trdeg_{\C}\C(w_j,Y_j:1\le j\le n)=n+r .
\]
In general, for exponential inputs the transcendence degree of the inputs is the $\Q$-rank of the slopes $\lambda_j$.
\end{proposition}

\begin{proof}
Choose $\mu_1,\dots,\mu_r\in\C^\times$ linearly independent over $\Q$.
Choose slopes $\lambda_j\in\{\mu_1,\dots,\mu_r\}$ taking each value at least once.
Choose small positive $c_j$ with $\log c_1,\dots,\log c_n$ linearly independent over $\Q$.
This is possible since each condition removes a countable set.
Exponentials $e^{\nu t}$ with distinct $\nu\in\C$ are linearly independent over $\C$.
The monomials in $e^{\mu_1t},\dots,e^{\mu_rt}$ have distinct exponents $\sum k_s\mu_s$, since the $\mu_s$ are independent over $\Q$.
So they are linearly independent, and $e^{\mu_1t},\dots,e^{\mu_rt}$ are algebraically independent.
Hence $\trdeg\C(w_j)=r$.
Applied to arbitrary slopes, the same argument gives the rank statement.

For a nonzero $\nu\in\Z^n$ the function $\sum_j\nu_jg_j$ equals $-\sum_j\nu_j\log c_j-\Re\big((\sum_j\nu_j\lambda_j)t\big)$.
It vanishes identically only if both $\sum\nu_j\lambda_j=0$ and $\sum\nu_j\log c_j=0$.
The second is impossible for $\nu\ne0$.
So Lemma~\ref{su:heights} shows that the outputs are nonspecial.
The surface $S=\C$ satisfies the exit condition by Corollary~\ref{cor:nobounded}.
Two inputs lie in one rational class exactly when their slopes are equal, since the $\mu_s$ are independent over $\Q$.
By Lemma~\ref{su:pairhyp} no two entries of a class are equivalent.
So $q=n$ and Theorem~\ref{thm:surface} gives $D=r+n$.
\end{proof}

\subsection{Arcs}\label{su:sec:arcs}

The proof of Theorem~\ref{thm:surface} reduces to a statement at a regular arc of the unit-modulus locus.
We recall the notion of regular arc from Section~\ref{sec:transport}.
It is a triple $(V,\gamma,(w_i)_{i\in A})$ with $V$ a disk centered at a real point, $\gamma=V\cap\R$, $V^+=V\cap\{\Im z>0\}$, and $w_i=e^{ia_i}$ with $a_i$ holomorphic on $V$, real on $\gamma$ with $a_i'>0$ there, and $\Im a_i>0$ on $V^+$ (Definition~\ref{tr:arcdef}).
For a rational class of $A$ the class coordinate $\varphi$ is the coordinate of Section~\ref{sec:transport}.
It is a holomorphic map near $\gamma$, real on $\gamma$ with $\varphi'>0$, such that $a_i=p_i\varphi+\beta_i$ for $i$ in the class with positive integers $p_i$.
There are finitely many classes in $A$.

We need a patch to which the coefficient field is attached.
Fix a base point $z_1\in V^+$.
A \emph{patch for $z_1$} is a compact set $Q\subset V^+\cup\gamma$ such that, for the class coordinate $\varphi$ of every rational class of $A$, the map $\varphi$ is injective on a neighborhood of $Q$ and $\varphi(Q)$ contains a closed rectangle $[\alpha,\beta]\times[0,\eta]$ with $\varphi(z_1)$ in its interior.
We write $\M_Q$ for the field of germs at $z_1$ of functions meromorphic on a neighborhood of $Q$.

\begin{remark}\label{su:patchex}
Patches exist near every point of $\gamma$.
Fix $x_0\in\gamma$.
Each class coordinate has the expansion $\varphi(z)=\varphi(x_0)+\varphi'(x_0)(z-x_0)(1+o(1))$.
Choose $\rho>0$ so that each $\varphi$ is injective on $|z-x_0|<2\rho$ and the error factor differs from one by less than $1/10$. Rouch\'e's theorem shows that the full disk of radius $\rho$ maps over the disk of radius $0.9\rho\varphi'(x_0)$ about $\varphi(x_0)$. Reflection across the real axis and the positive derivative put the preimages of its upper half in the upper half disk. Take $Q$ to be the closed upper half disk of radius $\rho$ and $|z_1-x_0|<\rho/4$. The rectangle centered horizontally at $\Re\varphi(z_1)$, of half-width $\rho\varphi'(x_0)/4$ and top $\Im\varphi(z_1)+\rho\varphi'(x_0)/4$, lies in that image and contains $\varphi(z_1)$ in its interior.
\end{remark}

\begin{theorem}\label{thm:arcsurf}
Let $(V,\gamma,(w_i)_{i\in A})$ be a regular arc and let $z_1\in V^+$.
For $i\in A$ let $Y_i$ be a germ at $z_1$ with the following property.
If $J_f$ is connected, $Y_i=\Psi(w_i)$.
If $J_f$ is disconnected, there is $m\ge0$ with $|w_i(z_1)|^{d^m}<R_f$ and $f^m(Y_i)=\Psi(w_i^{d^m})$ near $z_1$, for every $i\in A$.
Assume that in every rational class of $A$ any two distinct outputs are algebraically independent over $\C$.
Let $Q$ be a patch for $z_1$.
Then the outputs $Y_i$, $i\in A$, are algebraically independent over $\M_Q$.
\end{theorem}

For nonspecial tuples the pair hypothesis is Lemma~\ref{su:pairhyp}.
The conclusion is a statement about coefficients that are meromorphic across the arc.

\begin{proof}[Proof for connected $J_f$]
This is Theorem~\ref{thm:arc}(b).
There the conclusion is independence over the meromorphic germs $\M_{x_0}$ at a point $x_0\in\gamma$, inside the field of germs on the upper side.
Pull back one of the rectangles in the patch definition by its class coordinate. Its interior connects $z_1$ to the upper side near a point $x_0$ of its real edge. The coefficients are meromorphic near the pulled-back rectangle and the outputs are holomorphic on $V^+$. Thus the relation continues to that upper side.
So it is a relation over $\M_{x_0}$.
The coefficients that are nonzero germs at $z_1$ stay nonzero.
This contradicts Theorem~\ref{thm:arc}(b).
\end{proof}

We now prove the disconnected case.
The main step is Lemma~\ref{su:loops}, which separates one output from a finite array of others.
Its proof is by contradiction from a nonzero polynomial $\mu$ with coefficients in $\M_Q(C_1,\dots,C_l)$ that annihilates $F$.
For large $N$ it chooses a point $x_N$ of height $H/d^N$ above the real edge of $Q$ at which $e^{id^Nx_N}$ is the first singularity of $\Psi$ given by Lemma~\ref{lem:first}, while every $C_j$ and every coefficient of $\mu$ is unramified at $x_N$.
Finding such an admissible point is the combinatorial part of the proof, and it uses the hypothesis that no $b_j$ is a rational multiple of $x$ plus a constant.
A small loop about $x_N$ then returns every $C_j$ and every coefficient to itself but changes $F$, so the continued germ is another root of $\mu$.
Doing this at scales $N_1<N_2<\cdots$ produces infinitely many distinct roots, which is impossible.

\begin{lemma}\label{su:loops}
Let $J_f$ be disconnected and put $H=-\log R_f>0$.
Let $Q=[\alpha,\beta]\times[0,\eta]$ be a closed rectangle in the plane of a variable $x$, and let $x_*$ be an interior point of $Q$ with $\Im x_*>H$.
Let $b_1,\dots,b_l$ be holomorphic on a neighborhood of $Q$, real on $[\alpha,\beta]$ with $b_j'>0$ there, with $\Im b_j>0$ on $Q\setminus\R$ and $\Im b_j(x_*)>H$.
Assume that no $b_j$ is of the form $\lambda x+\gamma_0$ with $\lambda\in\Q$.
Put $F(x)=\Psi(e^{ix})$ and $C_j(x)=\Psi(e^{ib_j(x)})$, as germs at $x_*$.
Let $\M_Q$ be the field of germs at $x_*$ of functions meromorphic on a neighborhood of $Q$.
Then $F$ is transcendental over $\M_Q(C_1,\dots,C_l)$.
No relation among $b_1,\dots,b_l$ is required.
\end{lemma}

\begin{proof}
Assume that $F$ is algebraic over $\suK=\M_Q(C_1,\dots,C_l)$. Clear the denominators in a nonzero relation to obtain a nonzero polynomial $\mu\in\M_Q[C_1,\dots,C_l][T]$ that annihilates $F$. Fix polynomial expressions for its coefficients in the $C_j$, with coefficients in $\M_Q$.
Its degree is at least one.
Write $e^{-H}=R_f$.
Let $a_0=e^{i\theta-H}$ be the point $a$ of Lemma~\ref{lem:first}.
The germ $\Psi$ is univalent on $0<|s|<R_f$ by Lemma~\ref{lem:first}(a).
We use that $\Psi$ continued around small circles about $a_0$ is not single valued.
By the proof of Lemma~\ref{lem:first}, $\Psi(s)$ is near $a_0$ a root of $f(Y)=\Psi(s^d)$, whose right side is holomorphic and nonconstant there.
So $\Psi$ has a convergent Puiseux expansion at $a_0$.
In particular the values of a continued branch of $\Psi$ equal a given complex number only at isolated points, also near $a_0$.

\emph{Constants.}
By compactness and the hypotheses there are $0<c\le C$ with $c\,\Im x\le\Im b_j(x)\le C\,\Im x$ on $Q$ for all $j$.
Put $h_N=H/d^N$.
Let $\mathcal X$ be the finite set of numbers $d^{j}G(c_0)$, $j\in\Z$, with $c_0$ an escaping critical point of $f$, that lie in $[cH,CH]$.
It is finite since $G(c_0)>0$ for the finitely many escaping critical points.
Fix an integer $L\ge1$ with $c\,d^L>2$.
Put $M=N+L$.
We consider the equations
\begin{equation}\label{su:iter}
  f^M(T)=\Psi\big(e^{i d^Mb_j(x)}\big),\qquad f^N(T)=\Psi\big(e^{id^Nx}\big).
\end{equation}
At $x=x_*$ they are satisfied by $T=C_j(x_*)$ and $T=F(x_*)$, by the functional equation and the choice of $x_*$ and $b_j(x_*)$.
The first right side is holomorphic on the set $\{x\in Q:\Im x\ge h_N/2\}$ for large $N$, since there $d^M\Im b_j\ge c\,d^Lh_N d^N/2>H$ and so $|e^{id^Mb_j}|<R_f$.
The second right side is holomorphic on $\{\Im x>h_N\}$, since there $|e^{id^Nx}|<R_f$.
Each right side is nonconstant.
So the set of $x$ at which it takes a critical value of $f^M$, respectively $f^N$, is discrete.

\emph{Choice of the place.}
Let $a_0$ be as above and consider the grid
\[
  x_{N,k}=\frac{\theta+2\pi k+iH}{d^N},\qquad k\in\Z,
\]
so that $e^{id^Nx_{N,k}}=a_0$ and $\Im x_{N,k}=h_N$.
Fix a compact subinterval of $(\alpha,\beta)$ of positive length and let $k$ run over the integers with $\Re x_{N,k}$ in it.
Their number tends to infinity with $N$.
We say that $x_{N,k}$ is \emph{admissible} if $x_{N,k}$ is not a pole of one of these meromorphic functions and, for every $j$, the number $\Psi(e^{id^Mb_j(x_{N,k})})$ is not a critical value of $f^M$.
The meromorphic functions from $\M_Q$ in these expressions have finitely many poles in $Q$, and at most that many grid points with given $N$ coincide with one, because the heights $\Im x_{N,k}$ are equal.
Suppose $x_{N,k}$ fails the second condition for some $j$.
A critical point of $f^M$ is a point $T$ with $f^l(T)=c_0$ for a critical point $c_0$ of $f$ and $0\le l<M$.
Since $\Psi(e^{id^Mb_j})$ lies in the escaping set with $G=\Im(d^Mb_j)$, the point $c_0$ escapes and
\[
  \Psi(e^{id^Mb_j(x_{N,k})})=f^{M-l}(c_0),\qquad d^M\,\Im b_j(x_{N,k})=d^{M-l}G(c_0).
\]
Dividing by $d^L$ gives $d^N\Im b_j(x_{N,k})=d^{N-l}G(c_0)$.
The left side lies in $[cH,CH]$.
So the right side belongs to the finite set $\mathcal X$, with $N-l$ in a finite set of integers independent of $N$.

If $b_j$ is not affine, $b_j'$ is a nonconstant real analytic function on the chosen interval.
For each value $\tau\in\mathcal X$ the equation $Hb_j'(s)=\tau$ has finitely many solutions.
Since $d^N\Im b_j(s+ih_N)=Hb_j'(s)+O(d^{-2N})$ uniformly in real $s$, we may choose in advance a smaller closed subinterval of positive length that avoids these solutions by a fixed margin.
For large $N$ no grid point over that subinterval meets the failure condition for such a $j$.

If $b_j(x)=\lambda x+\gamma_0$ is affine, then $\lambda$ is irrational.
For each pair $(c_0,N-l)$ the value $f^{M-l}(c_0)=f^{L+(N-l)}(c_0)$ does not depend on $N$.
Suppose $x_{N,k}$ and $x_{N,k'}$ both give this value for the same pair.
Both have the same height $\lambda h_N$.
So $e^{id^Mb_j(x_{N,k})}$ and $e^{id^Mb_j(x_{N,k'})}$ have the same modulus, which is less than $R_f$.
By Lemma~\ref{lem:first}(a) they are equal.
Hence $d^M\lambda(x_{N,k}-x_{N,k'})\in2\pi\Z$, that is $d^L\lambda(k-k')\in\Z$.
This is impossible for $k\ne k'$ since $\lambda$ is irrational.
So each pair gives at most one failing grid point per $j$.
There are boundedly many pairs.
Together, for large $N$ there is an admissible grid point $x_N=x_{N,k_N}$ over the chosen subinterval.

\emph{The loop.}
Choose $\rho_N<h_N/2$ so small that the closed disk $\Delta_N$ of radius $\rho_N$ about $x_N$ contains no pole of a coefficient of $\mu$, that for every $j$ the right side of the first equation in \eqref{su:iter} takes no critical value of $f^M$ on $\Delta_N$, and that the circle $\partial\Delta_N$ avoids the exceptional points for the continuation of $F$ described below.
Then $d^N\rho_N$ is smaller than the radius of Lemma~\ref{lem:first}.
Join $x_*$ to $x_N+i\rho_N$ by a path $\sigma_N$ in the open rectangle $\{\Im x>h_N\}\cap\operatorname{int}Q$, avoiding the discrete exceptional sets of \eqref{su:iter} and the poles of the meromorphic functions from $\M_Q$.
This is possible since the open rectangle minus a discrete set is path connected.
Let $\ell_N$ be the loop that follows $\sigma_N$, goes once around $\partial\Delta_N$ and returns along $\sigma_N^{-1}$.

Every $C_j$ continues along $\ell_N$.
Along $\sigma_N$ and $\Delta_N$ the first equation of \eqref{su:iter} has a single valued right side and $C_j$ is a continuous root of it.
Away from the discrete exceptional set the roots form an unramified cover.
On $\Delta_N$ there are $d^M$ distinct holomorphic roots, since $x_N$ is admissible.
So $C_j$ returns to itself after the circle, whatever branch it has on arrival, and hence also after $\ell_N$.
The meromorphic functions from $\M_Q$ are single valued on a neighborhood of $Q$.
So every coefficient of $\mu$ returns to itself.

The germ $F$ continues along $\sigma_N$ as a root of the second equation of \eqref{su:iter}, with principal right side.
Around $\partial\Delta_N$ the quantity $e^{id^Nx}$ circles $a_0$ once.
By Lemma~\ref{lem:first}, the continuation of $\Psi$ around $a_0$ is not trivial.
Hence $f^N(F)$ changes at the end of the circle.
Here $F$ continues along the circle since $\rho_N$ avoids the values at which the continued $\Psi$ is a critical value of $f^N$.
This is possible since these values are isolated by the remark on the Puiseux expansion.
The continued germ after $\ell_N$ is a germ $F^{(N)}$ at $x_*$.
By the injectivity of continuation along $\ell_N^{-1}$, the germ $f^N(F^{(N)})$ is not the principal germ $\Psi(e^{id^Nx})$ at $x_*$.
Applying $\mu$ and using that the coefficients and the $C_j$ return, we get $\mu(F^{(N)})=0$.

\emph{Infinitely many roots.}
Choose $N_1<N_2<\cdots$ successively.
Suppose $N_1,\dots,N_{\nu-1}$ are chosen.
All points of the paths $\ell_{N_\mu}$ for $\mu<\nu$ have height at least $h_{N_\mu}/2$.
Take $N_\nu$ so large that $h_{N_\nu}<h_{N_\mu}/2$ for $\mu<\nu$.
Then the right side $\Psi(e^{id^{N_\nu}x})$ is single valued and principal along $\ell_{N_\mu}$.
The identity $f^{N_\nu}(F)=\Psi(e^{id^{N_\nu}x})$ at $x_*$ continues along $\ell_{N_\mu}$.
So $f^{N_\nu}(F^{(N_\mu)})$ is principal, while $f^{N_\nu}(F^{(N_\nu)})$ is not.
Hence $F^{(N_\nu)}$ differs from $F^{(N_\mu)}$ for $\mu<\nu$ and from $F$.
These are infinitely many distinct germs, all roots of the nonconstant polynomial $\mu\in\suK[T]$.
A polynomial of positive degree over a field has finitely many roots in a field of germs.
This is a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:arcsurf} for disconnected $J_f$]
\emph{Reduction to principal germs.}
Let $\widehat Y_i=f^m(Y_i)=\Psi(w_i^{d^m})$.
Then $Y_i$ is a root of $f^m(T)=\widehat Y_i$.
So the two lists generate algebraic extensions of each other over every field, and have equal relative transcendence degrees.
Multiplying the phases by $d^m$ does not change the rational classes.
Two outputs of one class are independent over $\C$ for $Y$ exactly when they are for $\widehat Y$.
So we may replace $w_i$ by $w_i^{d^m}$, $a_i$ by $d^ma_i$, and assume $m=0$.
Now $|w_i(z_1)|<R_f$ and $Y_i=\Psi(w_i)$ near $z_1$.
The regular arc and the patch remain valid, since the patch conditions involve only class coordinates.

\emph{A minimal relation.}
Suppose the outputs satisfy a relation over $\M_Q$.
Choose a subset $\Lambda\subset A$ of least size that is dependent over $\M_Q$, and a relation $P(Y_\Lambda)=0$ with coefficients in $\M_Q$.
The coefficients are meromorphic on a neighborhood of $Q$.
Take a rational class $I_0$ of the tuple indexed by $\Lambda$ and let $\varphi$ be its class coordinate.
Expand $P=\sum_\nu c_\nu\,Y_{I_0}^\nu$ with $c_\nu$ polynomials in the outputs $Y_k$, $k\in\Lambda\setminus I_0$, with coefficients in $\M_Q$.
By minimality of $\Lambda$ some $c_\nu$ is a nonzero germ.
Let $x=\varphi(z)$ and write $w_i=e^{i(p_ix+\beta_i)}$ for $i\in I_0$.
Choose a closed rectangle $\widetilde Q=[\alpha,\beta]\times[0,\eta]\subset\varphi(Q)$ with $x_*=\varphi(z_1)$ in its interior.
It exists by the definition of a patch.
The field $\M_{\widetilde Q}$ of germs at $x_*$ of functions meromorphic on a neighborhood of $\widetilde Q$ contains the coefficients of $P$, after replacing $\widetilde Q$ by a smaller rectangle that still contains $x_*$ in its interior and still reaches $\R$.
Shrinking $\widetilde Q$ makes the field larger, so independence over the smaller rectangle implies independence over the larger one.

\emph{Shifted fields.}
Let $\suK$ be the field generated over $\M_{\widetilde Q}(e^{ix})$ by the germs $Y_k(x+h)=\Psi\big(e^{ia_k(\varphi^{-1}(x+h))}\big)$ and the functions $w_k(x+h)$, for $k\in\Lambda\setminus I_0$ and $h\in2\pi\Z[1/d]$ with $|h|<\delta$.
Here $\delta>0$ is small enough that the shifted germs are defined near $x_*$ and the shifted phases are positive on the rectangle.
The field $\M_{\widetilde Q}$ is shift stable.
Indeed a finite set of germs is meromorphic on a neighborhood $N$ of $\widetilde Q$, and a small translate of $\widetilde Q$ lies in $N$.
So $\suK$ is shift stable in the sense of Section~\ref{sec:transport}, and it contains the field of Theorem~\ref{thm:rankid}.
The outputs of $I_0$ are dependent over $\suK$, since the relation $\sum_\nu c_\nu(Y)Y_{I_0}^\nu=0$ has coefficients in $\suK$, at least one of which is nonzero.
The pair hypothesis of Theorem~\ref{thm:rankid}(b) holds.
So the transcendence degree of $\suK(Y_i:i\in I_0)$ over $\suK$ is the number of $i\in I_0$ with $Y_i$ transcendental over $\suK$, and is therefore less than $|I_0|$.
Hence some $Y_i$, $i\in I_0$, is algebraic over $\suK$.

\emph{The array.}
Its minimal polynomial over $\suK$ has coefficients in $\M_{\widetilde Q}(e^{ix})$ extended by finitely many shifted outputs.
So there are finitely many $k_1,\dots,k_l\in\Lambda\setminus I_0$ and shifts $s_1,\dots,s_l$ with $Y_i$ algebraic over $\M_{\widetilde Q}(e^{ix})(C_1,\dots,C_l)$, $C_\nu=Y_{k_\nu}(x+s_\nu)$.
Use the phase $u=p_ix+\beta_i$ of $w_i$ as coordinate.
It is an affine function of $x$.
The function $e^{ix}$ is entire in $u$, so it lies in the field of germs of functions meromorphic near the image of $\widetilde Q$.
In $u$ we have $Y_i=F(u)=\Psi(e^{iu})$ and $C_\nu=\Psi(e^{ib_\nu(u)})$ with $b_\nu(u)=a_{k_\nu}(\varphi^{-1}(x(u)+s_\nu))$.
Each $b_\nu$ is holomorphic near the image rectangle, real on its real side with $b_\nu'>0$, with $\Im b_\nu>0$ off the real axis.
No $b_\nu$ is affine of rational slope.
Indeed, such a phase would be $a_{k_\nu}(\varphi^{-1}(\cdot+s_\nu))$ with $a_{k_\nu}$ affine of rational slope in $x$.
Then $dw_{k_\nu}/w_{k_\nu}$ would be a rational multiple of $dw_i/w_i$, and $k_\nu\in I_0$.
This contradicts the choice of $k_\nu$.
Finally $\Im u(x_*)>H$ and $\Im b_\nu(x_*)>H$, since $|w_i(z_1)|<R_f$ and $|w_{k_\nu}(z_1+\cdot)|<R_f$ for small shifts.
Lemma~\ref{su:loops} says that $F$ is transcendental over the field of germs of meromorphic functions near the rectangle, together with $C_1,\dots,C_l$.
This contradicts the algebraicity of $Y_i$ over that field.
\end{proof}

\subsection{From the arc to the surface}\label{su:sec:first}

We prove Theorem~\ref{thm:surface}.
First we reduce to independence under a pair hypothesis, then find the arc at a first exit.

\begin{lemma}[Continuation to an exit arc]\label{su:exit-arc}
Suppose a list of nonconstant inputs is meromorphic on a connected surface with a common chart point, and some input exceeds modulus one. There is a regular arc with a nonempty active set, a disk $W$ about a point of the arc, and a path from the chart point along which the outputs continue to a point $z_1$ in the upper side of $W$. The active outputs satisfy the continuation hypotheses of Theorem~\ref{thm:arcsurf}, and the inactive outputs are holomorphic on $W$. There is a patch $Q\subset W$ for $z_1$.
\end{lemma}

\begin{proof}
Write $\Lambda$ for the list.
Let $\Omega$ be the open set of $p\in S$ with $|w_i(p)|<1$ for all $i\in\Lambda$.
Poles are not in $\Omega$.
Let $\Omega_0$ be the component containing $p_0$.
It is a proper subset of $S$ by the exit condition, since some $w_i$, $i\in\Lambda$, exceeds modulus one.
So $\partial\Omega_0\ne\emptyset$ since $S$ is connected.
Let $b\in\partial\Omega_0$.
All $|w_i(b)|\le1$.
At least one equals one, since otherwise $b\in\Omega$ and then $b\in\Omega_0$.
Let $A_b$ be the set of $i\in\Lambda$ with $|w_i(b)|=1$.
For $i\in A_b$ the function $u_i=-i\log w_i$ is holomorphic near $b$, with $u_i(b)$ real and $|w_i|<1$ exactly where $\Im u_i>0$.
It is nonconstant, so in a suitable local coordinate $u_i=u_i(b)+\zeta^{k_i}$.
The set $\{\Im u_i=0\}$ is a union of $2k_i$ real analytic half arcs ending at $b$.
By the identity theorem two such half arcs, for different $i$ or the same, coincide or meet only at $b$ after shrinking.
Near $b$ the set $\Omega$ equals the intersection of the sets $\{\Im u_i>0\}$, $i\in A_b$.
The complement of the union of the half arcs in a small disk is a finite union of sectors.
A sector in $\Omega$ whose closure contains $b$ and that meets $\Omega_0$ lies in $\Omega_0$.
It is bounded by a half arc $\beta_0$ on which $\Im u_i\equiv0$ for some $i$.
On $\beta_0\setminus\{b\}$ the active set $A=\{i\in\Lambda:|w_i|=1\}$ is constant and nonempty.
The other inputs are strictly inside, since $|w_i|\le1$ by continuity and $|w_i|=1$ on a whole half arc would put it in $A$.

\emph{A regular arc.}
Choose $b'\in\beta_0\setminus\{b\}$ avoiding the exceptional points specified below.
In a local coordinate $z$ with $b'=0$, $\beta_0$ equal to the real axis near $0$ and the sector on the upper side, put $a_i=u_i$ for $i\in A$.
Each $a_i$ is real on the real axis and $\Im a_i>0$ above.
So $a_i'\ge0$ on the real axis by the Cauchy--Riemann equations.
Take $b'$ away from the critical points of the $u_i$.
Then $a_i'>0$.
After shrinking we obtain a regular arc $(V,\gamma,(w_i)_{i\in A})$ in the sense of Section~\ref{su:sec:arcs}.
Let $W\subset V$ be a small open disk about $b'$.

For an inactive input exclude its zeros on the arc. For each $M\ge0$, also exclude the preimages of the critical values of $f^M$ under $\Psi(w_i^{d^M})$ wherever $0<|w_i|^{d^M}<R_f$. Each such set is discrete on its domain, since the function is nonconstant. Choose $b'$ outside the countable union.

Take a compact inside path to a point of $W^+$. For the inactive inputs choose $M$ so large that their powered arguments have modulus less than $R_f$ along the path and on $W$. Shrink a disk about $b'$ within $W$ so the inactive equations $f^M(T)=\Psi(w_i^{d^M})$ have no poles or critical-value preimages there. Their roots are holomorphic branches on that disk. Extend the path within the original $W^+$ to a point $z_1$ close enough to $b'$ for a patch inside the smaller disk. The inactive powered arguments remain inside the chart on the extended part. Choose a common iterate $m$ for the active inputs using the maximum of their moduli on the extended compact path, which is strictly below one. The equations $f^m(T)=\Psi(w_i^{d^m})$ have meromorphic right sides near the path. Move the initial and terminal points slightly if necessary and perturb the path to avoid the discrete exceptional sets of both types of equations. The inactive outputs continue to branches on the smaller disk, and the active outputs satisfy the identities of Theorem~\ref{thm:arcsurf} at $z_1$. In the connected case they are the principal outputs by single-valuedness. Rename the smaller disk $W$ and apply Remark~\ref{su:patchex}.
\end{proof}

\begin{proof}[Reduction]
Within each rational class, choose one entry from each equivalence class.
Every other entry $j$ of its class has $Y_j$ algebraic over $\C(Y_i)$ for the representative $i$.
So the relative transcendence degree of $(Y_1,\dots,Y_n)$ over $\M(S)$ equals that of the $q$ representatives.
We show that the representatives are algebraically independent over $\M(S)$.
Two distinct representatives of one rational class are inequivalent.
So they are algebraically independent over $\C$, since two nonconstant germs that are not algebraically dependent are algebraically independent.
This is the pair hypothesis for the representatives.

Granting the independence, the relative degree is $q$.
Then $D=\trdeg\C(w)+\trdeg_{\C(w)}\C(w)(Y)$.
The relative degree over $\C(w)\subset\M(S)$ is at least that over $\M(S)$.
It is at most $q$, since the representatives generate a field over which the $Y_j$ are algebraic, and the $w_j$ lie in $\C(w)$.
So $D=r+q$.
If the tuple is nonspecial, then Lemma~\ref{su:pairhyp} says that no two distinct entries of a class are equivalent, so $q=n$.
\end{proof}

\begin{proof}[Proof that the representatives are independent over $\M(S)$]
Assume they are dependent over $\M(S)$.
Choose a set $\Lambda$ of representatives of least size that is dependent over $\M(S)$, and a relation $P(Y_\Lambda)=0$ with coefficients in $\M(S)$, in the sense of germs at $p_0$.

Apply Lemma~\ref{su:exit-arc} to the list $\Lambda$. Use its notation $A$, $W$, $Q$ and $z_1$.

\emph{The relation.}
Continue the relation $P(Y_\Lambda)=0$ along $\kappa$.
The coefficients are meromorphic on $S$, hence single valued.
So the relation holds at $z_1$ for the continued germs.
Let $A$ be the active set and $I=\Lambda\setminus A$.
Write $P=\sum_\nu c_\nu\,Y_A^\nu$, where $c_\nu$ is a polynomial in $Y_I$ over $\M(S)$.
Since $A\ne\emptyset$, the set $I$ is a proper subset of $\Lambda$.
It is independent over $\M(S)$ by minimality.
So some $c_\nu$ is a nonzero polynomial in $Y_I$ over $\M(S)$, hence a nonzero germ at $p_0$.
It remains a nonzero germ at $z_1$ by the identity theorem along $\kappa$.
Its value is meromorphic on $W$, since the coefficients in $\M(S)$ are meromorphic on $W$ and the inactive outputs are holomorphic there.
So the active outputs $(Y_i)_{i\in A}$ at $z_1$ satisfy a nonzero polynomial over the field of germs of functions meromorphic on $W$.

\emph{The contradiction.}
Two distinct active outputs $Y_i,Y_j$ in one rational class of $A$ are algebraically independent over $\C$ at $z_1$.
Indeed their classes in $S$ are classes of the same relation, so both are representatives of one rational class and are inequivalent.
A dependence of the continued germs over $\C$ at $z_1$ would continue back along $\kappa^{-1}$ to a dependence at $p_0$.
So the hypotheses of Theorem~\ref{thm:arcsurf} hold, and the active outputs are independent over $\M_Q$.
This contradicts the relation, since the field of germs meromorphic on $W$ is contained in $\M_Q$.
\end{proof}

\subsection{A weaker criterion}\label{su:sec:weak}

The exit condition asks for one surface that carries all the inputs.
In a descent on the number of inputs it is enough to have a surface for each sublist.

\begin{theorem}\label{thm:sublist}
Let $w_1,\dots,w_n$ be nonconstant germs at $p_0$ with nonspecial outputs.
Suppose that every nonempty sublist of the inputs can be continued jointly as meromorphic functions on some connected Riemann surface, with the germ at a common chart point, such that at least one input of the sublist takes a value of modulus greater than one.
The surface and the local parameter may depend on the sublist.
Then
\[
  \trdeg_{\C}\C(w_i,Y_i:1\le i\le n)\ \ge\ n+1 .
\]
\end{theorem}

\begin{proof}
We use induction on $n$.
Let $S_0$ be a surface for the full list.
Lemma~\ref{su:exit-arc} supplies a regular arc with a nonempty active set $A$ and a patch $Q$ at $z_1$. The remaining outputs extend holomorphically across the arc.
We have $\trdeg\C(w,Y)=|A|+\trdeg\C(w,Y_I)$.
Indeed suppose the active outputs satisfy a relation over $\C(w,Y_I)$.
After clearing denominators its coefficients are polynomials in the inputs and in $Y_I$, and one of them is a nonzero germ.
It remains nonzero at $z_1$ and is meromorphic on $W$.
So the active outputs satisfy a nonzero relation over meromorphic functions on $W$.
Two distinct active outputs in one rational class are independent over $\C$ by Lemma~\ref{su:pairhyp}, applied to the nonspecial tuple and continued back along the path.
This contradicts Theorem~\ref{thm:arcsurf}.
The reasoning is that of Section~\ref{su:sec:first}, with no minimality needed.

If $I$ is empty, $\trdeg\C(w,Y_I)=\trdeg\C(w)\ge1$ and so $D\ge n+1$.
Otherwise the sublist indexed by $I$ is nonspecial by Lemma~\ref{lem:cylinder} and satisfies the hypothesis, since its sublists are sublists of the full list.
By induction $\trdeg\C(w_I,Y_I)\ge|I|+1$.
Since $\C(w_I,Y_I)\subset\C(w,Y_I)$ we get $D\ge|A|+|I|+1=n+1$.
For $n=1$ the set $I$ is empty.
\end{proof}

The criterion allows a loss of rank that the exit condition on one surface would forbid.

\begin{example}\label{su:control}
Let $n\ge2$, and let $\varepsilon_2,\dots,\varepsilon_n$ be distinct small positive numbers.
Take the inputs $w_1=s$ and $w_j=\varepsilon_j\Psi(s)$ for $2\le j\le n$, as germs at a small nonzero $s_0$ with $\Psi(s_0)\ne0$.
They satisfy the hypothesis of Theorem~\ref{thm:sublist}.
Moreover the outputs are algebraically independent over $\C$, hence nonspecial, and
\[
  r=2,\qquad D=n+1 .
\]
\end{example}

\begin{proof}
Every sublist is continued on a connected surface.
A sublist containing no $w_j$ with $j\ge2$ is $\{w_1\}$, continued on $\C$.
Any other sublist is continued on the disk $S=\{|s|<R_f\}$, on which $\Psi$ is meromorphic.
There $\varepsilon_j\Psi(s)$ has a pole at $0$, so it exceeds modulus one.
So every sublist meets the exit hypothesis. In any joint continuation of the full list, the meromorphic function $w_2/\varepsilon_2$ continues $Y_1=\Psi(w_1)$. Lemma~\ref{lem:bound} gives $|w_1|<1$ on that surface.

Let $S$ be the disk $\{|s|<R_f\}$ and apply Theorem~\ref{thm:surface} to the inputs $w_j=\varepsilon_jv$, $2\le j\le n$, with $v=\Psi(s)$.
The exit condition holds at the pole.
They form one rational class.
Their outputs $\Psi(\varepsilon_jv)$ are pairwise independent over $\C$ by Lemma~\ref{su:scales}.
So $q=n-1$, and these outputs are independent over $\M(S)$.
The field $\M(S)$ contains $s$ and $Y_1=\Psi(s)$, which are independent since $\Psi$ is transcendental over $\C(s)$ by Lemma~\ref{lem:chartdt}.
So $Y_1,\dots,Y_n$ are algebraically independent over $\C$.
A tuple of independent functions lies in no proper algebraic set, so it is nonspecial.
The field $\C(s,Y_1,\dots,Y_n)$ has degree $n+1$.
It contains every $w_j$, since $w_j=\varepsilon_jY_1$.
So $D=n+1$, while $r=\trdeg\C(s,\Psi(s))=2$.
\end{proof}

Here $D=n+1<n+2=r+n$.
So the exit condition on a single surface cannot be replaced by the condition on sublists in Theorem~\ref{thm:surface}.

\section{Rigidity of the chart}\label{sec:rigidity}

The remaining open case of the one-parameter problem asks for a lower bound on the graph of inputs of transcendence degree at least two.
One may ask whether a weaker class of functions than the chart already shows the difficulty.
This section shows that it does not.
Suppose a germ $H$ has two properties.
First, it is algebraically dependent on its rotations by the primary roots of unity $e^{2\pi i/d^k}$.
Second, it obeys the pair bound for the rotated pair.
Then $H$ is the chart up to an iterate and a rational power of the argument.
So a class of such functions has the same graph counts as the genuine chart in every arity.
A counterexample to the lower bound in any such class would give one for the genuine chart with the same input degree.
Consequently no weaker class of functions can separate the open case from the chart.

\subsection{Primary rotations}

Let $f$ be nonexceptional of degree $d$ with chart $\Psi$ and direct coordinate $\Phi$.
Recall that $\Phi$ is the local inverse of $\Psi$ near infinity, so $\Phi(f(y))=\Phi(y)^d$.
Put $\xi_k=e^{2\pi i/d^k}$ and $h_k=2\pi i/d^k$.

For a preperiodic algebraic set $W\subset\C^n$ we use the map $F=(f,\dots,f)$.
The following facts are standard.
We record them with proofs.

\begin{lemma}\label{lem:rg:pre}
Let $F=(f,\dots,f):\C^n\to\C^n$.
\begin{enumerate}
\item[(a)] A proper Zariski closed set $O\subset\C^n$ with $F(O)\subset O$ is preperiodic.
\item[(b)] If $W$ is a proper preperiodic algebraic set, then $O=\bigcup_{j\ge0}F^j(W)$ is a proper closed set with $F(O)\subset O$.
\item[(c)] Let $M\ge0$ and let $y$ be a point of $\C^n$ or a tuple of germs.
A tuple of germs lies in an algebraic set if it satisfies every polynomial vanishing on the set.
Then $y$ lies in a proper preperiodic set if and only if $F^M(y)$ does.
\end{enumerate}
\end{lemma}

\begin{proof}
The map $F$ is finite and surjective.
So images of closed sets are closed, and images and preimages of closed sets preserve dimension.
For (a), the closed sets $F^j(O)$ decrease.
By Noetherianity $F^a(O)=F^{a+1}(O)$ for some $a$.
For (b), the equality $F^a(W)=F^b(W)$ with $a<b$ gives $F^j(W)=F^{j+b-a}(W)$ for $j\ge a$.
So $O$ is the finite union of the sets $F^j(W)$ with $j<b$.
Each has dimension $\dim W<n$, so $O$ is proper.
Clearly $F(O)\subset O$.
For (c), suppose $y\in W$ with $W$ proper preperiodic.
Then $F^M(y)\in F^M(W)$, which is proper and closed.
It is preperiodic, since $F^a(F^M(W))=F^M(F^a(W))=F^M(F^b(W))=F^b(F^M(W))$.
Conversely let $F^M(y)\in W'$ with $W'$ proper preperiodic.
Let $O'$ be the set of (b) for $W'$ and put $W=(F^M)^{-1}(O')$.
It is proper because $F^M$ is finite and surjective.
It contains $y$.
Also $F^M(F(x))=F(F^M(x))\in F(O')\subset O'$ for $x\in W$, so $F(W)\subset W$.
By (a) the set $W$ is preperiodic.
\end{proof}

\begin{definition}\label{def:rg:test}
Let $\Omega\subset\C^\times$ be a connected open set.
A \emph{test germ} on $\Omega$ is a nonconstant meromorphic function $H$ on $\Omega$ with values in the escaping basin of $f$ together with infinity.
It must satisfy the following two conditions.
For every closed disk $E\subset\Omega$ on which $H$ has no pole there is $k_0$ such that for all $k\ge k_0$ and all points of $E$ the following hold.
\begin{enumerate}
\item[(T1)] The germs $H(w)$ and $H(\xi_kw)$ are algebraically dependent over $\C$.
\item[(T2)] If the pair of outputs $\big(H(w),H(\xi_kw)\big)$ is nonspecial, then
\[
  \trdeg_{\C}\C\big(w,\ \xi_kw,\ H(w),\ H(\xi_kw)\big)\ \ge\ 3 .
\]
\end{enumerate}
\end{definition}

Condition (T1) says that the rotations by the primary roots of unity are algebraic.
Condition (T2) is the pair bound.
The genuine chart $\Psi$ satisfies both, as Corollary~\ref{cor:noweaker} shows.
We shall see that it is the model for every test germ.

\begin{theorem}\label{thm:rigid}
Let $H$ be a test germ on $\Omega$.
\begin{enumerate}
\item[(a)] \emph{Rigidity.}
Let $E\subset\Omega$ be a closed disk without poles and let $z=\log w$ be a branch on $E$.
There is $N_0$ such that for every $N\ge N_0$ there are $c\in\C^\times$ and $q\in\Q\smallsetminus\{0\}$ with
\[
  f^N\big(H(w)\big)=\Psi\big(c\,w^q\big)\qquad\text{on }E,
\]
where $w^q=e^{qz}$.
Moreover $\Psi(v)$ and $\Psi(\varepsilon v)$ are algebraically dependent over $\C$, where $\varepsilon$ is a primitive root of unity of order the reduced denominator of $q$.
\item[(b)] \emph{Converse.}
Suppose $H$ is a nonconstant meromorphic germ and the displayed representation holds on a disk for one $N$.
Suppose that $\Psi(v)$ and $\Psi(\varepsilon v)$ are algebraically dependent over $\C$.
Then (T1) and (T2) hold locally for every sufficiently large $k$.
The condition on $\varepsilon$ is automatic if $q$ is an integer.
\item[(c)] \emph{Poles.}
If $H$ is a test germ on a punctured disk $0<|w|<\rho$ and has a pole of order $m\ge1$ at $0$, then $H(w)=\Psi(bw^m)$ near zero for some $b\in\C^\times$.
In particular, if the pole is simple and has the same leading coefficient as $\Psi$, then $H=\Psi$.
\item[(d)] \emph{Transfer.}
Let $H_1,\dots,H_n$ be test germs and let $u_1,\dots,u_n$ be nonconstant holomorphic germs at a point $t_0$ with $u_j(t_0)$ in the pole-free part of the domain of $H_j$.
Then there are $N$, constants $c_j\in\C^\times$ and rationals $q_j\ne0$, defined near $u_j(t_0)$, such that with $v_j=c_ju_j^{q_j}$ the tuples $(u_j,H_j(u_j))$ and $(v_j,\Psi(v_j))$ satisfy
\[
  \trdeg_{\C}\C(u_j,H_j(u_j))=\trdeg_{\C}\C(v_j,\Psi(v_j)),\qquad
  \trdeg_{\C}\C(u_j)=\trdeg_{\C}\C(v_j).
\]
The output tuple $(H_j(u_j))$ is nonspecial if and only if $(\Psi(v_j))$ is nonspecial.
\end{enumerate}
\end{theorem}

\subsection{Proof of the rigidity}

The proof of (a) has three steps.
First we put the two outputs of a rotated pair into a proper preperiodic set.
This produces one polynomial that vanishes on all forward images.
Second we compare the sizes of the forward images and find that the rotation has constant phase.
Third we show that the phase is torsion and that the chart argument is an exponential.

\begin{proof}[Proof of Theorem~\ref{thm:rigid}(a)]
Fix $E$ and a branch $z=\log w$. Work on a slightly larger disk contained in the pole-free domain, so the rotations of $E$ by all sufficiently small angles lie in that disk.
The escape rate $G$ is continuous and positive on the escaping basin, so $G(H)\ge\delta>0$ on the compact set $E$.
Hence $f^N(H)\to\infty$ uniformly on $E$.
Choose $N_0$ such that for $N\ge N_0$ the function
\[
  X(z)=\Phi\big(f^N(H(e^z))\big)
\]
is holomorphic and nonzero with $|X|<1$ on a neighborhood of $E$, in the disk where $\Psi$ is defined and $f^\ell\circ\Psi=\Psi\big((\cdot)^{d^\ell}\big)$.
Then $f^N(H(e^z))=\Psi(X(z))$.
The function $X$ is nonconstant because $\Phi$ is injective and $H$ is nonconstant.

\emph{Step 1.}
Let $k$ be large.
The output pair $\big(H(w),H(\xi_kw)\big)$ has a graph of degree at most two.
Indeed $\xi_kw$ is a constant multiple of $w$, and $H(\xi_kw)$ is algebraic over $\C(H(w))$ by (T1).
By (T2) the pair is special.
So it lies in a proper preperiodic algebraic subset of $\C^2$.
By Lemma~\ref{lem:rg:pre}(b) the pair lies in a proper closed set $O\subset\C^2$ with $F(O)\subset O$.
A nonzero polynomial $P=\sum p_{ij}x^iy^j$ vanishes on $O$.
So $P$ vanishes on all forward images of the pair.
The polynomial may depend on $k$.
No classification of invariant curves and no bound on its degree is needed.
Put $A=X(z)$ and $B=X(z+h_k)$ on a smaller disk.
Then $f^N(H(w))=\Psi(A)$ and $f^N(H(\xi_kw))=\Psi(B)$.
Applying $f^\ell$ for $\ell\ge0$ gives
\begin{equation}\label{eq:rg:P}
  P\big(\Psi(A^{d^\ell}),\Psi(B^{d^\ell})\big)=0\qquad(\ell\ge0).
\end{equation}

\emph{Step 2.}
Put $a=-\log|A|$ and $b=-\log|B|$.
Both are positive.
Since $\Psi(v)=L/v+O(1)$ with $L\ne0$, we have $|\Psi(A^{d^\ell})|\sim|L|e^{d^\ell a}$.
So the term $x^iy^j$ has size comparable to $\exp\big(d^\ell(ia+jb)\big)$.
If a single monomial with $p_{ij}\ne0$ maximized $ia+jb$, it would dominate the others exponentially as $\ell\to\infty$.
Then \eqref{eq:rg:P} would fail.
So at each $z$ two distinct monomials maximize $ia+jb$.
This forces $(i-i')a=(j'-j)b$ with $i\ne i'$, $j\ne j'$.
Hence $b/a$ lies in a finite set of positive rationals determined by $\deg P$.
It is continuous, so $b/a$ is a constant $r_k$.

Next we compare $k$ with $k+1$.
Choose $k$ large and shrink the disk so that all points $z+jh_{k+1}$ with $0\le j\le d$ lie in the disk where (T1) and (T2) hold at level $k+1$.
Apply the constancy of the ratio at level $k+1$ at the centers $z+jh_{k+1}$.
Put $a_j(z)=-\log|X(z+jh_{k+1})|$.
Then $a_{j+1}=r_{k+1}a_j$ for $0\le j<d$.
So $a_d=r_{k+1}^da_0$.
But $dh_{k+1}=h_k$ gives $a_d(z)=-\log|X(z+h_k)|=b$, so $a_d=r_ka_0$.
Hence $r_k=r_{k+1}^d$.
Iterating, $r_k=r_{k+m}^{d^m}$ for every $m$.
Each prime valuation of the rational number $r_k$ is then divisible by $d^m$ for every $m$.
So the valuations are zero and $r_k=1$.

\emph{Step 3.}
Since $r_k=1$ we have $|B|=|A|$.
The function $B/A$ is holomorphic and has constant modulus one.
So it is a constant $\lambda_k$.
We claim that $\lambda_k$ is a root of unity.
Let $s=\deg P$.
For $\ell$ large, $\Psi(A^{d^\ell})=LA^{-d^\ell}(1+o(1))$ and $\Psi(B^{d^\ell})=L\lambda_k^{-d^\ell}A^{-d^\ell}(1+o(1))$.
Multiply \eqref{eq:rg:P} by $A^{sd^\ell}/L^s$.
The terms with $i+j<s$ tend to zero, since $|A|<1$.
So
\[
  Q\big(\mu_\ell\big)\to0,\qquad Q(t)=\sum_{i+j=s}p_{ij}t^j,\quad \mu_\ell=\lambda_k^{-d^\ell}.
\]
The polynomial $Q$ is the top homogeneous part of $P$ in dehomogenized form.
It is nonzero.
The points $\mu_\ell$ lie on the unit circle and $\mu_{\ell+1}=\mu_\ell^d$.
Every limit point of $(\mu_\ell)$ is a root of $Q$.
So the limit set $\Lambda$ is finite.
The power map $\mu\mapsto\mu^d$ sends $\Lambda$ into itself.
It is onto $\Lambda$ by taking a convergent subsequence of the predecessors of any subsequence landing in $\Lambda$. So it permutes $\Lambda$.
In particular every point of $\Lambda$ is a root of unity.
Write $\mu_\ell=\pi_\ell e^{i\theta_\ell}$ with $\pi_\ell\in\Lambda$ nearest to $\mu_\ell$.
For large $\ell$ the angle $|\theta_\ell|$ is smaller than the minimal angular separation of $\Lambda$ divided by $2d$.
For large $\ell$ the nearest limit point of $\mu_{\ell+1}=\mu_\ell^d$ is $\pi_\ell^d$ as long as $d|\theta_\ell|$ stays small.
Then $\theta_{\ell+1}=d\theta_\ell$.
Since $\theta_\ell\to0$, this forces $\theta_\ell=0$ for all large $\ell$.
So $\lambda_k^{d^\ell}$ is a root of unity for large $\ell$.
Hence $\lambda_k$ is a root of unity.

Now $g=X'/X$ is holomorphic.
From $X(z+h_k)=\lambda_kX(z)$ we get $g(z+h_k)=g(z)$ for all large $k$.
Since $h_k\to0$, the difference quotient gives $g'(z)=\lim_k\big(g(z+h_k)-g(z)\big)/h_k=0$.
So $g$ is a constant $q$, and $X=ce^{qz}$ with $c\in\C^\times$.
Since $X$ is nonconstant, $q\ne0$.
Also $\lambda_k=e^{qh_k}=e^{2\pi iq/d^k}$ is a root of unity.
So $q\in\Q$.
Therefore $f^N(H(w))=\Psi(cw^q)$ on $E$.

Finally let $q=\alpha/\beta$ in lowest terms with $\beta>0$.
The order of $\lambda_k=e^{2\pi i\alpha/(\beta d^k)}$ is $\beta d^k/\gcd(\alpha,d^k)$.
It is a multiple of $\beta$.
By applying $f^N$ to (T1), $\Psi(X)$ and $\Psi(\lambda_kX)$ are algebraically dependent.
Indeed $\C\big(f^N(H),f^N(H(\xi_kw))\big)\subset\C\big(H,H(\xi_kw)\big)$ has degree at most one.
Substitution by the nonconstant function $X$ is injective on germs, so $\Psi(v)$ and $\Psi(\lambda_kv)$ are dependent as germs in $v$.
The relation holds on the whole punctured disk where both functions are defined, by the identity theorem.
Applying the relation after the substitution $v\mapsto\lambda_k^jv$ shows that $\Psi(\lambda_k^jv)$ is algebraic over $\C(\Psi(v))$ for every $j\ge0$, since all functions involved are nonconstant.
Take $j=\operatorname{ord}(\lambda_k)/\beta$.
Then $\lambda_k^j$ is a primitive $\beta$-th root of unity.
So $\Psi(v)$ and $\Psi(\varepsilon v)$ are dependent, for this and then, by taking powers, for every primitive $\beta$-th root $\varepsilon$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}(b)]
Let $f^N(H(w))=\Psi(v)$ with $v=cw^q$.
Then $f^N(H(\xi_kw))=\Psi(\lambda_kv)$ with $\lambda_k=e^{2\pi iq/d^k}$.
Note $\lambda_k^{d^k}=e^{2\pi iq}$ is a primitive $\beta$-th root of unity $\zeta$.
Apply $f^k$.
We get
\[
  \big(f^{N+k}(H(w)),\ f^{N+k}(H(\xi_kw))\big)=\big(\Psi(u),\ \Psi(\zeta u)\big),\qquad u=v^{d^k}.
\]
By hypothesis and by transitivity of dependence along powers of a rotation, $\Psi(u)$ and $\Psi(\zeta u)$ are dependent, since $\zeta$ is a power of $\varepsilon$.
Substitution by the nonconstant function $u$ preserves polynomial identities of germs.
Now $H$ is algebraic over $\C\big(f^{M}(H)\big)$ for $M=N+k$, because $H$ is a root of $f^M(Y)-f^M(H)$.
Likewise for $H(\xi_kw)$.
So $\trdeg\C\big(H(w),H(\xi_kw)\big)\le1$, which is (T1).
For (T2) we show that the pair is special.
Let $C_\zeta$ be the Zariski closure of $\{(\Psi(u),\Psi(\zeta u)):0<|u|<R\}$.
It is an irreducible curve.
The relation of dependence holds on the whole punctured disk by the identity theorem.
So any nonempty open set of $u$ gives the same curve.
We have $F(C_\zeta)\subset C_{\zeta^d}$.
The phases $\zeta^{d^j}$ lie in the finite group of $\beta$-th roots of unity.
So the union $O'$ of the curves $C_{\zeta^{d^j}}$ for $j\ge0$ is a finite union of curves with $F(O')\subset O'$.
It is a proper closed set in $\C^2$.
By Lemma~\ref{lem:rg:pre}(c) the pair $\big(H(w),H(\xi_kw)\big)$ lies in a proper preperiodic set.
So it is special, and (T2) holds vacuously.
If $q$ is an integer, then $\beta=1$ and $\varepsilon=1$.
The dependence of $\Psi(v)$ and $\Psi(v)$ is trivial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}(c)]
Suppose $H$ has a pole of order $m$ at $0$ and is meromorphic on a punctured neighborhood.
Then $H$ takes large values near zero, and $\Phi\circ H$ is holomorphic near $0$ with a zero of order $m$.
For every $N$ we have $X=\Phi(f^N(H))=(\Phi\circ H)^{d^N}$.
So $X$ is single valued and holomorphic near $0$, with a zero of order $md^N$.
By part (a), $X=cw^q$ on logarithm disks.
Since $X$ is single valued, $q$ is an integer.
Comparing orders of zero gives $q=md^N$.
Then $\big((\Phi\circ H)(w)/w^m\big)^{d^N}=c$ is constant on a punctured neighborhood.
So $(\Phi\circ H)(w)/w^m$ is a constant $b$ by continuity.
Hence $H(w)=\Psi(bw^m)$.
If $m=1$ and $H$ has the same leading coefficient as $\Psi$, then $b=1$ by comparing the leading terms of $H(w)=\Psi(bw)$ at zero.
\end{proof}

\subsection{Transfer to every arity}

\begin{proof}[Proof of Theorem~\ref{thm:rigid}(d)]
By (a) there is $N_0$ such that for every $N\ge N_0$ each $H_j$ satisfies $f^N(H_j(w))=\Psi(c_jw^{q_j})$ on a disk about $u_j(t_0)$.
Choose one common $N$.
Put $v_j=c_ju_j^{q_j}$ with a local branch.
Then $\Psi(v_j)=f^N(H_j(u_j))$.
The field $\C(u_j,H_j(u_j))$ and the field $\C(v_j,\Psi(v_j))$ are mutually algebraic.
Indeed $H_j(u_j)$ is a root of $f^N(Y)=\Psi(v_j)$, and $\Psi(v_j)$ is a polynomial in $H_j(u_j)$.
Moreover $v_j^{\beta_j}=c_j^{\beta_j}u_j^{\alpha_j}$ for $q_j=\alpha_j/\beta_j$, so $v_j$ and $u_j$ are mutually algebraic since $\alpha_j\ne0$.
So the two fields have a common finite extension, namely their compositum.
The same argument gives the equality of the degrees of the input fields.
For specialness let $F=(f,\dots,f)$ on $\C^n$.
Then $(\Psi(v_j))_j=F^N\big((H_j(u_j))_j\big)$.
By Lemma~\ref{lem:rg:pre}(c) the first tuple lies in a proper preperiodic set if and only if the second one does.
\end{proof}

We write (I$_{\mathcal H}$) for the \emph{order-zero inequality} for a class $\mathcal H$ of test germs for $f$.
It says the following.
For every $n\ge1$, all $H_1,\dots,H_n\in\mathcal H$ and all nonconstant holomorphic germs $u_j$ with values in the pole-free domains of the $H_j$, if the outputs $H_j(u_j)$ are nonspecial then
\[
  \trdeg_{\C}\C\big(u_j,H_j(u_j):1\le j\le n\big)\ \ge\ n+1 .
\]
For the class $\{\Psi\}$ this is the one-parameter inequality for the genuine chart.

\begin{corollary}\label{cor:noweaker}
Let $\mathcal H$ be any class of test germs for $f$ that contains the genuine chart $\Psi$.
Then (I$_{\mathcal H}$) is equivalent to the order-zero inequality for $\Psi$ alone.
Moreover every deficit in $\mathcal H$, that is every nonspecial tuple with graph degree at most $n$, transfers to a deficit of the genuine chart with the same arity and the same input degree.
Consequently no class of functions that is algebraic under the primary rotations and satisfies the pair bound can separate the open case from the genuine chart.
\end{corollary}

\begin{proof}
The chart $\Psi$ is a test germ.
Indeed $f^N(\Psi(w))=\Psi(w^{d^N})$ is the representation with $c=1$ and the integral exponent $d^N$.
So Theorem~\ref{thm:rigid}(b) gives (T1) and (T2) for $\Psi$.
Hence (I$_{\mathcal H}$) implies the inequality for $\Psi$ alone.
Conversely let $(H_j,u_j)$ be a tuple from $\mathcal H$ with nonspecial outputs.
Move the base point so that each $u_j(t_0)$ lies in a disk of (a).
This does not change any transcendence degree, since all germs are continued together along a path and the identity theorem preserves every polynomial relation.
By Theorem~\ref{thm:rigid}(d) the transported tuple $(v_j,\Psi(v_j))$ is a tuple of genuine charts with the same arity and the same input degree.
It has nonspecial outputs and the same graph degree.
So its graph degree is at least $n+1$ by the inequality for $\Psi$, and so is that of the original tuple.
The last two sentences follow from the same transfer.
\end{proof}

\begin{remark}\label{rem:rg:norm}
The class of test germs is larger than the set of genuine charts.
For instance $H(w)=\Psi(2w)$ is a test germ, since it has the representation $f^N(H(w))=\Psi(2^{d^N}w^{d^N})$.
It need not satisfy the normalized functional equation of $\Psi$.
Yet every graph count is the same.
The polynomial dynamics enters only through the definition of specialness and through the one-variable input that $\Psi$ is differentially transcendental.
\end{remark}

\section{Arbitrary germs and trapped tuples}\label{sec:trapped}

An input that leaves the unit disk on some continuation meets the natural boundary of the chart, and this gives information about the outputs. Most of the results above use that information. A tuple of inputs is different if every continuation stays strictly inside the unit disk. We call such a tuple trapped. A trapped tuple never reaches the circle, and no boundary argument can start from it.

This section shows that trapped tuples are not a special case. Every nonspecial tuple is equivalent to a trapped one by a construction that changes the transcendence degree of the graph and the arity by the same amount. The construction feeds the outputs back as new inputs. We prove the equivalence and then give bounded examples. They show that the count $n+r$ of Theorem~\ref{thm:surface} fails for trapped inputs.

\begin{definition}
Let $w_1,\dots,w_n$ be nonconstant holomorphic germs with values in the punctured chart disk. The tuple is \emph{trapped} if on every connected joint meromorphic continuation of the inputs, allowing local reparametrization, all the inputs are holomorphic of modulus strictly less than one.
\end{definition}

\subsection{A bound on continuations}
We use the constant $L$ from \eqref{tp:L}.

\begin{lemma}\label{lem:bound}
Let $S$ be a connected Riemann surface. Let $s$ and $b$ be meromorphic on $S$ with $s$ nonconstant. Suppose $b=\Psi(s)$ on a nonempty open set where $s$ takes values in the punctured chart disk. Then $s$ and $sb$ are holomorphic on $S$ after removal of apparent singularities, and
\begin{equation}\label{tp:bound}
  |s|<1,\qquad |sb|\le L
\end{equation}
on $S$.
\end{lemma}

\begin{proof}
Remove the zeros and poles of $s$ and the poles of $b$. The set removed is discrete, so the remaining surface $S'$ stays connected. On $S'$ both $s$ and $b$ are holomorphic and $s$ does not vanish.

Suppose first that $J_f$ is connected. Then $\Psi$ extends to a holomorphic function on $0<|w|<1$, and $G(\Psi(w))=-\log|w|$ there, since both sides are harmonic and agree near zero. Let $S_0$ be the component of $\{|s|<1\}\subset S'$ that contains the initial open set. On $S_0$ the functions $b$ and $\Psi(s)$ are holomorphic and agree on an open set. So $b=\Psi(s)$ on $S_0$.

We claim $S_0=S'$. Otherwise $S_0$ has a boundary point $p$ in $S'$. Then $|s(p)|=1$, since a point with $|s|<1$ in the closure of $S_0$ would belong to $S_0$. Near $p$ write $s=s(p)+\zeta^k$ in a local coordinate $\zeta$ with $k\ge1$. The preimage of a small disk about $s(p)$ is a union of $k$ sectors. One of them meets $S_0$ and the part of it in $\{|s|<1\}$ lies in $S_0$. Its closure contains regular points $q$ of $s$ on the circle $|s|=1$. At such a point $s$ is a local coordinate. The function $b\circ s^{-1}$ is holomorphic near $s(q)$ and equals $\Psi$ on the side inside the disk. So $\Psi$ extends across the unit circle. This contradicts Proposition~\ref{prop:natbdry}. Hence $S_0=S'$, and $b=\Psi(s)$ and $|s|<1$ on $S'$. By the identity $G(\Psi(w))=-\log|w|$ we get $G(b)=-\log|s|$ on $S'$.

Suppose now that $J_f$ is disconnected. Near the initial point $G(b)=G(\Psi(s))=-\log|s|>0$. Lemma~\ref{lem:contobs} applies on $S'$ with $a=s$. The function $b$ is nonconstant, because $\Psi$ is nonconstant and $s$ is. The lemma gives $G(b)=-\log|s|>0$ on $S'$. In particular $|s|<1$.

In both cases $|s|=e^{-G(b)}$ on $S'$. So
\[
  |sb|=|b|\,e^{-G(b)}\le L .
\]
The functions $s$ and $sb$ are bounded on $S'$. By Riemann's theorem they extend holomorphically across every removed point. At a former pole of $s$ this is impossible unless there was none. So $s$ had no poles, and the extended $s$ satisfies $|s|\le1$. The function $s$ is nonconstant, so the open mapping theorem gives $|s|<1$ on $S$.
\end{proof}

\subsection{Adjoining the outputs as inputs}
Let $w_1,\dots,w_n$ be nonconstant holomorphic germs with values in the punctured chart disk $0<|w|<R$. Put $Y_i=\Psi(w_i)$ and $K=\C(w_i,Y_i:1\le i\le n)$. Let $D=\trdeg_\C K$. Put $u_i=w_iY_i$. This germ is nonconstant. Otherwise $\Psi(w_i)=c/w_i$ for a constant $c$ and $\Psi$ would be rational, contrary to Lemma~\ref{lem:chartdt}.

We use positive real scales $c_i$ with $c_iL<R/2$. Put
\[
  v_i=c_iu_i=c_iw_iY_i,\qquad Z_i=\Psi(v_i).
\]
On any continuation as in Lemma~\ref{lem:bound}, $|u_i|\le L$, so $|v_i|<R/2$. In particular $v_i$ lies in the chart disk, and $Z_i$ is defined there.

The scales must be chosen so that the new outputs add exactly $n$ to the transcendence degree. The next lemma gives the freedom needed.

\begin{lemma}\label{tp:scales}
Let $u$ be a nonconstant holomorphic germ. Let $c_1,\dots,c_m$ be distinct positive real numbers with $c_j|u|<R$ near the base point. Then $\Psi(c_1u),\dots,\Psi(c_mu)$ are algebraically independent over $\C(u)$.
\end{lemma}

\begin{proof}
\emph{Two scales.} Let $c\ne c'$ be two of the scales. We show that $(\Psi(cu),\Psi(c'u))$ is nonspecial. Suppose it lies in a proper preperiodic algebraic set $W\subset\C^2$. Then $W$, $F(W),F^2(W),\dots$ run through finitely many proper closed sets, where $F=(f,f)$. A nonzero polynomial $P$ vanishes on their union, and
\begin{equation}\label{tp:P}
  P\big(f^k(\Psi(cu)),f^k(\Psi(c'u))\big)=0\qquad(k\ge0).
\end{equation}
By the functional equation $f^k(\Psi(cu))=\Psi((cu)^{d^k})$. Near zero $\Psi(x)=\kappa x^{-1}(1+o(1))$ with $\kappa\ne0$. Fix a point where $u\ne0$ and put $a=-\log(c|u|)$ and $a'=-\log(c'|u|)$. These are positive. A monomial $y_1^iy_2^j$ then has modulus $|\kappa|^{i+j}\exp(d^k(ia+ja'))(1+o(1))$ as $k\to\infty$. If one monomial of $P$ maximizes $ia+ja'$ over the support of $P$ uniquely, it dominates the others exponentially in $d^k$. Then \eqref{tp:P} fails for large $k$. So at every such point two distinct monomials $(i,j)\ne(i',j')$ of $P$ tie.

A tie means $(\Delta i)a+(\Delta j)a'=0$ with $\Delta i=i-i'$ and $\Delta j=j-j'$. Equivalently
\[
  (\Delta i+\Delta j)(-\log|u|)=\Delta i\log c+\Delta j\log c'.
\]
If $\Delta i+\Delta j\ne0$, this fixes $|u|$ to a constant. The set where it holds is closed and has empty interior, since $u$ is nonconstant. If $\Delta i+\Delta j=0$, the equation reads $\Delta i\log(c'/c)=0$, so $\Delta i=0=\Delta j$. This contradicts distinctness. There are finitely many pairs of monomials. Their tie sets do not cover any open set. We choose a point outside all of them and reach a contradiction. So the pair is nonspecial.

\emph{Independence of the pair over the constants.} The inputs $cu$ and $c'u$ have transcendence degree one. Theorem~\ref{thm:pair} gives $\trdeg_\C\C(u,\Psi(cu),\Psi(c'u))\ge3$. Hence $\Psi(cu)$ and $\Psi(c'u)$ are algebraically independent over $\C$.

\emph{The whole list.} The inputs $c_ju$ form one rational class. Locally $u=e^\zeta$ and $c_ju=c_je^{\zeta}$. There are no outside pairs, so the field $K$ of Theorem~\ref{thm:rankid} is $\C(e^\zeta)=\C(u)$. Each pair of outputs is independent over $\C$ by the previous step. So Theorem~\ref{thm:rankid}(b) applies to every subset of the list. Each $\Psi(c_ju)$ is transcendental over $\C(u)$, since substitution of the nonconstant germ $c_ju$ is injective on one-variable germs and $\Psi$ is transcendental over $\C(x)$ by Lemma~\ref{lem:chartdt}. So by the rank identity all $m$ outputs are independent over $\C(u)$.
\end{proof}

\begin{theorem}\label{thm:trapped}
Let $(Y_1,\dots,Y_n)$ be a nonspecial tuple of outputs of the inputs $w_1,\dots,w_n$. There are arbitrarily small positive scales $c_1,\dots,c_n$ such that, with $v_i=c_iw_iY_i$ and $Z_i=\Psi(v_i)$, the following hold.
\begin{enumerate}
\item[(a)] The new input field $\C(w_1,\dots,w_n,v_1,\dots,v_n)$ equals $K=\C(w_i,Y_i)$.
\item[(b)] The enlarged graph has transcendence degree $D+n$.
\item[(c)] The new outputs $(Y_1,\dots,Y_n,Z_1,\dots,Z_n)$ are nonspecial.
\item[(d)] The enlarged tuple $(w_1,\dots,w_n,v_1,\dots,v_n)$ is trapped. It stays trapped when the continuation starts from a \emph{replacement germ}, that is, a holomorphic germ into the Zariski closure of the enlarged graph on which all inputs are nonconstant and the $i$th original output coordinate $y_i$ equals $\Psi(w_i)$ on a regular chart neighborhood.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{The scales.} We choose $c_1,\dots,c_n$ one at a time. Suppose $c_1,\dots,c_{i-1}$ are chosen and put $K_{i-1}=K(Z_1,\dots,Z_{i-1})$. The field $K_{i-1}$ has finite absolute transcendence degree, namely $a=D+i-1$ at most. By Lemma~\ref{tp:scales} the family $\Psi(cu_i)$, taken over distinct positive $c$ with $cL<R/2$, is algebraically independent over $\C$. At most $a$ of its members can be algebraic over $K_{i-1}$. Among any $a+1$ distinct values of $c$ in $(0,\eps)$ there is one for which $\Psi(cu_i)$ is transcendental over $K_{i-1}$. Take it as $c_i$. We may take $\eps$ as small as we like.

\emph{(a).} Each $v_i$ lies in $K$. Conversely $Y_i=v_i/(c_iw_i)$. So $\C(w_i,v_i)=K$.

\emph{(b).} By construction $Z_i$ is transcendental over $K(Z_1,\dots,Z_{i-1})$ for each $i$. The graph field is $K(Z_1,\dots,Z_n)$, since $v_i\in K$. So its transcendence degree is $D+n$.

\emph{(c).} Let $X$ be the Zariski closure of $(Y_1,\dots,Y_n)$ in $\C^n$. By (b) the $Z_i$ are independent over $K$. So the closure of $(Y,Z)$ is $X\times\C^n$. Put $F=(f,\dots,f)$ on $\C^n$ and on $\C^{2n}$. Let $O$ be the Zariski closure of $\bigcup_{k\ge0}F^k(X)$. We claim $O=\C^n$. The map $F$ is finite, so it maps closed sets to closed sets. Since $F(O)\subset O$, the closed sets $F^k(O)$ decrease. By the Noetherian property they stabilize, $F^a(O)=F^{a+1}(O)$ for some $a$. So $O$ is preperiodic and contains $X$. If $O$ were proper, $X$ would be special. This proves the claim.

Suppose $X\times\C^n$ lies in a proper preperiodic set $W\subset\C^{2n}$. The sets $F^k(W)$ take finitely many values, each of dimension at most $\dim W<2n$. Let $V$ be their union. It is a proper closed set. Since $f$ is surjective, $F^k(X\times\C^n)=F^k(X)\times\C^n\subset F^k(W)\subset V$. So $V$ contains $\bigcup_kF^k(X)\times\C^n$. This set is Zariski dense in $\C^{2n}$ because $O=\C^n$. So $V=\C^{2n}$, a contradiction.

\emph{(d).} Let $S$ be a connected Riemann surface carrying a joint meromorphic continuation of $(w_i,v_i)_{i\le n}$. Fix $i$. Put $b_i=v_i/(c_iw_i)$. This is meromorphic on $S$ and equals $\Psi(w_i)$ near the initial point. Since $w_i$ is nonconstant, Lemma~\ref{lem:bound} applies to $(w_i,b_i)$. It gives $|w_i|<1$ and $|w_ib_i|=|v_i|/c_i\le L$. So $w_i$ and $v_i$ are holomorphic on $S$, with $|w_i|<1$ and $|v_i|\le c_iL<R/2<1$.

For a replacement germ the argument is the same. The polynomial identity $v_i=c_iw_iy_i$ holds on the Zariski closure of the enlarged graph. On the germ $b_i=v_i/(c_iw_i)$ equals the chart germ at $w_i$ by assumption, with $w_i$ nonconstant. The continuation argument above applies verbatim. The proof of (d) does not use any continuation of the $Z_i$.
\end{proof}

\begin{corollary}\label{tp:equiv}
The following statements are equivalent.
\begin{enumerate}
\item[(A)] Every nonspecial tuple, of every arity $n$, has $D\ge n+1$.
\item[(T)] Every trapped nonspecial tuple, of every arity $n$, has $D\ge n+1$.
\item[(T$_2$)] Every trapped nonspecial tuple of even arity $2n$ whose inputs have transcendence degree $n$ has $D\ge2n+1$.
\end{enumerate}
\end{corollary}

\begin{proof}
(A) implies (T) and (T) implies (T$_2$) trivially.

Suppose (T) holds and let $(Y_i)$ be nonspecial of arity $n$. Theorem~\ref{thm:trapped} gives a trapped nonspecial tuple of arity $2n$ and graph degree $D+n$. By (T), $D+n\ge2n+1$. So $D\ge n+1$. Hence (T) implies (A).

Suppose (A) fails and choose a counterexample of least arity $n$. A single pair has degree two, since $w$ is transcendental and $\Psi(w)$ is transcendental over $\C(w)$. So $n\ge2$. Every proper nonempty subtuple is nonspecial by Lemma~\ref{lem:cylinder}. By minimality a subtuple of size $m$ has degree at least $m+1$. Deleting one pair leaves degree at least $n$. So $D\ge n$, and $D\le n$ gives $D=n$. Apply Theorem~\ref{thm:trapped}. The enlarged tuple has arity $2n$ and is trapped and nonspecial. Its input field is $K$, of transcendence degree $D=n$. Its graph has degree $D+n=2n$. This violates (T$_2$). So (T$_2$) implies (A).
\end{proof}

The construction preserves the difference between graph degree and arity. For the original tuple it is $D-n$. For the enlarged tuple it is $(D+n)-2n=D-n$.

\subsection{Bounded examples}
Theorem~\ref{thm:surface} gives $D=r+n$ when each input exceeds modulus one somewhere on a common surface. The inputs of a trapped tuple never do. The next proposition shows that the count $r+n$ is false for them, even in the most favorable case.

\begin{proposition}\label{prop:boundedex}
Let $n\ge2$. Take a germ $s$ at a small point and put $u=s\Psi(s)$, $c_j=R/(4jL)$ and
\[
  w_1=s,\qquad w_j=c_ju\quad(2\le j\le n).
\]
Then the outputs are Zariski dense. The inputs have transcendence degree $r=2$ and the graph has transcendence degree $D=n+1$, not $n+r=n+2$. The tuple is trapped, and it stays trapped when the continuation starts from any replacement germ on the Zariski closure of the graph, in the sense of Theorem~\ref{thm:trapped}(d).
\end{proposition}

\begin{proof}
Put $Y_1=\Psi(s)$ and $Z_j=\Psi(c_ju)$ for $2\le j\le n$. The inputs generate $\C(s,u)=\C(s,\Psi(s))$, which has transcendence degree two. The graph field is $\C(s,u,Z_2,\dots,Z_n)$, because $Y_1=u/s$.

\emph{Trapped.} Let $s,u$ be continued jointly on a connected surface $S$. A continuation of the inputs gives meromorphic $s$ and $w_2=c_2u$, hence $u$. The function $b=u/s$ equals $\Psi(s)$ initially. Lemma~\ref{lem:bound} gives $|s|<1$ and $|u|=|sb|\le L$. So $|w_j|=c_j|u|\le R/(4j)<1$ for $j\ge2$. The same holds on a replacement germ, since the identity $w_2=c_2w_1y_1$ holds on the closure of the graph and $w_j=(c_j/c_2)w_2$.

\emph{The $Z_j$ are independent over $\C(u)$.} The scales $c_j$ are distinct. Near the base point $|c_ju|\le R/4$, because $|u|\le L$ by Lemma~\ref{lem:bound}. So Lemma~\ref{tp:scales} applies.

\emph{The germ $s$ is transcendental over $E=\C(u,Z_2,\dots,Z_n)$.} Use $u$ as a local parameter at a regular point. Each $Z_j=\Psi(c_ju)$ is a single-valued meromorphic function of $u$ on the disk $|u|<2L$. Indeed $2Lc_j=R/(2j)<R$ and $\Psi$ is meromorphic on $|x|<R$. So every element of $E$ is a meromorphic function of $u$ on this disk, including at $u=0$.

Suppose $s$ is algebraic over $E$. Let $Q(u,T)$ be its monic minimal polynomial. Its coefficients are meromorphic on $|u|<2L$. Its discriminant is not identically zero, and its constant term is not identically zero since $s\ne0$. Let $\Sigma$ be the discrete set in the disk consisting of the poles of the coefficients, the zeros of the discriminant and of the constant term, and $u=0$. Over $\{|u|<2L\}\setminus\Sigma$ the roots of $Q$ form a finite unramified covering. Let $S$ be the connected component of the cover that contains the germ $(u,s)$. It is a connected Riemann surface. It surjects onto the base, which is connected. So $S$ has points over $L<|u|<2L$. On $S$ the functions $u$ and $s$ are holomorphic, $s$ is nonvanishing and $b=u/s$ is meromorphic. Initially $b=\Psi(s)$. Lemma~\ref{lem:bound} gives $|u|=|sb|\le L$ on $S$. This contradicts the existence of points with $|u|>L$.

\emph{The degree and density.} The field $\C(u,Z_2,\dots,Z_n)$ has transcendence degree $n$, since $u$ is transcendental and the $Z_j$ are independent over $\C(u)$. Adjoining $s$ gives $n+1$. This is the degree of the graph field. Since $\C(s,u)$ has degree two, the $Z_j$ are independent over it.

The field $E(s)$ equals $E(Y_1)$, because $Y_1=u/s$. So $Y_1$ is transcendental over $E$. The $Z_j$ are independent over $\C(u)$, and $Y_1$ is transcendental over $\C(u,Z_2,\dots,Z_n)$. So $Y_1,Z_2,\dots,Z_n$ are algebraically independent over $\C(u)$, hence over $\C$. The outputs are Zariski dense in $\C^n$.
\end{proof}

So the bounded examples attain the lower bound $n+1$ of Saleh's Conjecture~1.12 with input degree two. The construction shows no more than this. In particular it gives no nonspecial tuple with $D\le n$. It shows that the formula $D=n+r$ of Theorem~\ref{thm:surface} fails when the hypothesis $\sup_S|w_i|>1$ is dropped, even if a replacement germ is allowed.

\begin{remark}
Two controls show what the construction does and does not change.
\begin{enumerate}
\item The power pair $(s,s^d)$ has outputs on the invariant curve $y_2=f(y_1)$. It is special and has degree two. The construction of Theorem~\ref{thm:trapped} applies to it, since parts (a), (b) and (d) do not use nonspeciality. The enlarged tuple has arity four and graph degree four. Its output closure is $\{y_2=f(y_1)\}\times\C^2$. This is again a proper preperiodic set, so the special cylinder persists.
\item Take inputs $c_je^{t}$ with $n$ distinct positive scales. They have $r=1$ and graph degree $n+1$, so the excess $D-n$ equals one. The enlarged tuple is trapped, nonspecial and has arity $2n$. By the preservation of graph degree minus arity its excess is again one.
\end{enumerate}
\end{remark}

\section{Bialgebraic input curves}\label{sec:bialg}

This section applies Theorem~\ref{thm:degone} to Saleh's classification of bialgebraic subvarieties.
Saleh conjectures that the Zariski closure in $\C^n$ of the finite image of a branch of an algebraic variety under the chart is $f$-special~\cite[Conjecture~1.10]{Saleh}.
He shows that his Conjecture~1.12 implies this~\cite[Theorem~1.14]{Saleh}.
Suppose that the branch lies on an algebraic curve.
Then every instance of Conjecture~1.12 used in his argument has an algebraic input of transcendence degree one.
Theorem~\ref{thm:degone} proves each of these instances for every Julia set.
This gives Conjecture~1.10 for the finite image of an algebraic input curve for every Julia set, and the projective formulation also covers poles of the outputs.
The last subsection applies Theorem~\ref{thm:bialg} to rational maps that have the basin of infinity of $f$ as a periodic Fatou component.

\subsection{Statement}
Put $D_f=\{w\in\C:|w|<R_f\}$ and extend the chart by $\Psi(0)=\infty$.
By Proposition~\ref{prop:domain} and Lemma~\ref{lem:first}, the map $\Psi\colon D_f\to\mathbb P^1$ is injective and holomorphic.
At $0$ it is a local biholomorphism, since $\Psi$ has a simple pole there.
Write $\Psi_n=(\Psi,\dots,\Psi)\colon D_f^n\to(\mathbb P^1)^n$, and write $\Psi_J$ for the coordinatewise map on the coordinates indexed by a set $J$.

Extend $f$ to $\mathbb P^1$ by $f(\infty)=\infty$.
For a set $I\subseteq\{1,\dots,n\}$ let $\pi_I\colon(\mathbb P^1)^n\to(\mathbb P^1)^I$ be the projection.
Let $F_I=(f)_{i\in I}$ be the coordinatewise map on $(\mathbb P^1)^I$.
It is finite and surjective, so it maps closed sets to closed sets.
It commutes with the projections.
Since $f^{-1}(\infty)=\{\infty\}$, we have $F_I^{-1}(\mathbb C^I)=\mathbb C^I$.

An irreducible closed subvariety $V\subseteq(\mathbb P^1)^n$ is \emph{$f$-special} if there is a set $I$ with the following two properties.
The projection $\pi_{I^c}(V)$ to the complementary coordinates is a point.
There are integers $0\le a<b$ with $F_I^a(\pi_I V)=F_I^b(\pi_I V)$.
The coordinates outside $I$ are fixed, and their values are arbitrary.
For a closed subvariety $V\subseteq\mathbb C^n$ the same definition, with $\mathbb C^I$ in place of $(\mathbb P^1)^I$ and Zariski closures of images, is Saleh's definition of an $f$-special subvariety.
Corollary~\ref{bi:affine} compares the two.

\begin{theorem}[Bialgebraic input curves]\label{thm:bialg}
Let $f$ be nonexceptional.
Let $A\subset\C^n$ be an irreducible algebraic curve and let $A'$ be a local irreducible branch of $A$ contained in $D_f^n$.
Let $W$ be the Zariski closure of $\Psi_n(A')$ in $(\mathbb P^1)^n$.
Let $I$ be the set of coordinates that are not constant on $A'$.
\begin{enumerate}
\item[(a)] The variety $W$ is irreducible and $f$-special.
More precisely, $\pi_{I^c}(W)$ is a point and $F_I^a(\pi_IW)=F_I^b(\pi_IW)$ for some $0\le a<b$.
\item[(b)] The set $\Psi_n(A')$ lies in an algebraic curve of $(\mathbb P^1)^n$ if and only if it lies in an irreducible $f$-special curve.
In that case the curve is unique and equals $W$.
\end{enumerate}
These statements hold for every Julia set of $f$.
\end{theorem}

Since $\Psi_n$ is a local biholomorphism, $\Psi_n(A')$ is an irreducible one-dimensional analytic set.
If it lies in an algebraic curve, it is an open part of an irreducible component of that curve.
On the finite output locus, part~(a) gives Saleh's Conjecture~1.10 for curves and part~(b) gives the corresponding classification of bialgebraic branches~\cite[Theorem~1.1]{Saleh}.

The two statements use projective closures so that the value $\Psi(0)=\infty$ is included.
The next corollary gives the affine form.

\begin{corollary}\label{bi:affine}
Let $A'$ be as in Theorem~\ref{thm:bialg} and suppose that no coordinate vanishes identically on $A'$.
Then $W\cap\C^n$ is the Zariski closure of $\Psi_n(A')\cap\C^n$ in $\C^n$, and it is an $f$-special subvariety of $\C^n$.
Moreover $\Psi_n(A')\cap\C^n$ lies in an algebraic curve of $\C^n$ if and only if it lies in an irreducible $f$-special curve of $\C^n$.
Then that curve is $W\cap\C^n$.
If a coordinate vanishes identically on $A'$, the corresponding output coordinate is identically $\infty$.
The full branch then has the projective classification, and the affine statement holds after deleting every identically zero input coordinate.
\end{corollary}

For disconnected $J_f$ the affine conclusion follows from Saleh's Corollary~1.16, which holds in every input dimension.
For connected $J_f$ his Theorem~1.1 requires a nondegenerate locally connected model of the Julia set.
This hypothesis excludes, for example, every quadratic polynomial with a Cremer fixed point~\cite[Remark~1.4]{Saleh}.
Theorem~\ref{thm:bialg} has no such hypothesis.
The proof below follows Saleh's proof of his Theorem~1.14, with one step supplied.
When the output closure has codimension greater than one, his printed proof~\cite[Section~4]{Saleh} infers from repetitions of the hypersurface projections at common times $N<M$ that the full image repeats at the same times $N<M$.
The example in Remark~\ref{bi:sync} shows that this inference fails as stated.
The synchronization step in the proof below supplies the missing argument, and the statement of his Theorem~1.14 is unaffected.
Theorem~\ref{thm:degone} supplies each instance of Conjecture~1.12 that the proof needs.
The connected case of Theorem~\ref{thm:degone} uses the compact normalization of the input curve and a regular boundary arc, and it needs no model of $J_f$.
The disconnected case of Theorem~\ref{thm:degone} is Saleh's Theorem~1.15.

\subsection{The hypersurface case}
We first treat inputs whose output closure is a hypersurface.
Let $\tilde A$ be the normalization of $A'$.
It is a connected Riemann surface.
The coordinates $w_i$ are holomorphic functions on $\tilde A$ with values in $D_f$, and $\Psi\circ w_i$ is a meromorphic function.
The image $\Psi_n(A')$ is the image of the holomorphic map $(\Psi\circ w_i)_{i\le n}\colon\tilde A\to(\mathbb P^1)^n$.
We use the following consequence of the identity theorem.
An algebraic set that contains the image of a nonempty open subset of $\tilde A$ contains the whole image.
In particular $W$ is the Zariski closure of the image of any nonempty open subset of $\tilde A$.
It is irreducible.
Indeed, if $W=W_1\cup W_2$ with closed algebraic sets $W_j$, then some $W_j$ contains the image of an open subset of $\tilde A$, hence contains $W$.

For a nonempty set $J\subseteq I$, the functions $w_i$ with $i\in J$ are nonconstant and lie on the irreducible algebraic curve given by the Zariski closure of the coordinate projection of $A$ to $\C^J$.
Hence $\trdeg_\C\C(w_i:i\in J)=1$.
This transcendence degree is that of the field generated by the germs of the $w_i$ at any point of $\tilde A$, again by the identity theorem.

\begin{lemma}\label{bi:hyper}
Let $a\ge2$ and let $J\subseteq I$ with $|J|=a$.
Let $H=\overline{\Psi_J(\pi_JA')}$ be the Zariski closure of the output in $(\mathbb P^1)^J$.
If $\dim H=a-1$, then $H$ is preperiodic under $F_J$.
\end{lemma}

\begin{proof}
Choose a point $t_0\in\tilde A$ at which no $w_i$ with $i\in J$ vanishes.
It exists since the nonconstant functions $w_i$ have isolated zeros.
For $i\in J$ let $w_i$ and $Y_i=\Psi(w_i)$ also denote the germs at $t_0$.
They are nonconstant holomorphic germs, the inputs have transcendence degree one, and the outputs are finite.

The graph of the germ lies in $\overline{\pi_J(A)}\times H$.
This product has dimension $1+(a-1)=a$.
The transcendence degree $\trdeg_\C\C(w_i,Y_i:i\in J)$ is the dimension of the affine Zariski closure of this finite graph germ, since the kernel of evaluation on germs is a prime ideal.
Hence this degree is at most $a$.
Theorem~\ref{thm:degone} gives degree $a+1$ for a nonspecial tuple of $a$ outputs.
So the tuple $(Y_i)_{i\in J}$ is special.
That is, the germ lies in a proper preperiodic algebraic subset $S\subset\C^J$.

Let $\bar S$ be the closure of $S$ in $(\mathbb P^1)^J$.
It is proper, since $\bar S\cap\C^J=S$.
The map $F_J$ is closed and continuous.
So $F_J^j(\bar S)$ is the closure of $F_J^j(S)$ for every $j$.
Hence $\bar S$ is preperiodic.
By the identity theorem $\bar S$ contains $H$.
Since $H$ is irreducible of dimension $a-1$ and $\bar S$ is a proper closed set, $H$ is an irreducible component of $\bar S$ of maximal dimension.

Write $F=F_J$.
Since $\bar S$ is preperiodic, there are $N_0$ and $p>0$ with $F^{j+p}(\bar S)=F^j(\bar S)$ for $j\ge N_0$.
So the sets $F^j(\bar S)$ with $j\ge N_0$ take finitely many values.
Each has finitely many irreducible components.
The map $F$ is finite, so $F^j(H)$ is irreducible of dimension $a-1$.
It lies in $F^j(\bar S)$, which has dimension at most $a-1$.
Thus $F^j(H)$ is a component of $F^j(\bar S)$.
The sets $F^j(H)$ with $j\ge N_0$ therefore take finitely many values.
Two of them coincide, which says that $H$ is preperiodic.
\end{proof}

The lemma uses only that the input is an algebraic curve and that the output closure is a hypersurface.

\subsection{Proof of Theorem~\ref{thm:bialg}}
\emph{Reduction to the varying coordinates.}
Since $A'$ is a curve, $I\ne\emptyset$.
A coordinate $w_i$ is constant on $A'$ if and only if $\Psi(w_i)$ is constant, since $\Psi$ is injective.
So $W=\{c\}\times W_I$ with $c\in(\mathbb P^1)^{I^c}$ and $W_I=\pi_I(W)$.
Moreover $W_I$ is the Zariski closure of $\Psi_I(\pi_IA')$, because $\pi_I$ is a closed map.
It remains to show that $W_I$ is preperiodic under $F_I$.
So we may assume $I=\{1,\dots,n\}$ and $W=W_I$.

\emph{The easy cases.}
Let $k=\dim W$.
Each coordinate of $W$ is nonconstant, so $k\ge1$.
If $k=n$, then $W=(\mathbb P^1)^n$, which is invariant.
Suppose that $k<n$.

\emph{Projections.}
The function field of $W$ is generated by the coordinates and has transcendence degree $k$.
So there is a set $J$ of $k$ coordinates that are algebraically independent on $W$.
Then $\pi_J(W)=(\mathbb P^1)^J$.
Take $\ell\notin J$ and put $H_\ell=\pi_{J\cup\{\ell\}}(W)$.
This set is closed and irreducible.
It projects onto $(\mathbb P^1)^J$ and is the image of $W$, so $\dim H_\ell=k$.
It is a hypersurface in $(\mathbb P^1)^{J\cup\{\ell\}}$.
It equals the Zariski closure of $\Psi_{J\cup\{\ell\}}(\pi_{J\cup\{\ell\}}A')$, since the projection is closed.
By Lemma~\ref{bi:hyper}, with $a=k+1$, every $H_\ell$ is preperiodic under $F_{J\cup\{\ell\}}$.

\emph{Synchronization.}
Choose integers $0\le a_\ell<b_\ell$ with $F^{a_\ell}_{J\cup\{\ell\}}(H_\ell)=F^{b_\ell}_{J\cup\{\ell\}}(H_\ell)$.
Let $N=\max a_\ell$ and let $p$ be the least common multiple of the $b_\ell-a_\ell$.
Then $F^{N+jp}_{J\cup\{\ell\}}(H_\ell)=H_\ell^*$ for all $j\ge0$ and all $\ell$, where $H_\ell^*=F^N_{J\cup\{\ell\}}(H_\ell)$.
Put $W_j=F_I^{N+jp}(W)$.
It is irreducible and closed of dimension $k$, since $F_I$ is finite.
Since the maps commute with projections, $\pi_{J\cup\{\ell\}}(W_j)=H_\ell^*$ for every $\ell\notin J$.
Also $\pi_J(W_j)=(\mathbb P^1)^J$, since $F_J$ is surjective.
Hence $W_j$ lies in the closed set
\[
T=\bigcap_{\ell\notin J}\pi_{J\cup\{\ell\}}^{-1}(H_\ell^*).
\]
Each $H_\ell^*$ is irreducible of dimension $k$ and dominates $(\mathbb P^1)^J$.
So its fibers over a dense open set $U\subseteq(\mathbb P^1)^J$ are finite.
Over $U$ the fibers of $T$ are contained in products of these finite fibers, hence are finite.
Let $Z$ be an irreducible component of $T$ that dominates $(\mathbb P^1)^J$.
The fibers of $Z$ over a dense open set of the base have dimension $\dim Z-k$.
They lie in the fibers of $T$ over $U$.
So $\dim Z=k$.
The variety $W_j$ is irreducible and lies in $T$, so it lies in a component $Z$.
This component dominates the base, since $W_j$ does.
Both $W_j$ and $Z$ are closed and irreducible of dimension $k$, hence $W_j=Z$.
The set $T$ has finitely many components.
So $W_j=W_{j'}$ for some $j<j'$.
This says $F_I^{N+jp}(W)=F_I^{N+j'p}(W)$, which proves~(a).

\emph{Part~(b).}
Suppose $\Psi_n(A')$ lies in an algebraic curve $C_0\subset(\mathbb P^1)^n$.
Then $W\subseteq C_0$, and $\dim W\ge1$ since some coordinate varies.
So $W$ is an irreducible curve, and it is $f$-special by~(a).
Conversely, suppose that $\Psi_n(A')$ lies in an irreducible $f$-special curve $C$.
Then $W\subseteq C$.
A proper closed subset of an irreducible curve is finite, and $W$ is infinite.
So $W=C$.
This also shows that the curve is unique.
\qed

\begin{proof}[Proof of Corollary~\ref{bi:affine}]
Let $Z_0\subseteq\tilde A$ be the complement of the discrete set where some $w_i$ vanishes.
Then $\Psi_n$ maps $Z_0$ into $\C^n$ and the closure of $\Psi_n(Z_0)$ is $W$, by the identity theorem.
Hence the Zariski closure in $\C^n$ of $\Psi_n(A')\cap\C^n$ is $W\cap\C^n$.
Every constant coordinate of $A'$ is a nonzero number, so its output is a finite constant.
Thus $W\cap\C^n=\{c\}\times V$ with $c\in\C^{I^c}$ and $V=W_I\cap\C^I$.
Since $F_I^{-1}(\C^I)=\C^I$, we have $F_I^j(V)=F_I^j(W_I)\cap\C^I$ for all $j$.
These sets are closed in $\C^I$.
By Theorem~\ref{thm:bialg}(a) we get $F_I^a(V)=F_I^b(V)$.
So $W\cap\C^n$ is $f$-special in $\C^n$.

Suppose $\Psi_n(A')\cap\C^n$ lies in an algebraic curve $C_0\subset\C^n$.
The closure of $C_0$ in $(\mathbb P^1)^n$ contains $\Psi_n(A')$, since $\Psi_n(Z_0)$ is dense in $\Psi_n(A')$.
By Theorem~\ref{thm:bialg}(b) the variety $W$ is a curve, and $W\cap\C^n$ is a nonempty open subset of it.
So $W\cap\C^n$ is an irreducible $f$-special curve that contains $\Psi_n(A')\cap\C^n$.
Conversely, if $\Psi_n(A')\cap\C^n$ lies in an irreducible $f$-special curve $V_2\subset\C^n$, then $W\cap\C^n\subseteq V_2$.
Both are irreducible curves, so they are equal.
If $w_i\equiv0$, then $\Psi(w_i)\equiv\infty$.
Then $W$ lies in the fiber $y_i=\infty$ and has no point in $\C^n$.
Deleting such coordinates and applying the first part gives the last assertion.
\end{proof}

\subsection{Remarks}
\begin{remark}\label{bi:sync}
The synchronization step is needed.
Equality of two iterates of each projection $H_\ell$ at the same two times does not force equality of the corresponding iterates of $W$.
Take $f(y)=y^2+1$, which is nonexceptional, and the input $(s^2,s,-s)$ near $s=0$.
The function $\Psi(w)^2+1=\Psi(w^2)$ is even in $w$.
So $\Psi(-w)=\pm\Psi(w)$, and the simple pole at $0$ gives $\Psi(-w)=-\Psi(w)$.
With $t=\Psi(s)$ the output is $(f(t),t,-t)$.
Here $k=1$ and $J=\{1\}$, and both projections $H_2,H_3$ are the curve $y_1=y_\ell^2+1$.
They are invariant under $F$ from time zero.
The pullback of $H_2^*$ and $H_3^*$ has two components, $y_2=y_3$ and $y_2=-y_3$.
The output $W$ lies on the second, and $F(W)$ lies on the first.
So $W\ne F(W)$, although the projections agree at times $0$ and $1$.
In this example the full image repeats at times $1$ and $2$ even though it does not repeat at times $0$ and $1$.
Saleh's printed proof of his Theorem~1.14~\cite[Section~4]{Saleh} infers from the repetition of the projections at common times $N<M$ the repetition of the full image (with its constant coordinates deleted) at the same times $N<M$.
Here no coordinate is constant and the projections repeat at times $0$ and $1$, so the example shows that this inference fails as stated.
The component argument of the synchronization step supplies the missing step and gives a repetition of the full image in general.
The statement of his Theorem~1.14 is unaffected.
\end{remark}

\begin{remark}
The instances of Conjecture~1.12 needed in the argument have inputs on an algebraic curve and are supplied by Theorem~\ref{thm:degone}.
For inputs of larger transcendence degree and connected $J_f$, Conjecture~1.10 is not treated here.
\end{remark}

\subsection{Rational maps sharing a basin of infinity}\label{bi:basin}
This subsection applies Theorem~\ref{thm:bialg} to rational maps that have the basin of infinity of $f$ as a periodic Fatou component.
All powers of maps in this subsection are compositional.
For a polynomial $P$ of degree at least two let $K_P$ be its filled Julia set, and let $\widehat B(P)=\mathbb P^1\setminus K_P$ be its basin of infinity on the Riemann sphere.
Thus $\widehat B(f)=B_\infty\cup\{\infty\}$ and $\partial\widehat B(f)=J_f$.
For a rational map $r$ we write $J_r$ for its Julia set.
An \emph{affine symmetry} of $J_f$ is a map $z\mapsto\alpha z+\gamma$ with $\alpha\ne0$ that maps $J_f$ onto itself.

\begin{theorem}\label{thm:basin}
Let $f$ be a nonexceptional polynomial of degree $d\ge2$, and let $r$ be a nonconstant rational map.
Suppose that $\widehat B(f)$ is a Fatou component of $r$ and that $r^p(\widehat B(f))=\widehat B(f)$ for some $p\ge1$.
Then $r$ is a polynomial of degree at least two, $r(\widehat B(f))=\widehat B(f)$, $\widehat B(r)=\widehat B(f)$ and $J_r=J_f$.
Moreover, there are a polynomial $q$ of degree at least two, positive integers $u$ and $v$, and affine symmetries $\sigma$ and $\tau$ of $J_f$ such that
\[
f=\sigma\circ q^u,\qquad r=\tau\circ q^v.
\]
\end{theorem}

The symmetries cannot be omitted in general.
For $f(z)=z^2-1$ and $r(z)=1-z^2$ the theorem holds with $q=f$, $u=v=1$, $\sigma(z)=z$ and $\tau(z)=-z$.
Here $\tau$ commutes with no positive iterate of $f$, and Remark~\ref{bi:saleh17} shows that $r$ admits no description by an iterative root of $f$ and a commuting linear map.

The proof first shows that the first return map of $r$ to the basin is a polynomial.
For connected $J_f$ this uses Theorem~\ref{thm:bialg}.
For disconnected $J_f$ it uses a local rigidity theorem of Ji and Xie.
In both cases the conclusion is that the graph of the return map is preperiodic, and the following lemma turns this into polynomiality.
The lemma uses the classification of Medvedev and Scanlon in the way Saleh uses it~\cite[Section~9]{Saleh}.
A study of the cycle of $\infty$ then shows that $r$ itself is a polynomial.
The last assertion is the classical description of the polynomials with a given Julia set.

We use the following classical fact.
The Julia set of $X^d$ is the unit circle and that of $\pm C_d$ is the segment $[-2,2]$.
Conversely, a polynomial of degree at least two whose Julia set is a circle or a segment is exceptional, by~\cite[Theorem~1, cases (1) and (2)]{AH96} applied with $f=g$ after a translation that centers the polynomial.
Since $f^k$ has the Julia set $J_f$, every iterate $f^k$ with $k\ge1$ is nonexceptional.

\begin{lemma}\label{bi:graph}
Let $\hat r$ be a rational map of degree at least two and let $k,l$ be positive integers.
Suppose that the graph $\Gamma_{\hat r}=\{(z,\hat r(z)):z\in\mathbb P^1\}\subset(\mathbb P^1)^2$ is preperiodic under $(f^k,f^l)$.
Then $k=l$ and $\hat r$ is a polynomial.
\end{lemma}

\begin{proof}
Put $\Phi=(f^k,f^l)$ and choose $n\ge0$ and $s\ge1$ with $\Phi^{n+s}(\Gamma_{\hat r})=\Phi^n(\Gamma_{\hat r})$.
Let $X=\Phi^n(\Gamma_{\hat r})$.
It is the image of $\mathbb P^1$ under $z\mapsto(f^{kn}(z),f^{ln}(\hat r(z)))$.
So $X$ is an irreducible curve, and both coordinate projections $\pi_1,\pi_2\colon X\to\mathbb P^1$ are finite and surjective.
The map $\Phi^s$ restricts to a finite surjective map from $X$ to itself, of some degree $e$.
Degrees of finite maps between irreducible curves are multiplicative.
On $X$ we have $\pi_1\circ\Phi^s=f^{ks}\circ\pi_1$, so $e\deg\pi_1=d^{ks}\deg\pi_1$ and $e=d^{ks}$.
The second projection gives $e=d^{ls}$ in the same way.
Hence $k=l$.

Put $g=f^k$, so that $\Phi=(g,g)$.
The polynomial $g^s$ is nonexceptional, since its Julia set is $J_f$.
Hence it is disintegrated in the sense of Medvedev and Scanlon~\cite{MS14}.
Let $X^\circ=X\cap\C^2$.
It is obtained from $X$ by removing the finitely many points with a coordinate equal to $\infty$.
So $X^\circ$ is an irreducible affine plane curve on which both coordinates are nonconstant.
Since $g^{-1}(\infty)=\{\infty\}$, the full preimage of $\C^2$ under $\Phi^s$ is $\C^2$.
Hence $\Phi^s(X^\circ)=\Phi^s(X)\cap\C^2=X^\circ$, and $X^\circ$ is invariant under $(g^s,g^s)$.
By~\cite[Theorem~6.24]{MS14}, $X^\circ$ is the graph or the converse of the graph of a polynomial $\phi$.

Suppose first that $X^\circ$ is the converse graph $\{x=\phi(y)\}$.
The parametrization of $X$ gives $g^n(z)=\phi(g^n(\hat r(z)))$ for all $z$ in a nonempty open set, hence as rational functions.
Comparing degrees gives $d^{kn}=(\deg\phi)\,d^{kn}\deg\hat r$.
This is impossible, since $\deg\hat r\ge2$.
So $X^\circ$ is the graph $\{y=\phi(x)\}$, and in the same way $g^n\circ\hat r=\phi\circ g^n$.
The right side is a polynomial and has no finite poles.
If $z_0\in\C$ were a pole of $\hat r$, then $g^n(\hat r(z_0))=\infty$, since $g^n$ is a polynomial.
This holds also for $n=0$.
Hence $\hat r$ has no finite pole, and $\hat r$ is a polynomial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:basin}]
Write $U=\widehat B(f)$.

\emph{The degree of $r$.}
A M\"obius map has no Fatou component with infinite boundary.
Indeed, the identity has Fatou set $\mathbb P^1$.
Any other M\"obius map is conjugate to $z\mapsto\lambda z$ with $\lambda\ne0,1$ or to $z\mapsto z+1$.
For $|\lambda|=1$ the iterates are rotations, and the Fatou set is $\mathbb P^1$.
In the remaining cases the iterates converge locally uniformly on the complement of one fixed point.
So the Fatou set contains the complement of a point, and each Fatou component has at most one boundary point.
Since $\partial U=J_f$ is infinite, $r$ has degree at least two.

\emph{The return map.}
Put $\hat r=r^p$.
It has degree $(\deg r)^p\ge2$ and the same Fatou and Julia sets as $r$.
So $U$ is a Fatou component of $\hat r$ with $\hat r(U)=U$.
The boundary of a Fatou component lies in the Julia set, so $J_f=\partial U\subset J_r$.
A point of $\partial U$ is mapped into the closure of $U$ by continuity, and into $J_r$ by the invariance of the Julia set.
Since $J_r$ is disjoint from $U$, this gives $\hat r(J_f)\subset J_f$.
The restriction $\hat r|_U\colon U\to U$ is proper.
Indeed, if a sequence in $U$ leaves every compact subset of $U$, then its accumulation points lie in $\partial U$.
The accumulation points of its image lie in $\hat r(\partial U)\subset\partial U$, so the image sequence also leaves every compact subset of $U$.

\emph{Connected Julia sets.}
Suppose that $J_f$ is connected.
Then $R_f=1$, and by Proposition~\ref{prop:domain} and the simple pole at $0$ the extended chart $\Psi\colon\D\to U$, with $\Psi(0)=\infty$, is biholomorphic.
So $\beta=\Psi^{-1}\circ\hat r\circ\Psi$ is a proper holomorphic map from $\D$ to itself.
It is a finite Blaschke product.
Indeed, $\beta$ has finitely many zeros, since its zero set is compact.
Let $b$ be the finite Blaschke product with the same zeros.
Then $\beta/b$ is holomorphic and zero-free on $\D$, and $|\beta/b|$ tends to $1$ at the unit circle.
The maximum and minimum principles give $\beta=\lambda b$ with $|\lambda|=1$.
Write $\beta=P/Q$ with coprime polynomials $P$ and $Q$.
The poles of a finite Blaschke product lie outside the closed disk, so $Q$ has no zero in $\D$.
The polynomial $Q(x)y-P(x)$ has degree one in $y$ and coprime coefficients, so it is irreducible.
Let $A\subset\C^2$ be its zero set, an irreducible algebraic curve.
Fix $x_0\in\D$ and a small $\delta>0$.
The set $A'=\{(x,\beta(x)):|x-x_0|<\delta\}$ is a local irreducible branch of $A$ contained in $\D^2=D_f^2$, and both coordinates are nonconstant on it.
Since $\Psi\circ\beta=\hat r\circ\Psi$ on $\D$, the image $\Psi_2(A')$ lies in the graph $\Gamma_{\hat r}$.
This graph is an irreducible curve, isomorphic to $\mathbb P^1$.
The Zariski closure $W$ of $\Psi_2(A')$ is an infinite closed subset of $\Gamma_{\hat r}$, so $W=\Gamma_{\hat r}$.
By Theorem~\ref{thm:bialg}(a), with $n=2$ and $I=\{1,2\}$, the graph $\Gamma_{\hat r}$ is preperiodic under $(f,f)$.
Lemma~\ref{bi:graph} shows that $\hat r$ is a polynomial.
This step uses no model of $J_f$.

\emph{Disconnected Julia sets.}
Suppose that $J_f$ is disconnected.
The chart is then defined only on a disk of radius $R_f<1$, and even $\hat r=f$ induces the map $w\mapsto w^d$, which is not proper on that disk.
So we argue locally at the Julia set instead.

First, $K_f$ has infinitely many connected components.
Suppose that it had finitely many components $C_1,\dots,C_N$.
The image of a component under $f$ is connected, and $f(K_f)=K_f$.
So $f$ induces a surjective, hence bijective, map of the finite set of components.
Some iterate $f_1=f^M$ maps every $C_i$ into itself.
If $f_1^{-1}(C_i)$ met $C_j$, then $f_1(C_j)$ would meet $C_i$, and so $j=i$.
Since $f_1^{-1}(K_f)=K_f$, this gives $f_1^{-1}(C_i)\subset C_i$.
Choose a component $C_i$ with at least three points, which exists because $J_f$ is infinite.
The iterates of $f_1$ map the open set $\mathbb P^1\setminus C_i$ into itself and omit three points there.
By Montel's theorem they form a normal family there, so $J_f=J_{f_1}\subset C_i$.
Each component $C_j$ is a nonempty compact proper subset of $\mathbb P^1$, so its boundary is nonempty.
This boundary is contained in $J_f$.
Indeed, if a boundary point of $C_j$ were an interior point of $K_f$, a small disk about it would lie in $K_f$ and hence in $C_j$.
So every $C_j$ meets $C_i$, which forces $N=1$, and $K_f$ is connected.
Then $U$ is simply connected, and its boundary $J_f$ is connected.
This contradicts the assumption.

Next we find a disk on which $\hat r$ is a local symmetry of $J_f$.
The preimage $\hat r^{-1}(U)$ is a union of Fatou components of $\hat r$, and $U$ is one of them, since $\hat r(U)=U$.
Each of these components is mapped onto $U$.
So there are at most $\deg\hat r$ of them.
Every component other than $U$ is a connected subset of $K_f$, so its closure lies in a single component of $K_f$.
Choose a component $C$ of $K_f$ that contains none of these finitely many closures, and a point $z_0$ on the boundary of $C$.
Then $z_0\in J_f$, as shown above, and $\hat r(z_0)\in J_f$ is finite.
Choose an open disk $N$ about $z_0$ that meets none of these closures and contains no pole of $\hat r$.
Then $\hat r^{-1}(U)\cap N=U\cap N$.
We claim that
\[
\hat r^{-1}(J_f)\cap N=J_f\cap N.
\]
The inclusion $\supseteq$ holds because $\hat r(J_f)\subset J_f$.
Conversely, let $z\in N$ with $\hat r(z)\in J_f=\partial U$.
Every small disk about $z$ is mapped by the open map $\hat r$ onto an open neighborhood of $\hat r(z)$.
This neighborhood meets $U$ and its complement.
So the disk meets $\hat r^{-1}(U)\cap N=U\cap N$ and the complement of $U$, and $z\in\partial U$.

The set $J_f\cap N$ is infinite, so it contains a point $z_1$ at which $\hat r'(z_1)\ne0$.
Choose a round disk $N_1\subset N$ about $z_1$ on which $\hat r$ is injective.
Then $\hat r$ maps $N_1$ biholomorphically onto its image, and the claim gives $\hat r(N_1\cap J_f)=\hat r(N_1)\cap J_f$.
The Julia set $J_f$ is disconnected, so it is not $\mathbb P^1$, a circle or a segment.
Exceptional maps in the sense of Ji and Xie have Julia sets of this kind, so $f$ is not exceptional in their sense either.
The local rigidity theorem of Ji and Xie~\cite[Corollary~1.16]{JX} therefore applies to the pair $(f,f)$ and the map $\hat r|_{N_1}$.
It gives positive integers $k,l$ and an irreducible curve $Z\subset(\mathbb P^1)^2$, preperiodic under $(f^k,f^l)$, that contains $\{(\hat r(x),x):x\in N_1\}$.
Let $\Gamma'$ be the image of $\Gamma_{\hat r}$ under the exchange of the two factors.
The irreducible curves $Z$ and $\Gamma'$ have infinitely many common points, so $Z=\Gamma'$.
Hence $\Gamma_{\hat r}$ is preperiodic under $(f^l,f^k)$.
Lemma~\ref{bi:graph} shows that $\hat r$ is a polynomial.

\emph{The map $r$ is a polynomial.}
In both cases $\hat r$ is a polynomial and $U$ is its Fatou component that contains $\infty$.
So $U=\widehat B(\hat r)$.
Put $m=\deg r$ and $x_i=r^i(\infty)$ for $i\ge0$.
Since $\hat r^{-1}(\infty)=\{\infty\}$, we have $x_p=\infty$.
For $0\le i<p$ we claim that $r^{-1}(x_{i+1})=\{x_i\}$.
Let $y$ satisfy $r(y)=x_{i+1}$, and choose $z$ with $r^i(z)=y$.
Then $\hat r(z)=r^{p-i-1}(x_{i+1})=x_p=\infty$, so $z=\infty$ and $y=x_i$.
Thus each point of the cycle of $\infty$ under $r$ has a single preimage, and $r$ has local degree $m$ there.
Each such point contributes $m-1$ to the total ramification $2m-2$ of $r$, by the Riemann--Hurwitz formula.
So the cycle of $\infty$ has length one or two.

Suppose that the length is two, and let $c$ be the finite point of the cycle.
Let $T(z)=z-c$ and $r_1=T\circ r\circ T^{-1}$.
Then $r_1^{-1}(\infty)=\{0\}$ and $r_1^{-1}(0)=\{\infty\}$, each with multiplicity $m$.
So $r_1$ has a single pole, at $0$, and a single zero, at $\infty$, both of order $m$.
Hence $r_1(z)=\kappa z^{-m}$ for some $\kappa\ne0$, and $r_1^2(z)=\kappa^{1-m}z^{m^2}$.
The Julia set of $r_1$ is that of $r_1^2$, which is the circle $|z|=|\kappa|^{1/(m+1)}$.
So $J_r$ is a circle.
But $J_r=J_{\hat r}=\partial U=J_f$, and $f$ is nonexceptional.
This contradicts the classical fact recalled before Lemma~\ref{bi:graph}.

Hence $r(\infty)=\infty$ and $r^{-1}(\infty)=\{\infty\}$, so $r$ is a polynomial of degree $m\ge2$.
The map $r$ sends the Fatou component $U$ onto the Fatou component that contains $r(\infty)=\infty$, which is $U$.
So $r(U)=U$, $U=\widehat B(r)$, and $J_r=\partial U=J_f$.

\emph{The common generator.}
The polynomials $f$ and $r$ have the same Julia set $J=J_f$, which is neither a circle nor a segment.
By the theorem of Schmidt and Steinmetz~\cite{SS95}, there is a polynomial $q$ such that every polynomial with Julia set $J$ has the form $\sigma\circ q^n$, where $n$ is a positive integer and $\sigma$ is a symmetry of $J$ of the form $z\mapsto\alpha z+\gamma$.
This gives $f=\sigma\circ q^u$ and $r=\tau\circ q^v$.
Since $\deg f=(\deg q)^u\ge2$, the polynomial $q$ has degree at least two.

The same conclusion follows from Theorem~1(3) of Atela and Hu~\cite{AH96}, which is stated for centered polynomials, that is, polynomials whose coefficient of the second highest power vanishes.
One translation centers $f$ and $r$ at the same time~\cite[Proposition~1 and Lemma~2]{AH96}.
We recall the reason.
The escape functions $G_f$ and $G_r$ are continuous, vanish on $K_f=K_r$, are harmonic on $U\setminus\{\infty\}$ and equal $\log|z|+O(1)$ at $\infty$.
Their difference extends harmonically to $U$ and vanishes on $\partial U$, so it is zero by the maximum principle.
Write $G$ for this common function.
The function $G(z)-\log|z|$ is harmonic near $\infty$, so it is the real part of a holomorphic germ $\eta$ at $\infty$ with $\eta(\infty)$ real.
The germ $\varphi_0(z)=e^{-\eta(\infty)}ze^{\eta(z)}$ has the expansion $z+c_0+O(1/z)$, and $|\varphi_0|=e^{G-\eta(\infty)}$.
Let $P$ be a polynomial of degree $e\ge2$ with leading coefficient $a_P$ and with escape function $G$.
Then $G\circ P=eG$.
So the holomorphic germs $\varphi_0\circ P$ and $\varphi_0^{\,e}$, where the second power is pointwise, have a ratio of constant modulus, and the ratio is a constant $\mu$.
Comparing the coefficients of $z^e$ and $z^{e-1}$ gives $\mu=a_P$ and $b_P=e\,a_Pc_0$, where $b_P$ is the coefficient of $z^{e-1}$ in $P$.
Hence the translation $T_0(z)=z+c_0$ makes $T_0\circ P\circ T_0^{-1}$ centered, and $c_0$ depends only on $U$.
Apply this to $P=f$ and $P=r$.
Atela and Hu's theorem gives $T_0fT_0^{-1}=\sigma_1\circ q_0^u$ and $T_0rT_0^{-1}=\sigma_2\circ q_0^v$, where $\sigma_1,\sigma_2$ are rotations about $0$ that preserve $T_0(J)$.
Conjugating back by $T_0$ gives the asserted forms, with $q=T_0^{-1}\circ q_0\circ T_0$ and affine symmetries $\sigma=T_0^{-1}\circ\sigma_1\circ T_0$ and $\tau=T_0^{-1}\circ\sigma_2\circ T_0$ of $J_f$.
\end{proof}

We now compare Theorem~\ref{thm:basin} with the literature.
The classification of the polynomials with a given Julia set is classical.
Baker and Eremenko~\cite[Theorem~1]{BE87} proved that two polynomials with the same Julia set commute unless the Julia set has a nontrivial rotational symmetry.
Beardon~\cite{Bea90} described the rotational symmetries of a polynomial Julia set and showed that polynomials with the same Julia set commute up to such a symmetry.
He also showed~\cite{Bea92} that the polynomials of the same degree as $f$ with Julia set $J_f$ are the maps $\sigma\circ f$ with $\sigma$ a symmetry of $J_f$.
Schmidt and Steinmetz~\cite{SS95} and Atela and Hu~\cite{AH96} proved the common-generator form used in the last step.
So the last assertion of Theorem~\ref{thm:basin} is classical once $J_r=J_f$ is known.

The new content of Theorem~\ref{thm:basin} is the passage from a shared periodic basin to a polynomial with the same Julia set, for every nonexceptional $f$ and every rational $r$.
For connected $J_f$ with a nondegenerate locally connected model, Saleh~\cite[Section~9]{Saleh} reduces polynomiality of the return map and equality of Julia sets to his bialgebraic classification. The connected curve classification used there can be supplied by Theorem~\ref{thm:bialg}(b). The proof of Saleh's Proposition~3.2, invoked in his connected curve argument, cites an iterate relation from~\cite[Remark~3.4]{DFG23} whose cited proof assumes the Topological Collet--Eckmann condition. None of the results used here depends on Proposition~3.2.
In the connected case Theorem~\ref{thm:bialg} removes the model hypothesis.
In the disconnected case the proof uses the local rigidity theorem of Ji and Xie~\cite[Corollary~1.16]{JX}.
They obtain it from their Theorem~1.7 together with a theorem of Dujardin, Favre and Gauthier~\cite[Theorem~4.1]{DFG23}, which shows that a local symmetry of a disconnected polynomial Julia set preserves the class of the equilibrium measure.
The exclusion of M\"obius maps and the argument on the cycle of $\infty$ treat a rational map for which the basin is only periodic.

\begin{remark}\label{bi:saleh17}
Saleh's Corollary~1.7~\cite{Saleh} concerns a nonexceptional $f$ whose Julia set is connected and has a nondegenerate locally connected model, and a rational map $r$ for which $\widehat B(f)$ is a periodic Fatou component.
Its conclusion is that $r^b=L\circ h^a$ for some integers $a\ge0$ and $b\ge1$, a polynomial $h$ with $h^\ell=f$ for some $\ell\ge1$, and a linear map $L$ that commutes with a positive iterate of $h$.
His Remark~1.8 adds that $b$ can be taken in $\{1,2\}$.
The conclusion in this form does not hold, as the following example shows.

Let $f(z)=z^2-1$, $r(z)=1-z^2$ and $S(z)=-z$.
The finite critical point $0$ of $f$ has exact period two, since $0\mapsto-1\mapsto0$.
For $X^2$ the finite critical point is fixed.
For $C_2(z)=z^2-2$ and $-C_2$ it is strictly preperiodic, with orbits $0\mapsto-2\mapsto2\mapsto2$ and $0\mapsto2\mapsto-2\mapsto-2$.
Affine conjugacy preserves these orbit types, so $f$ is nonexceptional.
Its critical orbit is bounded, so $J_f$ is connected.
By the theorem of Levin and van Strien~\cite[Main Theorem]{LvS98}, $J_f$ is locally connected.
A locally connected Julia set satisfies Saleh's model hypothesis~\cite[Remark~1.5]{Saleh}.

We have $r=S\circ f$ and $f\circ S=f$.
By induction $r^b=S\circ f^b$ for every $b\ge1$.
So $|r^b|=|f^b|$, the polynomials $r$ and $f$ have the same filled Julia set, and $\widehat B(r)=\widehat B(f)$ is an invariant Fatou component of $r$.
If $h^\ell=f$, then $(\deg h)^\ell=2$, so $\ell=1$ and $h=f$.
If $r^b=L\circ f^a$, then $a=0$ is impossible because $L$ has degree one.
So $a\ge1$, and comparing degrees gives $a=b$.
Then $S\circ f^b=L\circ f^b$, and since $f^b$ is surjective, $L=S$.
For every $k\ge1$ we have $f^k\circ S=f^k$ and $S\circ f^k=-f^k$.
These are different, so $L$ commutes with no positive iterate of $h$.
Hence no admissible $a$, $b$, $h$ and $L$ exist, for any $b\ge1$.

Theorem~\ref{thm:basin} holds in this example with $q=f$, $u=v=1$, $\sigma(z)=z$ and $\tau=S$.
Here $S$ is a symmetry of $J_f$, since $f\circ S=f$.
With the connected bialgebraic curve classification supplied by Theorem~\ref{thm:bialg}(b), the argument in~\cite[Section~9]{Saleh} shows, under the hypotheses of Corollary~1.7, that a return map of $r$ to the basin is a polynomial with Julia set $J_f$.
Its final step appeals to~\cite[Theorem~1]{AH96}.
That theorem gives the twisted form of Theorem~\ref{thm:basin}, and not the form stated in Corollary~1.7.
\end{remark}

\section{What remains}\label{sec:open}

By Corollary~\ref{tp:equiv}, the one-parameter inequality reduces to trapped inputs. We state the remaining conjecture in equivalent forms involving limits along a covering disk, after a proposition on extensions of trapped tuples.

\subsection{The inequality and the cases that are proved}
Fix the polynomial $f$, the chart $\Psi$ and the notation of Section~\ref{sec:setting}. For a tuple of nonconstant germs $w_1,\dots,w_n$ put $Y_i=\Psi(w_i)$, $P_i=(w_i,Y_i)$,
\[
 D=\trdeg_{\C}\C(w_i,Y_i:1\le i\le n),\qquad r=\trdeg_{\C}\C(w_1,\dots,w_n),\qquad e=D-n .
\]
The number $e$ is the \emph{excess} of the tuple. A \emph{deficit} is a nonspecial tuple with $D\le n$, that is, with excess $e\le0$. Saleh's Conjecture~1.12, for one parameter and one chart, is the following statement.

\begin{problem}[The inequality (AS)]\label{op:ASproblem}
For every $n\ge1$ and every nonspecial tuple of $n$ nonconstant holomorphic germs, $D\ge n+1$.
\end{problem}

We write (AS) for the assertion that this holds for all arities, that is, that there is no deficit. The case $n=1$ is the transcendence of $\Psi$. The inequality is proved in the following cases.
\begin{enumerate}
\item The inputs have transcendence degree one (Theorem~\ref{thm:degone}). This contains every germ on an algebraic input curve.
\item The inputs are meromorphic on one connected Riemann surface and each exceeds unit modulus somewhere (Theorem~\ref{thm:surface} and Corollary~\ref{cor:nobounded}). Then $D=r+n$ exactly.
\item Two inputs (Theorem~\ref{thm:pair}).
\end{enumerate}
Corollary~\ref{tp:equiv} reduces (AS) to the trapped tuples defined in Section~\ref{sec:trapped}. For several parameters, Saleh's Remark~1.13 gives his Conjecture~1.12 when the number of parameters equals the arity $n$. Together with the pair theorem (Theorem~\ref{thm:pair}) it gives the whole conjecture for $n=2$, which has the two cases of one and two parameters.

\subsection{Why first-exit arguments stop}\label{sec:self}
The first-exit argument needs an arc on which an input reaches unit modulus. Trapped inputs have no such arc on a joint continuation. The construction of Theorem~\ref{thm:trapped} enforces this by adjoining $c_iw_iY_i$. The original outputs can then be recovered from the enlarged input list, so Lemma~\ref{lem:bound} applies on every joint continuation. Proposition~\ref{prop:boundedex} gives trapped examples with $D=n+1<r+n$.

\subsection{Extensions with prescribed low-degree data}\label{sec:finiteobs}
The following proposition compares two trapped extensions of a trapped tuple. It shows that mixed polynomial identities of bounded degree, and finite jets of a coordinate change at finitely many points, do not detect the excess of a tuple.

Start with a trapped nonspecial tuple of $m$ pairs, the \emph{original tuple}. A \emph{continuation surface} of it is a connected Riemann surface $S$ with a point $s_0$ and holomorphic functions on $S$, again written $w_1,\dots,w_m$, whose germs at $s_0$ are the given inputs after a local reparametrization. Since the tuple is trapped, these functions have modulus less than one on $S$. The pairs appended below are given by formulas in $w_1$, so they are defined on every continuation surface of the original tuple, and the original tuple is recovered from an extension by projection.

\begin{proposition}\label{thm:finite}
Let the original tuple be a trapped nonspecial tuple of excess $a$, for either topology of the Julia set.
\begin{enumerate}
\item[(a)] There is a trapped nonspecial extension of the original tuple by two pairs, of excess $a+1$.
\item[(b)] Let $u$ be the last input of the extension in (a), and let $S$ be a continuation surface of the original tuple. For every degree bound $b$, every finite set of points of $S$ and every jet order, there is a trapped nonspecial extension of the original tuple by two pairs, of excess $a$, whose pairs other than the last coincide with those of the extension in (a) on every continuation surface, and whose last pair is $(\phi(u),\Psi(\phi(u)))$ for a map $\phi$ with the following properties. There is a compact subset $E'$ of the punctured chart disk containing every value of $u$ on every continuation surface, and $\phi$ is biholomorphic from a neighborhood of $E'$ into the punctured chart disk. The map $\phi$ has identity jets, to the prescribed order, at the values of $u$ at the prescribed points of $S$, and it may be chosen arbitrarily close to the identity, uniformly on a compact neighborhood of $E'$. The two extensions have the same ideal of polynomial relations among the inputs alone, the same ideal among the outputs alone, and exactly the same polynomial identities of total degree at most $b$ in the inputs and outputs together. In particular their input transcendence degrees agree.
\end{enumerate}
\end{proposition}

\subsubsection{Proof of Proposition~\ref{thm:finite}}
We start with a consequence of the transcendence degree one theorem. It supplies independent outputs at nonspeciality for the pencils we need.

\begin{lemma}\label{op:pencil}
Let $x$ be a nonconstant germ. Let $p,Q$ be coprime polynomials with $Q\ne0$. Consider the members $g_\lambda=p+\lambda Q$ that are nonconstant polynomials, restricted to those $\lambda$ for which $g_\lambda(x)$ lies in the chart disk at the base point. The outputs $\Psi(g_\lambda(x))$ form an algebraically independent family over $\C$. Over any field of finite absolute transcendence degree, only finitely many members of the family are algebraic.
\end{lemma}

\begin{proof}
Distinct members have disjoint zero sets, since $p,Q$ are coprime. Each nonconstant member has at least one zero. So a product $\prod g_{\lambda_j}^{m_j}$ with integers $m_j$, not all zero, is a nonconstant rational function of the variable. Its modulus is not locally constant.
Take finitely many members. Suppose their outputs lie in a proper preperiodic algebraic set. Taking the product of the equations of the finitely many forward images gives one nonzero polynomial $T$ vanishing on all simultaneous forward iterates $f^{k}(Y_j)=\Psi(g_{\lambda_j}(x)^{d^k})$. Two distinct monomials of $T$ have equal height sums $\sum_jm_j(-\log|g_{\lambda_j}(x)|)$ only where a nonconstant rational function has locally constant modulus. This happens only on a closed set with empty interior. Choose the base point off all such ties for the finitely many monomials of $T$. At iterate $k$ the logarithm of the modulus of each monomial, divided by $d^k$, tends to its height sum by the escape formula. A unique largest term would dominate exponentially, so $T$ could not vanish. Hence the finite list is nonspecial. All inputs are polynomials of $x$ and have transcendence degree one. Theorem~\ref{thm:degone} shows that the graph has degree one plus the length of the list. The outputs are therefore independent over $\C(x)$. The last assertion is the exchange property of algebraic independence.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{thm:finite}]
Write $K=\C(P)$ for the field of the original tuple. Choose small $\beta\ne0$ and $\alpha$ such that the closed unit disk is mapped by $w\mapsto\alpha+\beta w$ strictly inside a small regular disk of the chart. Put $v=\alpha+\beta w_1$ and $Z=\Psi(v)$. By Lemma~\ref{op:pencil} applied to $x=w_1$ and the pencil in $\alpha$, we can choose $\alpha$ so that $Z$ is transcendental over $K$. Arrange that the whole range of $Z$ lies strictly inside a closed disk $E$. Put $K'=K(Z)$. The last pair will be $(h(Z),\Psi(h(Z)))$ for a function $h$ holomorphic on a larger disk and uniformly close there to a nonconstant affine map, with image compactly inside a regular punctured chart disk. By the Cauchy estimates and integration along segments, all such $h$ are injective with nonvanishing derivative near $E$. The appended pairs extend uniquely to every continuation of the original tuple, even a continuation of the inputs alone, by their displayed formulas. The original tuple is recovered by projection. So the extension has the same continuation surfaces as the original tuple, and it is trapped because $v$ and $h(Z)$ stay in a compact subdisk of the chart. This identifies the normalizations of the continued images.

\emph{The fixed upper extension.} We choose $h$ so that its pair is algebraically independent over $K'$. For each integer $l$ take a basis over $\C$ of the restrictions of polynomials of degree at most $l$ in the first $m+1$ pairs. Multiply it by all formal monomials of degree at most $l$ in the last pair. Before substituting $h$, regard these products as functions of the local parameter $t$ of the original tuple and of a separate variable $z$, with last pair $(z,\Psi(z))$. They are linearly independent over $\C$. This follows from the transcendence of the chart and then the independence of the basis. So their evaluation vectors span the full dual space, even after removing finitely many values of $Z(t)$ by analytic uniqueness. Choose a square invertible evaluation matrix with distinct $Z(t_i)$. With these $t_i$ fixed, its determinant is a nonzero holomorphic function of the independent variables $z_i$ in the chart disk. It stays nonzero for some choices arbitrarily close to any prescribed list. Lagrange interpolation at the distinct values $Z(t_i)$ realizes such perturbations of $h$, with arbitrarily small uniform norm on the larger closed disk. So invertibility at level $l$ is open and dense in the open ball of the disk algebra (continuous on the closed disk, holomorphic inside). The Baire category theorem gives one $h$ for all $l$. A relation over $K'$ for the last pair clears to one of finite degree, and the invertibility excludes it. So the last pair contributes two to the degree. The upper extension has degree $\trdeg K+3$ and arity $m+2$, so excess $a+1$. Both appended outputs are free over $K$.

\emph{The matching lower extension.} Fix the degree bound $b$, the points of the surface and the jet orders. Retain invertibility at level $l=b$. Approximate $h$ on a slightly enlarged $E$ by a polynomial $p$ with the prescribed jets at the values of $Z$ at the given points. For example, subtract the Hermite interpolant, divide by the product $Q$ of the corresponding vanishing factors with multiplicities one above the jet orders, approximate the quotient by Taylor polynomials, and reverse the operations. Use $Q=1$ for no points. Since $h$ avoids zero, $p$ and $Q$ are coprime. For arbitrarily small $\lambda$, the polynomial $g=p+\lambda Q$ is injective near $E$ and keeps the jets and the determinant. By Lemma~\ref{op:pencil}, $\Psi(g(Z))$ is transcendental over $K'$ for all but finitely many $\lambda$. The input $g(Z)$ lies in $K'$. So the degree of the lower extension is $\trdeg K+2$ and its excess is $a$.

In both extensions the last input is transcendental over the input field of the original tuple together with $v$. For the lower one this holds because $Z$ is transcendental there and $g$ is nonconstant. Both added outputs are free over $K$ in both cases. So the separate input ideals agree, and the separate output ideals agree. Both output closures are the output closure of the original tuple times an affine plane. Nonspeciality is preserved. Indeed the union of the forward images of the old closure is dense. Otherwise the closure of this union is proper and its forward images form a descending chain of closed sets under a finite map. By the Noetherian property it is preperiodic, contradicting nonspeciality. Surjectivity of the iterates gives the same density for the product. The determinant at level $b$ shows that every mixed identity of degree at most $b$ is one whose coefficients in the last two variables vanish on the retained list. So the mixed identities through $b$ agree. Finally put $E'=h(E)$ and $\phi=g\circ h^{-1}$. Then $u=h(Z)$ takes its values in $E'$ on every continuation surface, $\phi$ is biholomorphic near $E'$ with identity jets at the values of $u$ at the prescribed points, and the last pair of the lower extension is $(\phi(u),\Psi(\phi(u)))$. Since $g$ approximates $h$ uniformly on a neighborhood of $E$ and $h$ is biholomorphic there, $\phi-\mathrm{id}=(g-h)\circ h^{-1}$ is uniformly small on a compact neighborhood of $E'$.

\end{proof}

\subsection{The precise statement of what remains}\label{sec:precise}
The boundary assertions below are equivalent to (AS) in every arity. Each remains open. The proof compares the local images of the original Zariski closure at boundary limits.

\subsubsection{Counterexamples of smallest arity}
Let a tuple of germs be given, write $V$ for the Zariski closure of $(P_1,\dots,P_n)$ in $(\mathbb P^1)^{2n}$ where a projective closure is needed, and put $D=\dim V=\trdeg_\C\C(P_1,\dots,P_n)$.

\begin{lemma}\label{op:least}
Suppose (AS) fails. Choose a nonspecial tuple with $D\le n$ of least arity $n$ among all germs. Then $D=n$ and every deletion of one pair has degree $n$. The tuple is trapped.
\end{lemma}

\begin{proof}
Every nonempty proper subtuple is nonspecial by Lemma~\ref{lem:cylinder}. By minimality it has degree at least its size plus one. A single pair has degree two by transcendence of $\Psi$. Deleting one pair gives degree at least $n$, so $D\ge n$. Hence $D=n$, and every deletion has degree exactly $n$, since it is a subfield of the full field.

Suppose the tuple is not trapped. There is a connected joint continuation, with some input of modulus at least one at some point. If the modulus is one, or the input has a pole, the open mapping theorem gives a nearby point of larger modulus. So some input exceeds unit modulus. Apply Lemma~\ref{su:exit-arc} to this continuation. The active set $A$ is nonempty. By Lemma~\ref{tr:pairs} and continuation back to the initial germ, its outputs satisfy the pair hypothesis of Theorem~\ref{thm:arcsurf}. An active subtuple stays nonspecial under continuation, since a polynomial containment would continue back to the germ. Theorem~\ref{thm:arcsurf} gives independence over $\M_Q$. The field generated by all inputs and the inactive outputs embeds into $\M_Q$ by continuation. Hence
\[
 D=|A|+\trdeg_\C\C(w_1,\dots,w_n,Y_j:j\notin A)\ \ge\ n+1 .
\]
For the last step use the deletion of the active pairs when $A^c\ne\varnothing$. This subtuple has degree at least $|A^c|+1$. If $A^c=\varnothing$ the field contains a nonconstant input, so the degree is at least one. This contradicts $D=n$.
\end{proof}

The next formulation asserts regularity of the original branch of a counterexample of smallest arity.

\begin{problem}[Boundary regularity on the original branch]\label{op:regularity}
Let a trapped nonspecial deficit of least arity be given. Lift its graph to the product of universal covers of the escaping basin, take the component $\Gamma$ of the pullback of $V$ that contains the lifted germ, normalize it and use the disk cover (Lemma~\ref{op:laws}). For a set of radial ends of positive circle measure with the same exact nonempty active set $A=\{j:|w_j^*|=1\}$, there are an index $a\in A$, one short interval of $x=\arg w_a^*$ and holomorphic phases $b_j$ across that interval, real there with positive derivatives and $b_a(x)=x$, such that $w_j^*=e^{ib_j(x)}$ for $j\in A$. Moreover, on the same set, the projective coefficient vector of one identity $\sum_\nu C_\nu(w,Y_{A^c})Y_A^\nu=0$ is meromorphic in $x$ across that interval. Here the $C_\nu$ are polynomials, the multi-indices are distinct and some $C_{\nu_0}$ is nonzero as a substituted germ, and the terminal ratios $C_\nu^*/C_{\nu_0}^*$ are required to agree with meromorphic functions of $x$.
\end{problem}

Such an identity exists for every nonempty $A$ before any regularity is imposed. The field generated by all inputs and the inactive outputs has degree at least $n-|A|+1$ by deletion, so the active outputs are dependent over it when $D=n$. One clears denominators and keeps only ratios, since a common factor may itself have a singular boundary trace.

\subsubsection{Landing laws}
Let $B$ be the basin of attraction of infinity of $f$, with $\infty$ included. On the universal cover of $B$, exponentiate a primitive of $-2\partial G$ on the finite part. This continues the direct coordinate $w$ with a chosen initial phase. At infinity the exponential has a simple zero, so loops around its lifts cause no ambiguity. We have $|w|=e^{-G(y)}$. The product $wy$ is bounded by the logarithmic asymptotic of $G$ at infinity. On each basin disk a local direct coordinate is determined by this modulus and one phase. All this holds for both topologies.

Call a point of the original germ \emph{general} if the inputs are ordinary and nonzero, the outputs avoid all proper preperiodic algebraic loci on every subtuple, and the algebraic fiber dimension is the generic one for every projection of $V$ to a subset of the pairs. A \emph{landing law} is the joint distribution, under normalized circle measure, of the radial limits of the continued pairs on the disk cover of a curve through the lifted graph. In detail, it is constructed as follows. Lift the graph into the product of the universal covers with the direct coordinates continued from the germ. Take a closed irreducible curve in the pullback of $V$ through a general point, with every input nonconstant. For a counterexample of smallest arity take the component containing the lifted germ, which is already a curve. Normalize the curve, take the disk cover, and take radial limits with the normalized circle measure. The radial limit of the pairs along one radius is a \emph{landing}.

\begin{lemma}\label{op:laws}
\begin{enumerate}
\item[(a)] The exceptional algebraic loci in the definition of a general point are contained in a countable union of proper exceptions. A general point exists.
\item[(b)] A curve as above exists. It is obtained by linear sections when the local dimension $b$ exceeds one.
\item[(c)] On the disk cover, the coordinates $w_j$ and $w_jY_j$ have angular limits almost everywhere. Almost surely all limits are finite and all input limits are nonzero. Each proper algebraic exception avoided at the initial point has landing probability zero. Almost surely some pair is active, that is, $|w_j^*|=1$ for some $j$. The inactive direct chart germs $\phi_j$ with the arriving phases are well defined.
\item[(d)] On each exact active event, the marginal law of every active angle is absolutely continuous with respect to arclength.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For each projection use the generic fiber theorem on its projected closure. For the preperiodic exclusion, an irreducible periodic subvariety has a dense set of periodic points, by Fakhruddin's theorem (\cite[Theorem~5.1]{Fakhruddin03}) applied to its projective closure with the product polarization and the returning iterate. The returning iterate is surjective, and the restricted product polarization has ample difference bundle. There are countably many periodic points of the ambient space. For a given degree, the space of polynomials vanishing on a periodic variety is determined by finitely many evaluations at a dense set of its periodic points, and a finite degree bound generates its ideal. So there are countably many such varieties. For an eventually periodic algebraic set, take the full inverse image of its eventual periodic image. The components of the periodic image are permuted by the returning finite map. This gives the countable cover, also for reducible sets. Our germ is contained in none of these sets, so the initial point can be chosen outside them.

(b) Take a global irreducible component of the pullback containing the germ. It is pure dimensional. On a local branch of dimension $b$ containing the original arc, intersect with $b-1$ general hyperplanes through the point in affine pair coordinates, closed projectively. The physical coordinates are local parameters of the covers, so these are ordinary linear sections of an embedded germ. The cuts leave dimension one and meet each fixed-input fiber in dimension zero. Each fiber starts in dimension at most $b-1$, and at each step one avoids the finitely many positive-dimensional components on which the next linear form is constant. Make the same cuts on the finitely many other local branches. A curve branch on the chosen local branch lies in a closed irreducible component of dimension one of the global section. No transfer of the degree of the graph to the cut curve is asserted.

(c) The universal cover of the normalization is a disk, since bounded nonconstant inputs exclude the plane and the sphere. Fatou's theorem gives the angular limits. All input limits are nonzero by boundary uniqueness for bounded holomorphic functions. A proper algebraic exception avoided at the initial point, cleared of input powers, gives a bounded holomorphic function that is not identically zero. So its zero set has null landing probability. Consider an end at which the finite limits exist, all limiting inputs are nonzero, and no pair is active. Then every physical limit lies in the basin by the Green identity $G(y)=-\log|w|$. Each radial tail eventually stays in one evenly covered disk by continuity. Closedness gives a point of the curve over the limit. Finite local normalization and connectedness of the tail give convergence on the normalization, and a final evenly covered coordinate disk contradicts the convergence of a radial parameter to the boundary of the covering disk. Thus at least one pair is active at every such end, hence almost surely. The inactive direct germs are defined at the limit, including at escaping critical points.

(d) Let $O$ be an open arc and $p_O$ the Poisson extension of its indicator. Pull back $p_O$ by the disk map $w_j$. The mean value formula and Fatou's theorem give $\Pr(w^*\in O,\,|w^*|=1)\le p_O(w(0))$, since $p_O$ tends to one at every interior point of $O$. Outer regularity of Lebesgue measure gives absolute continuity of the marginal on each exact active event.
\end{proof}

\begin{lemma}[Local uniqueness at the boundary]\label{op:local}
Let $\xi=(\xi_1,\dots,\xi_N)$ be bounded holomorphic functions on the disk with nontangential limits $\xi^*$ at the points of a set $E$ of positive measure, with $\xi^*\in U$ for an open box $U$. Let $g_1,\dots,g_s$ be holomorphic on $U$ and assume $g_i(\xi^*)=0$ on $E$. Then there is a nonempty open subset of the disk, adjacent to the boundary at points of $E$, on which $\xi\in U$ and $g_i\circ\xi=0$ for all $i$.
\end{lemma}

We call a nonempty open subset of the disk adjacent to the boundary at points of a given set of ends an \emph{inside patch} at those ends.

\begin{proof}
Flatten a short boundary interval to an interval of the real line in the upper half-plane. Select a compact subset $E'\subset E$ of positive length on which the convergence in the cones $|x-t|<y$ is uniform. This follows from Egorov's theorem applied to the suprema of the angular errors over successively shorter cones. Truncate at a small height $H$ so that the images stay in $U$. Shorten the interval to length less than $H/2$, keeping positive length. After scaling, each $g_i\circ\xi$ is bounded by one on the union $C$ of the cones and tends uniformly to zero at the bases in $E'$. Let $u$ be the Poisson integral of the indicator of $E'$ in the upper half-plane. On the side boundary of $C$ at height $y>0$ the interval $(x-y,x+y)$ misses $E'$, so $u\le1/2$ there. The same bound holds on the top, by the length restriction. For every $N>0$ the maximum principle applied to $\log|g_i\circ\xi|+N(u-1/2)$ gives $g_i\circ\xi=0$ on the part of $C$ where $u>1/2$. This part is nonempty and open, since it contains the neighborhoods of density points. The cones overlap near the top, so the open set is adjacent to $E'$. \end{proof}

\begin{lemma}\label{op:onepair}
Let $(w,y)$ be the continued pair of an active pair along the final radial segment of a landing with $|w^*|=1$ and finite limit $(w^*,y^*)$. Let $h$ be holomorphic on a box about $(w^*,y^*)$. If $h(w,y)=0$ along the final segment, then $h\equiv0$. In particular a fixed proper analytic plane curve in a small box carries no positive mass of the law of an active pair.
\end{lemma}

\begin{proof}
Suppose $h\not\equiv0$. In the connected case $\Psi$ is single valued on the punctured disk. Divide out any vertical factor of $h$ at the unit input, prepare in the output variable by the Weierstrass theorem, and take a square-free equation over the field of germs meromorphic in the input. Its roots extend holomorphically near neighboring regular points of the circle, off the discrete exceptions of the coefficients and of the discriminant. The identity on the segment persists on an inside patch at the end of the segment. The prepared polynomial identity then extends through the connected inside cap by uniqueness. So a branch of the chart extends across a circle point, contradicting Proposition~\ref{prop:natbdry}. This is the argument of the radial-trace step in the proof of Proposition~\ref{pc:indep}.

In the disconnected case, normalize the plane curve branch $\{h=0\}$ carrying the segment, after shrinking the box so that the finitely many branches separate off the center. Both coordinates vary on it, since $|w|=1$ at the center and $G(y)=-\log|w|>0$ on the open set where the segment lies. On this normalization $G(y)=-\log|w|$ holds on a nonempty open set. By Lemma~\ref{lem:contobs} the strict positivity persists on the whole normalization, and in particular at the center. There $|w|=1$, so the right side vanishes. This is a contradiction.

The last assertion follows from Lemma~\ref{op:local}. If a plane curve carried positive mass of the law of the active pair, the equation $h=0$ would hold on a set of positive measure of ends, so on an inside patch, and so along the final segment. This contradicts the first assertion.
\end{proof}

\subsubsection{The test}
Fix a landing $L$ with exact active set $A$ and put $k=|A|$, $I=A^c$, $m=|I|$. The following analytic germ at $L$ is determined by the original equations and the arriving inactive branches,
\begin{equation}\label{op:WL}
 W_L=V\cap\{w_j=\phi_j(Y_j):j\in I\}.
\end{equation}
Here $\phi_j$ is the continued direct coordinate with the actual terminal phase, holomorphic in the physical variable even where its derivative vanishes. Fix a reference $a\in A$. For $\tau\in\C^{k-1}$ put
\begin{equation}\label{op:marks}
 M_\tau=(w_j+\tau_jY_j)_{j\in A\setminus\{a\}},\qquad \pi_\tau=(P_a,M_\tau).
\end{equation}
Use Lebesgue measure on the coefficient space, with the empty vector of unit mass when $k=1$. An observation is \emph{completable in $U$} if it equals $\pi_\tau(P)$ for some $P\in W_L\cap U$, where $U$ is a small open box about $L$. This requires that the completing point satisfy all the equations of $V$ and every inactive chart equation. It retains the whole reference pair. At every other active pair it retains only the indicated linear combination. The inactive pairs may vary on their arriving branches. A law obtained from a section is always tested against the original $V$.

Next we describe a family of regular arcs. Take an ordinary point $q$ arbitrarily late on the radius, with each active direct coordinate locally invertible. Write $w_j(L)=e^{i\theta_j}$ and $w_j(q)=e^{i(\theta_j+\Delta_j+ih_j)}$ with $h_j>0$ and $\Delta_j\to0$. For $-1/4<\lambda<1/4$ put
\begin{equation}\label{op:speed}
 b_{j,\lambda}(z)=\theta_j+h_jz-\Delta_jz^2+\mathbf 1_{\{j=a\}}\,\lambda h_a\,z(1+z^2).
\end{equation}
These phases have the actual landing angles at $z=0$, pass through the actual inputs at $z=i$, and are regular with positive derivative at $0$. For $z=x+iy$ the imaginary part of $b_{j,\lambda}$, divided by $y$, is $h_j-2\Delta_jx+\mathbf 1_{\{j=a\}}\lambda h_a(1+3x^2-y^2)$. It is positive for small $|x|$ and $0\le y\le1+\eps$. So the arcs enter the disk on a narrow upper rectangle joining $0$ to $i$. Let $Q_{j,\lambda}(z)$ be the genuine pair with input $e^{ib_{j,\lambda}(z)}$ and the inverse branch through $P_j(q)$, as a germ at $z=i$.

\begin{problem}[The projected arc assertion]\label{op:arc}
Let a trapped nonspecial tuple and a landing law be given. There are a fixed nonempty exact active set $A$, an index $a\in A$ and a positive-measure set of ends with that active set, such that the following holds at each of these ends for a positive-measure set of $\tau$. For every sufficiently small $U$ about $L$ there are arbitrarily late ordinary points $q$ on the radius for which, at that same $q$, infinitely many distinct $\lambda\in(-1/4,1/4)$ give completable observations
\[
 \pi_\tau\big((Q_{j,\lambda}(z))_{j\in A}\big)\qquad\text{for all $z$ near } i .
\]
The neighborhood of $i$ may depend on $\lambda$. Only pointwise completion is required, with no chosen holomorphic section.
\end{problem}

One scalar per other active pair leaves the reference pair free to trace a genuine chart if the bound holds. In a counterexample of smallest arity it leaves room only for a plane curve.

There is an equivalent formulation by actual samples. Keep the quantifiers through the choice of $U$. Hold the linear observations $M_\tau(L)$ fixed. Draw $L'$ independently from the same landing law conditioned on the same exact active set.

\begin{problem}[The actual-sample assertion]\label{op:sample}
With these quantifiers, the conditional probability that the pair $(P_a(L'),M_\tau(L))$ is completable in $U$ is positive. The assertion is unchanged if the successful draw is required to lie, with positive probability, in every prescribed neighborhood of $L$. It is also unchanged if one restricts to a short common interval of reference arguments of positive conditional mass and requires completion of the final segments of the actual arriving reference paths with the other linear observations fixed at $M_\tau(L)$.
\end{problem}

Completability in an open box is a measurable event, by exhaustion of the local analytic set by compacta.

\subsubsection{The dimension calculation at a landing}
We use the lower-arity inequalities: every nonspecial tuple of arity less than $n$ has degree at least its arity plus one.

\begin{lemma}[Slicing]\label{op:slice}
Assume the lower-arity inequalities. A nonspecial analytic family of $l<n$ nonconstant chart pairs of analytic rank $b$, on the local continued branches used here, has algebraic dimension at least $l+b$.
\end{lemma}

\begin{proof}
Move off critical points and continue each branch back along a compact path to the principal region. For a common sufficiently high iterate the functional equation along the paths gives $f^N(Y_j)=\Psi(w_j^{d^N})$ on the given open set, and the powered inputs are principal there. Both changes are finite. They preserve the analytic rank on a general open set and the algebraic dimension. A special constraint after iteration pulls back to a proper preperiodic constraint. So nonspeciality is reflected. A constant phase before powering can be corrected, for an arbitrary local Green coordinate.
For rank one use the lower-arity hypothesis in a local parameter. In higher rank parametrize a smooth open piece of the image of dimension $b$ and fix one input as first coordinate. Group all $c\ge1$ pairs that depend only on this coordinate, including the chosen pair. They have degree at least $c+1$. On a general slice of fixed first coordinate, the other $l-c$ pairs vary and have rank $b-1$. They are nonspecial on a very general slice, by choosing the point off the countable preperiodic exceptions. The same choice avoids the algebraic exceptional fibers over the first group. Nonconstancy on general slices follows by testing a nonzero partial derivative in a slice direction for each pair outside the first group. Induction on the rank gives dimension at least $l-c+b-1$ in the fiber over a base of dimension at least $c+1$. Adding proves the assertion.
\end{proof}

For $S\subseteq A$ let $W[S]$ be the germ \eqref{op:WL} with $P_j=L_j$ imposed for $j\in S$.

\begin{lemma}\label{op:dimW}
Assume the lower-arity inequalities and let $L$ be a general landing. Then
\begin{equation}\label{op:dimbounds}
 \dim W_L\ge D-m,\qquad
 \dim W[S]\le
 \begin{cases}
 D-m,& S=\varnothing,\\
 \max(0,\,D-m-|S|-1),& S\ne\varnothing .
 \end{cases}
\end{equation}
For $T\subseteq A\setminus S$, impose also the central values of the linear observations in $T$. For almost every choice of their coefficients the resulting dimension is at most
\begin{equation}\label{op:marksdim}
 \max_{J\subseteq T}\big\{\dim W[S\cup J]-|T\setminus J|\big\}.
\end{equation}
\end{lemma}

\begin{proof}
The lower bound holds on each component by imposing $m$ equations on a pure germ of dimension $D$. For the upper bound take an irreducible component of $W[S]$ of dimension $q$. Add to $S$ all $c$ inactive pairs that are constant on it, and call the union $C$. If $C$ is the full list then $q=0$. Otherwise the algebraic fiber of $V$ over $L_C$ has dimension $D-\dim V_C$ by generality, where $V_C$ is the projected closure. For nonempty $C$ this is at most $D-|S|-c-1$ by the lower-arity inequalities. For empty $C$ use $D$. The $m-c$ moving inactive pairs have analytic rank $b$ on the component, and by Lemma~\ref{op:slice} they cost at least $m-c+b$ in algebraic dimension. They are nonspecial because their central values avoid the exceptions. If none moves, $b=0$ and the cost is zero. Their analytic fibers on the component have dimension $q-b$ at regular points. So the algebraic fiber above $L_C$ has dimension at least $(m-c+b)+(q-b)=m-c+q$. Indeed take the Zariski closure of the component and project it to the moving pairs. A regular point of the component away from the algebraic fiber jumps shows that the generic fiber has at least the indicated analytic dimension. Comparing the two bounds proves \eqref{op:dimbounds}. This is why counting only the full set of active pairs would not suffice.

For \eqref{op:marksdim} take the linear observations successively and keep the estimate for every subset of the pairs not yet used. On an irreducible component where the next pair varies, at most one coefficient makes $w_j+\tau_jY_j$ constant on it. For the other coefficients the level cuts the dimension by one. A component on which the pair is constant already belongs to the version with that pair fixed. Taking the maximum gives \eqref{op:marksdim} by induction. The exceptional coefficients are null by successive integration, since each step involves finitely many component germs and the dimensions are measurable. For example, they are local fiber dimensions of the analytic family of equations with the $\tau_j$ as parameters along the constant section $L$.
\end{proof}

\begin{proposition}\label{op:image}
Assume the lower-arity inequalities. At almost every landing, for each active reference $a$ and almost every $\tau$, the following holds.
\begin{enumerate}
\item[(a)] If $D\ge n+1$, the image $\pi_\tau(W_L\cap U)$ contains a neighborhood of $\pi_\tau(L)$ for every sufficiently small $U$.
\item[(b)] If $D=n$, then for small $U$ there is a holomorphic equation
\begin{equation}\label{op:H}
 H(P_a,M)=0\ \text{ on }\pi_\tau(W_L\cap U),\qquad H(\,\cdot\,,M_\tau(L))\not\equiv0 ,
\end{equation}
whose specializations at all sufficiently close linear observations are also nonzero.
\end{enumerate}
\end{proposition}

\begin{proof}
Take $T=A\setminus\{a\}$ and apply Lemma~\ref{op:dimW}. If $D=n+1+e$ with $e\ge0$, take $S=\{a\}$. Each term in \eqref{op:marksdim} is at most $e+k-1-|J|-(k-1-|J|)=e$. So the central fiber of $\pi_\tau$ has dimension at most $e$. Since $\dim W_L\ge k+1+e$, intersect with $e$ further general hyperplanes through the center to isolate the fiber. The section still has dimension at least $k+1$. Its map to $\C^{k+1}$ is finite as a germ. The image is analytic of full dimension in the smooth target, so it contains a neighborhood of $\pi_\tau(L)$. Shrinking the finite representative gives preimages in any prescribed $U$. This uses local finiteness at an isolated fiber, analyticity of finite images and preservation of dimension under finite maps (\cite[Theorems~1.66, 1.67 and Corollary~1.68]{GLS07} and \cite[\S5.4]{Adamus}).

If $D=n$, the central fiber of $\pi_\tau$ is isolated. With $S=\{a\}$ the terms of \eqref{op:marksdim} are at most $\max(0,k-2-|J|)-(k-1-|J|)\le0$. With only the linear observations fixed, the term for $J=\varnothing$ is $k-(k-1)=1$ and every other term is at most zero. So the image germ $Z=\pi_\tau(W_L)$ is analytic, and its slice at $M_\tau(L)$ has dimension at most one in the two coordinates of $P_a$. On a small product box there is a holomorphic equation $H(P_a,M)=0$ on $Z$ with $H(\cdot,M_\tau(L))\not\equiv0$. Otherwise the entire central plane would lie in $Z$. Evaluating at one fixed point of the plane box where the specialization is nonzero shows that every nearby specialization is nonzero.
\end{proof}

\subsubsection{The equivalence}

\begin{theorem}\label{thm:equiv}
The following assertions are equivalent.
\begin{enumerate}
\item[(i)] The inequality (AS) (Problem~\ref{op:ASproblem}).
\item[(ii)] The projected arc assertion (Problem~\ref{op:arc}) for every trapped nonspecial tuple and every landing law.
\item[(iii)] The projected arc assertion for every trapped nonspecial tuple and some landing law.
\item[(iv)] The actual-sample assertion (Problem~\ref{op:sample}), in each of its three forms, for every trapped nonspecial tuple and every landing law, or for some landing law.
\item[(v)] The conditional statement of Problem~\ref{op:regularity} for every trapped nonspecial deficit of least arity. This is vacuous if (AS) holds.
\end{enumerate}
Moreover, if (AS) holds, the conclusion of (ii) holds at almost every end, for every active reference and almost every $\tau$, and even for all sufficiently nearby observations. If (AS) fails, a counterexample of smallest arity fails the test at almost every end, for every reference and almost every $\tau$.
\end{theorem}

The equivalent assertions remain open.

\begin{proof}
\emph{(i) implies (ii), (iii) and (iv).} Assume (AS). The lower-arity inequalities hold for every tuple. Proposition~\ref{op:image}(a) gives local surjectivity for almost every $\tau$ at almost every landing, for each reference. For a given $U$, take $q$ so late that its observation lies in the neighborhood of $\pi_\tau(L)$ obtained there. Each trial arc passes through this same observation at $z=i$, so its germ is completable for every speed $\lambda$. In fact every part of every continuation with observations in that neighborhood is completable. Some exact active event has positive measure by Lemma~\ref{op:laws}(c). This gives (ii), and (iii) follows. For (iv), almost every $L$ lies in the support of its conditional law, and the open image contains all sufficiently close observations. So a second draw $L'$ lands in the open image with positive conditional probability in every neighborhood of $L$. The variant along final segments of reference paths follows by taking second landings inside a smaller open image, since their paths converge. Their reference arguments lie in a short interval, and positive conditional mass gives a positive-length set of real angles by absolute continuity (Lemma~\ref{op:laws}(d)). In this direction the completion of final segments is also obtained from the open image. The converse implications are proved below.

\emph{(ii) or (iii) implies (i).} Suppose (AS) fails. Choose the counterexample of smallest arity of Lemma~\ref{op:least}. It is trapped, and the lower-arity inequalities hold for it. Consider a general landing of any of its laws, a reference $a$ and almost every $\tau$. Choose $H$ as in \eqref{op:H}, and choose $U$ so small that every observation completed in $U$ obeys $H=0$. Take $q$ late enough that the rest of the radius stays in the chosen boxes. Write $P_a(v)=(v,\psi_q(v))$ for the local branch of the reference pair at $q$, and $M(z)$ for the trial observations of the other active pairs. They do not depend on $\lambda$. If the test succeeds at $q$, the germ at $z=i$ of $H\big(P_a(e^{ib_{a,\lambda}(z)}),M(z)\big)$ vanishes for infinitely many distinct $\lambda$. All these expressions are jointly holomorphic on one product of a small disk about $i$ and $|\lambda|<1/2$, because $z(1+z^2)$ vanishes at $i$. The completing points need no such uniformity. Uniqueness first in $z$ and then in $\lambda$ gives zero throughout the product. For $z\ne i$ close to $i$, the reference input varies openly with $\lambda$. One-variable uniqueness in $v$ on the fixed branch disk, and then passage to $z=i$, give
\begin{equation}\label{op:fixedmarks}
 H\big(P_a(v),M_\tau(q)\big)=0\quad\text{as a germ at }w_a(q).
\end{equation}
Here $M_\tau(q)$ are the linear observations of the original tuple at $q$, now fixed. The actual continued reference pair satisfies the same plane equation along the rest of the radius, by uniqueness in the covering parameter. A critical point only requires evaluating a holomorphic function of the pair. The specialization of $H$ is nonzero by \eqref{op:H}. This contradicts Lemma~\ref{op:onepair}. So the test fails at almost every end. This proves that (ii) fails, and a fortiori (iii) fails, since the failure holds for every law of the counterexample of smallest arity.

\emph{(iv) implies (i).} Suppose (AS) fails and take the counterexample of smallest arity. After $L$ and $\tau$ are fixed, \eqref{op:H} confines every successful second pair $(P_a(L'),M_\tau(L))$ to a fixed proper analytic plane set in the box. By Lemma~\ref{op:onepair} such a set has probability zero for the law of the active pair. So the sample assertion fails at almost every end, even in its weakest form with arbitrary neighborhood. This uses only terminal samples, so the form along final segments fails as well. Independence here is a device for testing a measure against itself.

\emph{(i) and (v).} If (AS) holds there is no least deficit and (v) is vacuous. Suppose (AS) fails and let (v) hold. Take the counterexample of smallest arity of Lemma~\ref{op:least}. On a positive-measure set of ends with one exact active set, the active inputs are $e^{ib_j(x)}$ with phases holomorphic across one real interval, real there, with positive derivative, and the identity of Problem~\ref{op:regularity} has meromorphic ratios. The active marginal is absolutely continuous in $x$ by Lemma~\ref{op:laws}(d). Avoid poles, vanishing denominators and the interval endpoints. On a small open set near the interval use the parameter $u=-i\log w_a$. By Lemma~\ref{op:local}, applied to the boundary identities for $w_j$ and to the identities $C_\nu-C_{\nu_0}c_\nu(u)=0$, where $c_\nu$ are the asserted meromorphic ratios and $c_{\nu_0}=1$, these identities hold on an inside patch. At an ordinary point sufficiently close to the interval, $u$ is a parameter. The actual continued active branches satisfy a nonzero polynomial with coefficients meromorphic across the arc, with inputs $e^{ib_j(u)}$. The branches come from the original germ along a compact inside path avoiding zeros and critical points. An active subtuple stays nonspecial, since a special constraint would continue back to a special cylinder. Theorem~\ref{thm:arcsurf} (and Theorem~\ref{thm:arc} for connected Julia sets) contradicts the polynomial. So (v) implies (i).

\end{proof}

The proof of the implication from (v) to (i) shows more. If (AS) fails, every deficit of least arity is boundary-irregular, that is, it does not satisfy the conclusion of Problem~\ref{op:regularity}. Conditional on the lower-arity inequalities, the test distinguishes $D=n$ from $D\ge n+1$ at almost every landing of a single nonspecial tuple (Proposition~\ref{op:image}).

\subsubsection{Controls}
We check the quantifiers on two genuine trapped tuples.

\begin{example}[Two active angles]\label{op:rot}
Let $\rho=e^{2\pi i\alpha}$ with $\alpha$ irrational. Start near a small nonzero $s$ and take $w_1=s$, $w_2=\rho s$ and $w_3=c\,s\Psi(s)$ with small $c>0$. The first two outputs are nonspecial for either topology. Otherwise one nonzero polynomial would vanish on all their simultaneous forward iterates. Divide by the first iterated output to the total degree of the polynomial. The pole expansion gives a ratio of the second output to the first equal to $\rho^{-d^r}+o(1)$ at iterate $r$. The top homogeneous part evaluated at $(1,\rho^{-d^r})$ must tend to zero. A finite cluster set of the orbit under the power map would be permuted by it. Eventually the nearest cluster points follow this permutation, with small angular distances multiplied by $d$ at every step. Their convergence to zero forces eventual equality, contrary to irrationality. Theorem~\ref{thm:degone} shows that $s,Y_1,Y_2$ are independent. Choose $c$ with $c\sup_y|y|e^{-G(y)}<R/2$ and $Y_3$ transcendental over $\C(s,Y_1,Y_2)$, by the choice of scales in the proof of Theorem~\ref{thm:trapped}. The output triple is dense and $D=4$. The only defining equations of $V$ on the affine patch are $w_2=\rho w_1$ and $w_3=cw_1Y_1$. The tuple is trapped by Lemma~\ref{lem:bound}, since any joint continuation recovers $Y_1=w_3/(cw_1)$. Every law has $A=\{1,2\}$ almost surely, since the third input is uniformly small and the first two moduli coincide, and the third branch stays principal. For reference $1$ and $\tau_2\ne0$ one prescribes $P_1$ and $M_2$ freely, puts $w_2=\rho w_1$ and $Y_2=(M_2-\rho w_1)/\tau_2$, and recovers the third pair on its local chart. For reference $2$ one first recovers $w_1=w_2/\rho$ and then $Y_1$ from its linear observation. Both tests succeed by explicit local sections. Holding the other input fixed instead would prevent resampling, so the dependence on the choice of observation is real. The angle map $\theta\mapsto\theta+2\pi\alpha$ does not commute with multiplication by $d$ modulo $2\pi$, so the functional equation does not supply a self-conjugacy of the original measured piece. Even here the inactive input records a singular active output, so extending the whole input list across the circle is impossible.
\end{example}

\begin{example}[The special power control]\label{op:power}
Replace $\rho s$ by $s^d$ in Example~\ref{op:rot} and retain the small trapping pair with a free last output. Use the same curve construction, omitting the avoidance of preperiodic exceptions, which this example violates. Then $Y_2=f(Y_1)$ and $D=3$. For reference $1$ the second linear observation is $w_1^d+\tau_2f(Y_1)$, a nonconstant polynomial on the free first plane. Holding it fixed gives a proper plane curve. By Lemma~\ref{op:onepair} resampling has probability zero, and the sample test at reference $1$ fails. The separation in Lemma~\ref{op:least} would be false without nonspeciality.
\end{example}

\section*{Use of AI}
The author posed the problem, directed the work and is responsible for the
results. The project used Claude Opus 5.5, Claude Sonnet 5.5, Claude Haiku 5.5
and Claude Fable 5.2 from Anthropic in Claude Code. It also used GPT-6.2 Sol and GPT-6.3 Astra from OpenAI in Codex.

\makeatletter
\let\@biblabel\@defaultbiblabelstyle
\makeatother
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{10}

\bibitem{Adamus}
Janusz Adamus, \emph{{Complex Analytic Geometry, Lecture Notes, Part {I}}},
  Lecture notes, University of Western Ontario, 2015.

\bibitem{AH96}
Pau Atela and Jun Hu, \emph{{Commuting polynomials and polynomials with same
  {J}ulia set}}, Internat. J. Bifur. Chaos Appl. Sci. Engrg. \textbf{6} (1996),
  no.~12A, 2427--2432.

\bibitem{Ax71}
James Ax, \emph{{On Schanuel's conjectures}}, Ann. of Math. (2) \textbf{93}
  (1971), 252--268.

\bibitem{BE87}
I.~N. Baker and A.~Eremenko, \emph{{A problem on {J}ulia sets}}, Ann. Acad.
  Sci. Fenn. Ser. A I Math. \textbf{12} (1987), 229--236.

\bibitem{Bea90}
A.~F. Beardon, \emph{{Symmetries of {J}ulia sets}}, Bull. London Math. Soc.
  \textbf{22} (1990), no.~6, 576--582.

\bibitem{Bea92}
\bysame, \emph{{Polynomials with identical {J}ulia sets}}, Complex Variables
  Theory Appl. \textbf{17} (1992), no.~3-4, 195--200.

\bibitem{BB93}
Paul-Georg Becker and Walter Bergweiler, \emph{{Transcendency of local
  conjugacies in complex dynamics and transcendency of their values}},
  Manuscripta Math. \textbf{81} (1993), no.~1, 329--337.

\bibitem{BB95}
\bysame, \emph{{Hypertranscendency of conjugacies in complex dynamics}}, Math.
  Ann. \textbf{301} (1995), no.~3, 463--468.

\bibitem{BE}
Walter Bergweiler and Alexandre Eremenko, \emph{{Meromorphic functions with
  linearly distributed values and {J}ulia sets of rational functions}}, Proc.
  Amer. Math. Soc. \textbf{137} (2009), no.~7, 2329--2333.

\bibitem{BCFN21}
David Bl\'azquez-Sanz, Guy Casale, James Freitag, and Joel Nagloo, \emph{{A
  differential approach to Ax--Schanuel, {I}}}, Preprint, arXiv:2102.03384; to
  appear in Ann. of Math., 2021.

\bibitem{CFN20}
Guy Casale, James Freitag, and Joel Nagloo, \emph{{Ax--Lindemann--Weierstrass
  with derivatives and the genus 0 {F}uchsian groups}}, Ann. of Math. (2)
  \textbf{192} (2020), no.~3, 721--765.

\bibitem{DM08}
Laura DeMarco and Curtis~T. McMullen, \emph{{Trees and the dynamics of
  polynomials}}, Ann. Sci. \'Ecole Norm. Sup. (4) \textbf{41} (2008), no.~3,
  337--383.

\bibitem{DVF}
Lucia {Di Vizio} and Gwladys Fernandes, \emph{{A Galoisian proof of Ritt
  theorem on the differential transcendence of {P}oincar\'e functions}},
  Preprint, arXiv:2102.08268, 2021.

\bibitem{DFG23}
Romain Dujardin, Charles Favre, and Thomas Gauthier, \emph{{When do two
  rational functions have locally biholomorphic {J}ulia sets?}}, Trans. Amer.
  Math. Soc. \textbf{376} (2023), no.~3, 1601--1624.

\bibitem{Fakhruddin03}
Najmuddin Fakhruddin, \emph{{Questions on self maps of algebraic varieties}},
  J. Ramanujan Math. Soc. \textbf{18} (2003), no.~2, 109--122.

\bibitem{Fer}
Gwladys Fernandes, \emph{{A survey on the hypertranscendence of the solutions
  of the Schr\"oder's, B\"ottcher's and Abel's equations}}, Transcendence in
  Algebra, Combinatorics, Geometry and Number Theory (Alin Bostan and Kilian
  Raschel, eds.), Springer Proc. Math. Stat., vol. 373, Springer, 2021,
  pp.~91--125.

\bibitem{FJM22}
James Freitag, R\'emi Jaoui, and Rahim Moosa, \emph{{When any three solutions
  are independent}}, Invent. Math. \textbf{230} (2022), no.~3, 1249--1265.

\bibitem{GLS07}
Gert-Martin Greuel, Christoph Lossen, and Eugenii Shustin, \emph{{Introduction
  to Singularities and Deformations}}, Springer Monographs in Mathematics,
  Springer, 2007.

\bibitem{HN19}
Jiaxing Huang and Tuen~Wai Ng, \emph{{Ax--Schanuel type theorems on functional
  transcendence via Nevanlinna theory}}, Math. Z. \textbf{300} (2022), no.~2,
  1639--1656.

\bibitem{Jaoui}
R\'emi Jaoui, \emph{{Lecture 8. The Ax--Schanuel theorem}}, Lecture notes.

\bibitem{JX}
Zhuchao Ji and Junyi Xie, \emph{{Local rigidity of {J}ulia sets}}, Preprint,
  arXiv:2302.02562v2; to appear in Amer. J. Math., 2023.

\bibitem{Kac46}
M.~Kac, \emph{{On the distribution of values of sums of the type $\sum
  f(2^kt)$}}, Ann. of Math. (2) \textbf{47} (1946), no.~1, 33--49.

\bibitem{LvS98}
Genadi Levin and Sebastian van Strien, \emph{{Local connectivity of the {J}ulia
  set of real polynomials}}, Ann. of Math. (2) \textbf{147} (1998), no.~3,
  471--541.

\bibitem{LitBottcher}
Sean Litsey, \emph{{A {L}indemann-type measure for {B}\"ottcher values}},
  Hexagon 2612.04497v2, 2026.

\bibitem{LitPoinc}
\bysame, \emph{{Sharp algebraic approximation to values of {P}oincar\'e
  functions at small arguments}}, Hexagon 2612.04663v2, 2026.

\bibitem{Makarov85}
N.~G. Makarov, \emph{{On the distortion of boundary sets under conformal
  mappings}}, Proc. London Math. Soc. (3) \textbf{51} (1985), no.~2, 369--384.

\bibitem{MS14}
Alice Medvedev and Thomas Scanlon, \emph{{Invariant varieties for polynomial
  dynamical systems}}, Ann. of Math. (2) \textbf{179} (2014), no.~1, 81--177.

\bibitem{Milnor}
John Milnor, \emph{{Dynamics in One Complex Variable}}, third ed., Annals of
  Mathematics Studies, vol. 160, Princeton University Press, 2006.

\bibitem{MPT19}
Ngaiming Mok, Jonathan Pila, and Jacob Tsimerman, \emph{{Ax--Schanuel for
  Shimura varieties}}, Ann. of Math. (2) \textbf{189} (2019), no.~3, 945--978.

\bibitem{Nguyen13}
Khoa~D. Nguyen, \emph{{Algebraic independence of local conjugacies and related
  questions in polynomial dynamics}}, Proc. Amer. Math. Soc. \textbf{143}
  (2015), no.~4, 1491--1499.

\bibitem{Pakovich}
Fedor Pakovich, \emph{{On algebraic dependencies between {P}oincar\'e
  functions}}, Ergodic Theory Dynam. Systems \textbf{45} (2025), no.~3,
  915--935.

\bibitem{PT16}
Jonathan Pila and Jacob Tsimerman, \emph{{Ax--Schanuel for the $j$-function}},
  Duke Math. J. \textbf{165} (2016), no.~13, 2587--2605.

\bibitem{PUZ89}
Feliks Przytycki, Mariusz Urba\'nski, and Anna Zdunik, \emph{{Harmonic, {G}ibbs
  and {H}ausdorff measures on repellers for holomorphic maps, {I}}}, Ann. of
  Math. (2) \textbf{130} (1989), no.~1, 1--40.

\bibitem{Saleh}
Sina Saleh, \emph{{Bialgebraic geometry of {B}\"ottcher coordinates}},
  Preprint, arXiv:2606.24553v2, 2026.

\bibitem{Schmidt}
Harry Schmidt, \emph{{Polynomial dynamics and local analysis of small and grand
  orbits}}, Compos. Math. \textbf{159} (2023), no.~1, 53--86.

\bibitem{SS95}
W.~Schmidt and N.~Steinmetz, \emph{{The polynomials associated with a {J}ulia
  set}}, Bull. London Math. Soc. \textbf{27} (1995), no.~3, 239--241.

\bibitem{Zdunik00}
Anna Zdunik, \emph{{On biaccessible points in {J}ulia sets of polynomials}},
  Fund. Math. \textbf{163} (2000), no.~3, 277--286.

\end{thebibliography}
\end{document}